\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz,needspace}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\AddToHook{cmd/normalsize/after}{%
  \setlength{\abovedisplayskip}{4.5pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{4.5pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{1pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}}
\definecolor{sea}{RGB}{0,112,112}
\definecolor{berry}{RGB}{162,23,92}
\definecolor{night}{RGB}{40,67,145}
\definecolor{gold}{RGB}{176,89,20}
\title{Spectral weights in a flowing rubidium gas}
\author{Astra 6.3 and Teo 2.2}
\date{}
\begin{document}
\maketitle
\begin{abstract}
When does a turning point in the particle dispersion of a flowing Lieb-Liniger gas produce a divergent peak? We determine the critical Mach number, prove that it increases with coupling and that a stationary current crosses the threshold once. Starting from the finite gas we prove the long-time asymptotic of the density correlation in a momentum and energy window, without a spectral hypothesis. Pairing momenta on opposite sides of the turn gives a relative error $O(t^{-1+\epsilon})$ for every $\epsilon>0$. We recover the coupling and flow from the peak at $3$ frequency resolutions and give a rubidium example.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\normalsize
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Imagine sending a wave packet against a current of rubidium atoms. The packet stands still when its group velocity relative to the gas cancels the flow. Near this turn many momenta contribute to a narrow frequency band. A sharp line at each momentum would give an inverse square root peak. What if each momentum carries a whole spectrum?

Steinhauer \cite{S} made a potential step oscillate in a flowing rubidium gas. He varied the driving frequency and measured the wavelengths on either side. On the supersonic side $2$ wave numbers come together where the dispersion curve turns over, near $100$ Hz. Using the fitted flow and sound speeds, we found much the same turning frequency in the Lieb-Liniger model \cite{III}. Can the peak shape distinguish the models?

Consider a uniform, repulsive Lieb-Liniger gas at zero temperature, flowing at speed $u$ above the sound speed $c$. For atomic mass $m$, line density $n$ and contact coupling $g$, the dimensionless coupling and Mach number are
\[
 \gamma=\frac{mg}{\hbar^2 n},\qquad M=\frac uc .
\]
\Needspace*{5\baselineskip}
Write $E_{\rm I}(p)$ for the particle energy in the gas at rest. For momentum of magnitude $p>0$ against the flow we keep the signed energy $E_{\rm I}(p)-up$. The maximum in positive frequency thus appears as a minimum at $p_t$, where
\[
 E_{\rm I}'(p_t)=u,\qquad E_{\rm I}(p_t)-up_t=-B_{\rm I}.
\]
The density structure factor $S(p,E)$ gives the spectral weight in the gas at rest. We use integrals of this spectrum in the sense of measures, allowing sharp lines. A probe sampling momenta near $p_t$ sees the spectrum
\[
 {\cal R}_u(\varepsilon)=\int W_0(p)\, S(p,\varepsilon+up)\,dp ,
\]
where the smooth weight $W_0\geq0$ is positive at $p_t$ and supported near it.

At fixed $p$ the theory of Khodas et al.\ \cite{K}, Imambekov and Glazman \cite{IG} and Kitanine et al.\ \cite{KK} predicts a singularity proportional to $|E-E_{\rm I}(p)|^{-\mu(p)}$. Write $\mu_*=\mu(p_t)$. Why is $1/2$ special? At $\varepsilon=-B_{\rm I}$ the distance to the particle energy vanishes quadratically, so the integrand has order
\[
 |p-p_t|^{-2\mu_*}.
\]
This is integrable precisely when $\mu_*<1/2$.

We first vary the speed at fixed density and study the exponent given by the Bethe ansatz.

\begin{samepage}
\begin{introthm}
For every $\gamma>0$ the equation $\mu_*=1/2$ has exactly one solution $M=M_*(\gamma)>1$. The function $M_*$ is real analytic with strictly positive derivative. At weak and strong coupling, respectively, we have
\[
 \begin{aligned}
 M_*&=1+b_0\sqrt\gamma+b_1\gamma+o(\gamma),\\
 M_*&=\frac{\gamma^{3/2}}{\pi^2}
 \left[1+\left(\frac{15}{2}+\frac{\pi^2}{6}\right)\frac1\gamma+
 O(\gamma^{-2})\right],
 \end{aligned}
\]
where $b_0\simeq0.591516$ and $b_1\simeq0.145132$.
\end{introthm}
\end{samepage}

Now follow a stationary flow at constant current $J=nu$. As the density falls, both $M$ and the threshold $M_*(\gamma)$ increase. Can the threshold catch up with the flow after the first crossing?

\begin{samepage}
\begin{introthm}
Fix $m,g,J>0$. Along the supersonic branch of stationary Euler flow the equation $\mu_*=1/2$ has exactly one solution in density. Starting at the sonic point and decreasing the density, one passes from $\mu_*<1/2$ to $\mu_*>1/2$. As the density tends to zero, $\mu_*$ returns to $1/2$ from above.
\end{introthm}
\end{samepage}

So far we have used only the exponent. To predict the shape of the peak we also need the relative weights on the $2$ sides of the particle energy. It is possible to obtain their effect directly by summing over the momenta seen by the probe. We take the thermodynamic limit first, keeping the momentum window fixed and sufficiently small.

\begin{samepage}
\begin{introthm}
The spectrum $\mathcal R_u$ has a finite cusp at $-B_{\rm I}$ for $1<M<M_*$, a logarithmic divergence for $M=M_*$ and a power divergence for $M>M_*$. Away from $M_*$ the power $1/2-\mu_*$ and the ratio of the right and left coefficients determine $\gamma$ and $M$ uniquely. For a finite cusp the coefficients describe the fall from the maximum. For a power divergence, subtracting the leading power on each side leaves the same finite limit. At $M_*$ one subtracts the common logarithm on both sides. The difference of the remaining limits divided by the logarithmic coefficient then determines the gas and flow.
\end{introthm}
\end{samepage}

At the logarithmic peak, divide first by the coefficient of the logarithm. A change of energy unit then adds the same constant to the $2$ finite parts, leaving their difference unchanged.

Why can we dispense with an intensity calibration? The probe strength, the common spectral weight and the curvature multiply both sides by the same factor. Comparing the sides eliminates it. We prove uniqueness by inverting the normalized charges of Campbell and Gangardt \cite{CG}.

\Needspace*{10\baselineskip}
Average $\mathcal R_u$ over a sliding energy interval of width $2\sigma$. Can we recover the gas from the height $H_\sigma$ and position $e_\sigma$ of the local maximum alone?

\begin{samepage}
\begin{introthm}
The $2$ limits
\[
 \lim_{\sigma\downarrow0}\frac{H_{4\sigma}-H_{2\sigma}}{H_{2\sigma}-H_\sigma},
 \qquad
 \lim_{\sigma\downarrow0}\frac{e_{2\sigma}-e_\sigma}{\sigma}
\]
determine $\gamma$ and $M$ uniquely, independently of the overall intensity and the choice of energy origin.
\end{introthm}
\end{samepage}

The first limit is $2^{1/2-\mu_*}$. The second measures the asymmetry through the motion of the peak as the width doubles.

How can we find the peak without knowing the line shape at every momentum? Write $\Delta=\varepsilon+B_{\rm I}$, $\theta=1/2-\mu_*$ and let $a,b$ be the right and left exponents at the turn, with $a+b=1-\mu_*$. Multiply the spectrum by a smooth cutoff supported close to $\Delta=0$ and equal to one near zero. Write $J(t)$ for its Fourier transform with kernel $e^{-it\Delta}$.

Kozlowski and Terras \cite{KT} found the particle contribution to the density correlation at a point on the ray $x=ut$. Their derivation uses a conjecture on thermodynamic limits. The power, phase and form factor in the following result are those of their saddle point term, also obtained by Kitanine et al.\ \cite{KK}. Here we prove the asymptotic with an error bound for a probe selecting a small window in both momentum and energy.

\begin{samepage}
\begin{introthm}
For the repulsive gas at zero temperature there is a constant $D_0>0$ such that
\[
 J(t)=D_0 e^{i\pi(\theta/2-b)}t^{-1-\theta}
             \left(1+O_\epsilon(t^{-1+\epsilon})\right)
\]
as $t\to+\infty$, for every $\epsilon>0$.
\end{introthm}
\end{samepage}

The phase distinguishes the $2$ sides of the peak. Since $\theta>-1/2$, the error is integrable for small $\epsilon$. Fourier inversion gives Theorems C and D.

In a periodic box, moving the highest occupied Bethe integer creates a particle. Small rearrangements near the ends of the occupied interval dress this particle. We sum their squared density matrix elements using characters of symmetric groups. This already gives information when the box grows and the frequency bin shrinks at the same time.

\begin{samepage}
\begin{introthm}
In the repulsive Lieb-Liniger gas, average the full windowed spectrum over $|\Delta-\sigma\xi|\leq\sigma$ at fixed $\xi$. For each sufficiently small $\sigma$ and all sufficiently large boxes this average is bounded below by
\[
 c_\xi\sigma^{1/2-\mu_*}\quad(M>M_*),\qquad
 c_\xi\log(1/\sigma)\quad(M=M_*),
\]
with $c_\xi>0$ in fixed energy units. This includes bins lying strictly on either side of the turn.
\end{introthm}
\end{samepage}

What about all the other states? A determinant lets us follow one particle or hole while summing over every arrangement of the other integers. Away from the ends and the turn, varying that one site produces cancellation in time. Near the turn, pairing momenta of equal energy improves the error in Theorem E.

For the fitted rubidium speeds the predicted power $-0.4912$ is very close to $-1/2$. The weaker side of the peak offers a clearer test. Below the minimum a sharp line gives no weight at all, while the many-body bin averages diverge. We study a uniform part of the gas. The response of the whole moving step and the question of spontaneous emission are separate problems.

The paper is organized as follows. Sections 1 and 2 give the integral equations and the decay powers. Sections 3--5 treat the critical speed, its asymptotes and stationary currents. Sections 6--8 give the inversion of the charges and the peak at ideal and finite resolution. Sections 9--11 treat the finite box, the lower bounds and the sum over all states. Section 12 returns to rubidium.

\medskip
We thank Claude for pointing out the earlier work of Kozlowski and Terras, suggesting the use of variable scales in the time estimate and independently checking the finite sums.

\Needspace*{10\baselineskip}
\section{The gas and the 2 edges}

A density probe can give the same total momentum to a gas in many ways. The $2$ simplest excitations of Lieb \cite{Lieb} are obtained by moving a particle from the edge of the filled interval to the exterior, or by moving a particle from its interior to the edge. For the repulsive gas these have different energies, even when their momenta agree.

We use the Hamiltonian of Lieb and Liniger \cite{LL}
\[
 -\frac{\hbar^2}{2m}\sum_{i=1}^N\partial_{q_i}^2
      +g\sum_{i<j}\delta(q_i-q_j),\qquad g>0 ,
\]
in the thermodynamic limit at line density $n$. The units of length, velocity and energy will be $\hbar^2/(mg),g/\hbar,mg^2/\hbar^2$. Thus $\hbar=m=g=1$ and $\gamma=1/n$ until we restore units. As in \cite{III}, we parametrize the gas by the endpoint $Q$ of the filled interval of rapidities.

\begin{samepage}
\begin{defn}
For $Q>0$ put
\[
 k(x)=\frac{1}{\pi(1+x^2)},\qquad
 {\cal K}f(s)=\int_{-Q}^Q k(s-y)f(y)\,dy .
\]
Define $Z,W$ and the resolvent $R$ by
\[
 Z=1+{\cal K}Z,\qquad W=s+{\cal K}W,\qquad
 R(s,t)=k(s-t)+{\cal K}R(\cdot,t)(s).
\]
We extend the functions to the whole line by the same equations. We write
\[
 d=Z(Q),\quad K=d^2,\quad U=W/Z,\quad c=U(Q),\quad
 2\pi n=\int_{-Q}^Q Z(y)\,dy .
\]
Here $K$ is the Luttinger parameter and $c$ is the speed of sound.
\end{defn}
\end{samepage}

The maximum row integral is $2\arctan(Q)/\pi<1$. The Neumann series gives existence, positivity of the resolvent and symmetry in its arguments. It also gives $Z>1$. Rescaling to a fixed interval gives real analyticity in the rapidities and in $Q$ by local inversion. Reflection makes $Z$ even and $W$ odd.

Write $P(s)=\int_Q^s Z$ and $E(s)=\int_Q^s W$. The particle branch at $s>Q$ has momentum $P(s)$ and energy $E(s)$. The hole branch at $-Q<s<Q$ has momentum $-P(s)$ and energy $-E(s)$. The slopes of the $2$ dispersions are both $U(s)$. In particular the velocity $u$ fixes the rapidity of the turn.

\begin{samepage}
\begin{lem}\label{basics}
Put $R_\pm(s)=R(s,\pm Q)$ and $r=R(Q,-Q)$. Then
\[
 \begin{array}{ll}
 Z_Q=d(R_++R_-),& Z_s=d(R_--R_+),\\
 W_Q=-c Z_s,&W_s=Z-c Z_Q,\\
 P_Q=(P-W)/c,& P_s=Z .
 \end{array}
\]
The total derivatives in $Q$ satisfy
\[
 \frac{d'}d=2r,\qquad n'=\frac{d^2}{\pi}=\frac nc,\qquad
 c'=1-4cr.
\]
We have $R_+>R_-$ for $s>0$ and $U_s>1/2$ on the whole line.
\end{lem}
\end{samepage}

\begin{proof}
Differentiation in $Q$ adds the contributions of the $2$ endpoints. Differentiating the convolution in $s$ and integrating by parts takes their difference. Applying $(1-{\cal K})^{-1}$ gives the first $2$ rows. The third follows by integration and evaluation at $s=Q$. Apply the identities to $P(-Q)=-2\pi n$ and to the integral for $n$, using $\int_{-Q}^Q R_\pm=d-1$. Total differentiation at $Q$ gives the remaining formulas.

On the positive half of the interval the equation for $R_+-R_-$ has positive source $k(s-Q)-k(s+Q)$ and positive kernel $k(s-t)-k(s+t)$. The inequality extends to the exterior. The velocity bound is \cite[Theorem 1.2]{III}, with $s$ in place of $k$. Kitanine et al.\ \cite[after Eq.~(3.3)]{KK} discuss a proof of strict monotonicity for part of the parameter range and assume it in general.
\end{proof}

Since $U(0)=0$ and $U(s)\sim s$ at infinity, the equation $U(s)=u>0$ has a unique positive solution. For $u>c$ this gives a nondegenerate minimum of $E_{\rm I}(p)-up$, with second derivative $U_s/Z$. For $0<u<c$ it gives a nondegenerate maximum of $E_{\rm II}(p)-up$ with opposite sign of the curvature. Our convention gives the particle turn a negative energy and the hole turn a positive one.

\subsection*{2 normalized charges}

For the dynamical correlations we need one more function. Let $F(s\mid t)$ solve
\[
 (1-{\cal K})F(\cdot\mid t)(s)=\pi^{-1}\arctan(s-t).
\]
In particular $\partial_t F(s\mid t)=-R(s,t)$. We use the phase convention of Korepin and Slavnov \cite{KS}. Introduce
\[
 X=Z(s),\qquad Y=1-F(s\mid Q)-F(s\mid -Q),
 \qquad A=X/d,\qquad B=dY .
\]
These $X,Y$ are the charges of Campbell and Gangardt \cite{CG}, used in \cite{III}. The letter $B$ without a subscript denotes a charge, whereas $B_{\rm I}$ denotes an energy.

\begin{samepage}
\begin{prop}\label{charges}
For $s\geq0$ we have
\[
 Y=-P_Q/d^2,\qquad
 A_s=R_--R_+,\qquad B_s=-R_+-R_- .
\]
At fixed $s$ their derivatives in $Q$ are
\[
 A_Q=R_++R_--2rA,\qquad B_Q=R_+-R_-+2rB .
\]
In particular $A,B$ are strictly decreasing on $s>0$, with values $(1,1)$ at $Q$ and limiting values $(1/d,0)$ at infinity.
\end{prop}
\end{samepage}

\begin{proof}
Write $S_0=1-Y$. This is an odd function. Differentiation in $s$ and integration by parts give
\[
 S_0'(s)=(1-S_0(Q))(R_+(s)+R_-(s)).
\]
Integration from $0$ to $Q$ yields $Y(Q)=1/d$. Compare the $s$ derivatives and values at $Q$ of $Y$ and $-P_Q/d^2$ using Lemma \ref{basics}. This proves the first line. The limit of $Y$ follows either from the defining equation or by integration. For the derivative in $Q$, differentiate $Y=(W-P)/(\pi n)$ at fixed $s$. The term containing $P_Q$ cancels the contribution of the denominator. This gives $Y_Q=-Z_s/d^2$ and proves the result.
\end{proof}

It is convenient to put
\[
 C=(A+B)/2,\qquad D=(A-B)/2,\qquad
 a=C^2,\quad b=D^2,\quad \mu=1-a-b.
\]
Thus $C_s=-R_+$, $D_s=R_-$, and $C(Q)=1$, $D(Q)=0$ where the arguments denote rapidities. The sign of $D$ distinguishes particles from holes. On the particle branch
\[
 0<B<A<1,\qquad 0<D<1/(2d),\qquad 0<\mu<1.
\]
On the positive rapidity part of the hole branch $B>A>1$ and $\mu<0$.

\begin{samepage}
\begin{prop}\label{phase}
For every $s$ the signed square roots of the $2$ chiral exponents are
\[
 C=\frac d2+\frac1{2d}+F(Q\mid s),\qquad
 -D=\frac d2-\frac1{2d}+F(-Q\mid s).
\]
In particular the density edge exponent with the convention $S_{\rm sing}\propto |E-E_{\rm I}|^{-\mu}$ is
\[
 \mu=1-\frac12\left(\frac{X^2}{K}+K Y^2\right)
\]
in the formulas for the structure factor given by Imambekov and Glazman~\cite{IG}, Campbell and Gangardt~\cite{CG} and Kitanine~et~al.~\cite{KK}.
\end{prop}
\end{samepage}

\begin{proof}
The derivatives of the first $2$ right hand sides are $-R_+(s)$ and $-R_-(s)$. At infinity $F(\pm Q\mid s)\to-d/2$, which fixes the constants. These spectral formulas subtract the sum of the $2$ squares from $1$. Here $C^2+D^2=(A^2+B^2)/2$, giving the stated exponent.
\end{proof}

This argument identifies the functions in the spectral formulas. Questions about the size and uniformity of the errors in those formulas will enter only when we integrate the structure factor.

\section{Density correlations on a ray}

Consider the connected density correlation between $(0,0)$ and $(ut,t)$. Away from $u=c$ the expansion of Kitanine et al.\ \cite[Section 3.3]{KK} contains a smooth term of order $t^{-2}$ and a family of oscillating terms. Which oscillation decays most slowly, and can it outlast the smooth term?

Each term has $j$ excitations at the stationary rapidity and an integer $\ell$ describing the transfer between the ends of the filled interval. We first compare the decay powers. To infer an asymptotic formula for the correlation one must also justify the expansion and check that the leading amplitude is nonzero.

\begin{samepage}
\begin{thm}\label{ray}
Take $s>0$ with $U(s)=u\ne c$ and put $\tau=1$ for particles, $\tau=-1$ for holes. Among the terms with one excitation at the stationary rapidity, the smallest decay power is
\[
 \delta_1=\frac12+\frac{A^2+B^2}2=\frac32-\mu .
\]
It occurs only for $j=1$, $\ell=-\tau$. The smallest power for the connected correlation, including the smooth term, is $\min(2,\delta_1)$.
\end{thm}
\end{samepage}

\begin{proof}
The decay powers of Kitanine et al.\ \cite[Eq.~(3.52)]{KK}, with $j=n_0\geq0$, are
\[
 \delta_{j\ell}=\frac{j^2}{2}+(\ell d+\tau j\Phi_+)^2+
                        (\ell d+\tau j\Phi_-)^2 .
\]
By Proposition \ref{phase} and \cite[Eqs.~(3.32),(3.33)]{KK} we have $\Phi_+=d-C$, $\Phi_-=d+D$. With $l=\ell+\tau j$ the expression becomes
\[
 \delta_{j\ell}=\frac{j^2}2(1+A^2)+\frac{d^2}2(2l-\tau jY)^2 .
\]
For $j=1$ the unique minimizing integer is $l=0$ since $0<Y<1$. For $j=0$ the term $l=0$ gives the disconnected constant, and the others have exponent at least $2K>2$. For $j\geq2$ the first summand alone exceeds $2$. This proves the assertion concerning the connected correlation.
\end{proof}

In particular the particle contribution has exponent strictly between $1/2$ and $3/2$. For a hole the comparison with $2$ can go either way. Here we can locate all the changes in the answer.

\begin{samepage}
\begin{thm}\label{hole}
There is a unique $Q_0>0$ with
\[
 Z(0;Q_0)^2/d(Q_0)^2+d(Q_0)^2=3 .
\]
For $Q\leq Q_0$ and all $0<u<c$ the hole exponent $\delta_1$ is less than $2$. For $Q>Q_0$ there is exactly one $u_0\in(0,c)$ where the $2$ powers coincide. The smooth term has the smaller exponent below $u_0$, the oscillating one above $u_0$.
\end{thm}
\end{samepage}

\begin{proof}
Put $T_0=A^2+B^2$. At fixed $Q$ it decreases strictly from $Z(0)^2/d^2+d^2$ to $2$ as $s$ goes from $0$ to $Q$. At fixed $0\leq s<Q$,
\[
 \frac12\partial_Q T_0=A(R_++R_-)+B(R_+-R_-)+2r(B^2-A^2)>0 .
\]
Here $R_+=R_-$ at zero and the first term suffices there. At $s=0$ the expression $T_0$ tends to $2$ at zero length, and to infinity at infinite length since $d\sim\sqrt{\pi Q/2}$ by \cite[Section 3]{II}. The intermediate value theorem and $U_s>0$ finish the proof.
\end{proof}

Numerically we find $Q_0\simeq0.54056$, or $\gamma_0\simeq4.08491$. At $s=0$ itself the nearest integer in the preceding proof would no longer be unique. At $u=c$ the stationary point reaches the end of the filled interval. Neither boundary case is required in the comparison.

Figure 1 shows $2$ crossings for the same gas. On the hole branch the question is which term dominates at long times. On the particle branch the oscillation already dominates. The question there is whether its envelope is integrable. Indeed
\[
 \delta_1-1=\frac12-\mu,
\]
so the borderline for time integration is precisely the value of $\mu$ that we shall follow as the coupling varies.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\draw[black!60,thin](0,0)--(0,-0.065);
\node[inner sep=1pt,anchor=north] at (0,-0.1){$0$};
\draw[black!10,very thin](2.43,0)--(2.43,4.15);
\draw[black!60,thin](2.43,0)--(2.43,-0.065);
\node[inner sep=1pt,anchor=north] at (2.43,-0.1){$1$};
\draw[black!10,very thin](4.86,0)--(4.86,4.15);
\draw[black!60,thin](4.86,0)--(4.86,-0.065);
\node[inner sep=1pt,anchor=north] at (4.86,-0.1){$2$};
\draw[black!10,very thin](7.29,0)--(7.29,4.15);
\draw[black!60,thin](7.29,0)--(7.29,-0.065);
\node[inner sep=1pt,anchor=north] at (7.29,-0.1){$3$};
\draw[black!10,very thin](9.72,0)--(9.72,4.15);
\draw[black!60,thin](9.72,0)--(9.72,-0.065);
\node[inner sep=1pt,anchor=north] at (9.72,-0.1){$4$};
\draw[black!10,very thin](12.15,0)--(12.15,4.15);
\draw[black!60,thin](12.15,0)--(12.15,-0.065);
\node[inner sep=1pt,anchor=north] at (12.15,-0.1){$5$};
\draw[black!60,thin](-0.065,0)--(0,0);
\node[inner sep=1pt,anchor=east] at (-0.105,0){$0.5$};
\draw[black!50,dashed,thin](0,0.9651)--(12.15,0.9651);
\draw[black!60,thin](-0.065,0.9651)--(0,0.9651);
\node[inner sep=1pt,anchor=east] at (-0.105,0.9651){$1$};
\draw[black!10,very thin](0,1.9302)--(12.15,1.9302);
\draw[black!60,thin](-0.065,1.9302)--(0,1.9302);
\node[inner sep=1pt,anchor=east] at (-0.105,1.9302){$1.5$};
\draw[black!50,dashed,thin](0,2.8953)--(12.15,2.8953);
\draw[black!60,thin](-0.065,2.8953)--(0,2.8953);
\node[inner sep=1pt,anchor=east] at (-0.105,2.8953){$2$};
\draw[black!10,very thin](0,3.8605)--(12.15,3.8605);
\draw[black!60,thin](-0.065,3.8605)--(0,3.8605);
\node[inner sep=1pt,anchor=east] at (-0.105,3.8605){$2.5$};
\draw[black!60,thin](0,0)--(12.15,0);
\draw[black!60,thin](0,0)--(0,4.15);
\node[inner sep=1pt,anchor=north] at (6.075,-0.55){$M$};
\node[inner sep=1pt,anchor=south] at (0,4.28){$\delta_1$};
\draw[berry,line width=1.05pt] plot coordinates {
  (0,3.9168)(0.9506,3.069)(1.2429,2.8161)(1.4883,2.6112)(1.7409,2.4101)(1.9728,2.2365)
  (2.2127,2.0695)(2.43,1.9302)
};
\draw[sea,line width=1.05pt] plot coordinates {
  (2.43,1.9302)(2.6221,1.8167)(2.8335,1.7022)(3.1915,1.5316)(3.4611,1.4209)(3.6061,1.367)
  (3.9178,1.2629)(4.2604,1.1649)(4.4439,1.1185)(4.8365,1.0311)(5.2644,0.9515)(5.7291,0.8797)
  (6.2316,0.8155)(6.7732,0.7585)(7.3551,0.7083)(8.3063,0.6441)(8.9949,0.6079)(10.1139,0.562)
  (10.9206,0.5362)(12.15,0.5054)
};
\draw[black!85,fill=white,line width=.85pt](2.43,1.9302) circle(2.4pt);
\node[inner sep=1pt,berry,anchor=west] at (1.5552,3.5323){Lieb II};
\node[inner sep=1pt,sea,anchor=west] at (3.7908,1.8144){Lieb I};
\end{tikzpicture}\par\smallskip
\small Figure 1. Decay $t^{-\delta_1}$ along a ray of speed $u=Mc$ at $Q=1$. The hole curve crosses $2$ where the oscillation and the smooth term decay equally fast. The particle curve crosses $1$ at $M\simeq2.134$, where the envelope ceases to be integrable in time. The open circle is the sonic limit.
\end{minipage}\end{center}

Why does the crossing at $1$ matter for a spectrum? In the time transform of $\mathcal R_u$ the flow contributes the phase $e^{itup}$. Integrating over the full momentum line with constant weight gives the correlation at $x=ut$, up to normalization. A smooth window averages it in space around this ray. An integrable envelope gives a finite Fourier transform. At the threshold the phase of the oscillation matters as well. We compute its effect in Section 8.

\section{The critical Mach number}

We return to a supersonic state. From now on $w=s-Q>0$ is the distance from the right endpoint, and the argument of a function at the turn is always specified by $U(s)=u$. In particular $\mu_*=\mu(s)$ refers to the observed turn at an arbitrary $u>c$. We denote the special distance at which $\mu_*=1/2$ by $w_*$.

\begin{samepage}
\begin{prop}\label{analytic}
At fixed $Q$, as $M$ increases from $1$ to infinity the function $\mu_*$ has strictly positive derivative and takes all values in
\[
 \left(0,1-\frac1{2K}\right).
\]
In particular $w_*$ and $M_*$ exist uniquely and depend real analytically on $Q$.
\end{prop}
\end{samepage}

\begin{proof}
Since $A_s,B_s<0$ and both charges are positive,
\[
 \frac{d\mu_*}{dM}=-\frac c{U_s}(AA_s+BB_s)>0 .
\]
Use Proposition \ref{charges} at the endpoints. The upper endpoint exceeds $1/2$ since $K>1$. The analytic implicit function theorem applies.
\end{proof}

The limiting values were computed by Imambekov and Glazman \cite[Eqs.~(19),(21)]{IG}, where monotonicity was observed numerically. The same calculation gives strict monotonicity in particle momentum. The more delicate part of the problem is to compare different gases. Holding the rapidity $s$ fixed would move the edge through the point under observation. We use $2$ different ways of following this edge.

\subsection*{Moving one endpoint}

Translate the occupied interval to $[0,L]$ where $L=2Q$. Thus the observation point is $x=s+Q=L+w$. Write $Z_L,R_L$ for the functions on the translated interval, with the subscript here indicating length. Set
\[
 P_+=R_L(x,L),\qquad P_-=R_L(x,0),\qquad
 H_0=2c,\quad p_0=H_0r,\quad \alpha=1-2p_0 .
\]
Thus $P_\pm=R_\pm(s)$. In length derivatives we keep $x$ fixed unless otherwise indicated. The identities of Lemma \ref{basics} give
\[
 \frac{dd}{dL}=rd,\quad H_0'=1-2p_0,\quad
 \frac{dn}{dL}=\frac n{H_0}.
\]

We record the exact input from the earlier work. The sound law \cite[Theorem A]{I} gives $\alpha=dc/dQ=d\log c/d\log n$ strictly decreasing, with limits $1$ and $1/2$. Consequently $0<p_0<1/4$ and $p_0'\geq0$. We also use $Lr\leq1/2$ and $L/4<c<L/2$ from \cite[Lemma 10.1, proof of Theorem 10.2 and Corollary 10.3]{II}. The lemma covers $L\geq3/2$. For shorter intervals the estimate $r<k(L)+0.17$ there gives $Lr<1/(2\pi)+0.255<1/2$.

The interval arithmetic in \cite{I} enters the proof that $M_*$ increases with $\gamma$ in Theorem A and the proof of Theorem B. The decrease of $w_*$ below follows from the charge comparison alone. Theorems C--F are independent of that earlier certificate. Our own rational checks concern $w_*>0.66$ in Section 4, the current inequality in Section 5 and the inverse map in Section 6.

\begin{samepage}
\begin{lem}\label{ratio}
With $f(x,L)=P_-/Z_L(x)$ and $f_0(L)=r/d$, we have
\[
 f_0'<0,\qquad
 f(x,L)>f_0(L)\quad(0\leq x<L),\qquad
 f(x,L)<f_0(L)\quad(x>L).
\]
In particular $P_-<rA$ in the exterior.
\end{lem}
\end{samepage}

\begin{proof}
We include the comparison from \cite[Section 4]{III} since we need its differential form. Varying the upper end gives
\[
 \partial_L Z_L(x)=dP_+,\qquad \partial_L P_-=rP_+,\qquad
 \partial_L f=k_0(f_0-f),\qquad k_0=P_+/A.
\]
At $x=L$ the partial derivative vanishes. Hence $f_0'=f_x(L,L)$ and the quotient rule gives
\[
 d f_0'=k'(L)+\int_0^L k'(L-y)Z_L(y)(f(y,L)-f_0(L))\,dy .
\]
At small $L$ the integral is $O(L^2)$ and $k'(L)\sim-2L/\pi$. Up to a first zero of $f_0'$, solve
\[
 \partial_L(f-f_0)=-k_0(f-f_0)-f_0'
\]
from $L=x$ forwards. This gives strict positivity in the interior, including at the putative first zero. The integral identity would still give $f_0'<0$. This proves the sign everywhere, and backward integration gives the exterior comparison.
\end{proof}

The following quantitative version will be useful. In the exterior put
\[
 p_-=H_0 P_-/A,\qquad m_0=\frac{u+c}{2c}=\frac{M+1}{2}.
\]
The lower bound below loses its force for $M\geq3$. In this range the velocity estimate will follow directly from the equation of state.

\begin{samepage}
\begin{lem}\label{speedcompare}
For every $x>L$ we have
\[
 p_0(2-m_0)\leq p_-<p_0 .
\]
Both comparisons become equalities at $x=L$.
\end{lem}
\end{samepage}

\begin{proof}
Keep $x$ fixed, put $V=u-c$, $F_0=f_0-f$ and differentiate in $L$. By Lemma \ref{basics} we have
\[
 u'=-1/2-k_0 V,\qquad
 V'=-k_0V-(1-p_0),\qquad
 F_0'=-k_0 F_0+f_0' .
\]
Both $V$ and $F_0$ vanish at $L=x$. Now $f_0=p_0/(H_0d)$ gives
\[
 -f_0'=(1-p_0)\frac{f_0}{H_0}-\frac{p_0'}{H_0d}
 \leq (1-p_0)\frac{f_0}{H_0}.
\]
In the integrals obtained by solving backwards from $x$, the factor $f_0/H_0$ on $[L,x]$ is bounded above by its value at $L$. This gives
\[
 F_0\leq V\frac{f_0}{H_0}.
\]
Multiply by $H_0d$ to get the first bound. The second follows from Lemma \ref{ratio}.
\end{proof}

\subsection*{Following the right endpoint}

We now keep $w=x-L$ fixed. The same derivatives, with the movement of $x$ included, have a different sign pattern.

\begin{samepage}
\begin{thm}\label{mach}
For every $w>0$ both $A^2+B^2$ and $M=U(Q+w)/c$ decrease with $L$ with strictly negative derivatives. Consequently $w_*$ decreases strictly in $Q$ and $M_*$ has strictly positive derivative in $\gamma$.
\end{thm}
\end{samepage}

\begin{proof}
Use a dot for the derivative in $L$ at fixed $w$. Proposition \ref{charges} gives
\[
 \dot A=P_--rA,\qquad \dot B=-P_-+rB,\qquad
 A\dot A+B\dot B=(A-B)(P_--r(A+B))<0 .
\]
For the last inequality use Lemma \ref{ratio}. By differentiating $W/Z$,
\[
 \dot u=\frac12-(u+c)\frac{P_-}A,\qquad
 c\dot M=\frac12\big(1-2m_0 p_--(2m_0-1)\alpha\big).
\]
The desired strict sign is equivalent to
\[
 m_0p_-+\alpha(m_0-1)>p_0 .
\]
For $1<m_0\leq2$, subtract $p_0$ and use Lemma \ref{speedcompare}. The result is bounded below by
\[
 (m_0-1)(1-2p_0-p_0(m_0-1))>0 .
\]
For $m_0\geq2$ use $\alpha>1/2$ and $p_->0$.

Put $T=A^2+B^2$. At fixed $L$ we have $T_w<0$ and $M_w>0$. Differentiating first the constraint $T(L,w_*(L))=1$ and then the speed along this curve gives
\[
 w_*'=-\frac{\dot T}{T_w}<0,\qquad
 \frac{d}{dL}M(L,w_*(L))=\dot M+M_w w_*'<0 .
\]
Thus both the change of gas at fixed $w$ and the motion of the critical point lower the Mach number. Finally $\gamma=1/n$ has strictly negative derivative in $L$.
\end{proof}

This proof also applies to every fixed level $\mu_*\in(0,1)$ throughout its interval of existence. The choice $1/2$ has the advantage that the level exists at every finite coupling and has a direct interpretation for a momentum integral.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\draw[black!10,very thin](0.3724,0)--(0.3724,4);
\draw[black!60,thin](0.3724,0)--(0.3724,-0.065);
\node[inner sep=1pt,anchor=north] at (0.3724,-0.1){$10^{-2}$};
\draw[black!10,very thin](1.5737,0)--(1.5737,4);
\draw[black!60,thin](1.5737,0)--(1.5737,-0.065);
\node[inner sep=1pt,anchor=north] at (1.5737,-0.1){$10^{-1}$};
\draw[black!10,very thin](2.775,0)--(2.775,4);
\draw[black!60,thin](2.775,0)--(2.775,-0.065);
\node[inner sep=1pt,anchor=north] at (2.775,-0.1){$1$};
\draw[black!10,very thin](3.9763,0)--(3.9763,4);
\draw[black!60,thin](3.9763,0)--(3.9763,-0.065);
\node[inner sep=1pt,anchor=north] at (3.9763,-0.1){$10$};
\draw[black!10,very thin](5.1776,0)--(5.1776,4);
\draw[black!60,thin](5.1776,0)--(5.1776,-0.065);
\node[inner sep=1pt,anchor=north] at (5.1776,-0.1){$10^{2}$};
\draw[black!60,thin](-0.065,0)--(0,0);
\node[inner sep=1pt,anchor=east] at (-0.105,0){$0$};
\draw[black!10,very thin](0,0.9804)--(5.55,0.9804);
\draw[black!60,thin](-0.065,0.9804)--(0,0.9804);
\node[inner sep=1pt,anchor=east] at (-0.105,0.9804){$0.25$};
\draw[black!50,dashed,thin](0,1.9608)--(5.55,1.9608);
\draw[black!60,thin](-0.065,1.9608)--(0,1.9608);
\node[inner sep=1pt,anchor=east] at (-0.105,1.9608){$0.5$};
\draw[black!10,very thin](0,2.9412)--(5.55,2.9412);
\draw[black!60,thin](-0.065,2.9412)--(0,2.9412);
\node[inner sep=1pt,anchor=east] at (-0.105,2.9412){$0.75$};
\draw[black!10,very thin](0,3.9216)--(5.55,3.9216);
\draw[black!60,thin](-0.065,3.9216)--(0,3.9216);
\node[inner sep=1pt,anchor=east] at (-0.105,3.9216){$1$};
\draw[black!60,thin](0,0)--(5.55,0);
\draw[black!60,thin](0,0)--(0,4);
\node[inner sep=1pt,anchor=north] at (2.775,-0.55){$M-1$};
\node[inner sep=1pt,anchor=south] at (0,4.13){$\mu_*$};
\draw[gold,line width=1.05pt] plot coordinates {
  (0.0108,0.0013)(1.1773,0.0124)(1.5324,0.0245)(1.8367,0.0438)(2.0903,0.0709)(2.3439,0.1145)
  (2.5468,0.1676)(2.6989,0.2223)(2.8511,0.294)(3.0032,0.3868)(3.1554,0.5052)(3.3076,0.6531)
  (3.409,0.7689)(3.5612,0.9669)(3.9162,1.486)(4.0684,1.6895)(4.1698,1.8055)(4.2205,1.8566)
  (4.2712,1.9028)(4.3727,1.981)(4.4741,2.0416)(4.5755,2.0871)(4.677,2.1205)(4.7784,2.1445)
  (4.9306,2.1679)(5.0827,2.1816)(5.2856,2.1912)(5.5392,2.1963)
};
\node[inner sep=1pt,gold] at (4.5769,1.2745){$Q=0.1$};
\draw[night,line width=1.05pt] plot coordinates {
  (0.0108,0.0151)(0.3658,0.0298)(0.6701,0.0532)(0.9237,0.086)(1.1266,0.1261)(1.3295,0.1841)
  (1.4309,0.2221)(1.5324,0.2676)(1.6845,0.3526)(1.8367,0.462)(1.9888,0.6007)(2.0903,0.7118)
  (2.1917,0.8389)(2.3439,1.06)(2.4453,1.2265)(2.5468,1.4059)(2.8511,1.9804)(3.0032,2.2557)
  (3.1047,2.4229)(3.2061,2.5729)(3.3076,2.7035)(3.409,2.8139)(3.5104,2.9048)(3.5612,2.9433)
  (3.6626,3.0078)(3.764,3.0575)(3.9162,3.1102)(4.0684,3.1434)(4.2205,3.1636)(4.4234,3.1785)
  (4.677,3.1869)(5.5392,3.1921)
};
\node[inner sep=1pt,night] at (3.8442,2.6863){$Q=1$};
\draw[sea,line width=1.05pt] plot coordinates {
  (0.0108,0.1391)(0.1629,0.1848)(0.2644,0.2229)(0.4165,0.2947)(0.518,0.3541)(0.6701,0.4642)
  (0.7716,0.5539)(0.873,0.6584)(0.9745,0.7791)(1.1266,0.9922)(1.228,1.1558)(1.3295,1.3354)
  (1.4816,1.6294)(1.8874,2.4534)(2.0396,2.7304)(2.141,2.8956)(2.2424,3.0432)(2.3946,3.2317)
  (2.5468,3.3826)(2.6989,3.5004)(2.8511,3.5904)(2.9525,3.6375)(3.054,3.6758)(3.1554,3.7067)
  (3.2568,3.7313)(3.3583,3.7507)(3.5104,3.7717)(3.764,3.792)(4.1191,3.8034)(5.5392,3.8081)
};
\node[inner sep=1pt,sea] at (1.6097,3){$Q=10$};
\draw[black!10,very thin](7.2882,0)--(7.2882,4);
\draw[black!60,thin](7.2882,0)--(7.2882,-0.065);
\node[inner sep=1pt,anchor=north] at (7.2882,-0.1){$10^{-3}$};
\draw[black!10,very thin](8.2585,0)--(8.2585,4);
\draw[black!60,thin](8.2585,0)--(8.2585,-0.065);
\node[inner sep=1pt,anchor=north] at (8.2585,-0.1){$10^{-2}$};
\draw[black!10,very thin](9.2288,0)--(9.2288,4);
\draw[black!60,thin](9.2288,0)--(9.2288,-0.065);
\node[inner sep=1pt,anchor=north] at (9.2288,-0.1){$10^{-1}$};
\draw[black!10,very thin](10.1991,0)--(10.1991,4);
\draw[black!60,thin](10.1991,0)--(10.1991,-0.065);
\node[inner sep=1pt,anchor=north] at (10.1991,-0.1){$1$};
\draw[black!10,very thin](11.1693,0)--(11.1693,4);
\draw[black!60,thin](11.1693,0)--(11.1693,-0.065);
\node[inner sep=1pt,anchor=north] at (11.1693,-0.1){$10$};
\draw[black!10,very thin](12.1396,0)--(12.1396,4);
\draw[black!60,thin](12.1396,0)--(12.1396,-0.065);
\node[inner sep=1pt,anchor=north] at (12.1396,-0.1){$10^{2}$};
\draw[black!10,very thin](7.23,0.6845)--(12.78,0.6845);
\draw[black!60,thin](7.165,0.6845)--(7.23,0.6845);
\node[inner sep=1pt,anchor=east] at (7.125,0.6845){$10^{-1}$};
\draw[black!10,very thin](7.23,1.5093)--(12.78,1.5093);
\draw[black!60,thin](7.165,1.5093)--(7.23,1.5093);
\node[inner sep=1pt,anchor=east] at (7.125,1.5093){$1$};
\draw[black!10,very thin](7.23,2.334)--(12.78,2.334);
\draw[black!60,thin](7.165,2.334)--(7.23,2.334);
\node[inner sep=1pt,anchor=east] at (7.125,2.334){$10$};
\draw[black!10,very thin](7.23,3.1588)--(12.78,3.1588);
\draw[black!60,thin](7.165,3.1588)--(7.23,3.1588);
\node[inner sep=1pt,anchor=east] at (7.125,3.1588){$10^{2}$};
\draw[black!10,very thin](7.23,3.9835)--(12.78,3.9835);
\draw[black!60,thin](7.165,3.9835)--(7.23,3.9835);
\node[inner sep=1pt,anchor=east] at (7.125,3.9835){$10^{3}$};
\draw[black!60,thin](7.23,0)--(12.78,0);
\draw[black!60,thin](7.23,0)--(7.23,4);
\node[inner sep=1pt,anchor=north] at (10.005,-0.55){$\gamma$};
\node[inner sep=1pt,anchor=south] at (7.23,4.13){$M_*-1$};
\draw[berry,line width=1.05pt] plot coordinates {
  (12.7139,3.9035)(12.3281,3.4224)(12.0163,3.0425)(11.7385,2.716)(11.4932,2.4426)(11.2802,2.2216)
  (11.1012,2.0518)(10.912,1.8905)(10.7104,1.7387)(10.4954,1.5955)(10.2075,1.4253)(9.8999,1.2613)
  (9.5751,1.1005)(9.1666,0.9092)(8.6704,0.6862)(7.2635,0.0763)
};
\end{tikzpicture}\par\smallskip
\small Figure 2. On the left each gas crosses $\mu_*=1/2$ once as the speed increases. Reading off $M-1$ at the crossing gives the height $M_*-1$ for that coupling $\gamma$ on the right. Both horizontal axes and the right vertical axis are logarithmic.
\end{minipage}\end{center}

\section{The 2 coupling limits}

The critical point can escape in $2$ ways. At weak coupling the entire rapidity interval becomes long, but the distance of the critical point from the edge remains bounded. At strong coupling the interval shrinks to zero and the critical rapidity goes to infinity. We shall therefore keep $w=s-Q$ fixed in the first limit and $s\sqrt{2Q}$ fixed in the second.

\subsection*{A point in the edge profile}

Use $Q$ as parameter again. In this subsection partial derivatives in $Q$ keep $w$ fixed. Write
\[
 f(Q,w)=Z(Q+w;Q)/d,\qquad
 T_f(Q,w)=\int_0^w f(Q,v)\,dv .
\]
This $f$ is the normalized charge $A$. We summarize the inputs on the large interval in order to specify the accuracy needed below.

\begin{samepage}
\begin{lem}\label{edge}
There is a positive, strictly decreasing profile $H$, with $H(0)=1$, given by the large $Q$ limit of $f$. It satisfies
\[
 H(w)=\int_0^\infty k(w+y)H(-y)\,dy,\qquad
 H(w)\sim1/\sqrt{\pi w}\quad(w\to+\infty).
\]
With $T(w)=\int_0^wH$ and $I(w)=\int_0^w T$, uniformly on compact $w$ intervals we have
\[
 f=H+\frac{3T}{8Q}+o(Q^{-1}),\qquad
 \partial_Q T_f=-\frac{3I}{8Q^2}+o(Q^{-2}).
\]
Moreover $n\sim Q^2/4$, $d\sim\sqrt{\pi Q/2}$ and
\[
 c=\sqrt n-\frac1{4\pi}+o(1),\qquad
 \frac{dc}{dQ}=\frac12+\frac1{4\pi Q}+o(Q^{-1})
\]
as $Q\to\infty$.
\end{lem}
\end{samepage}

\begin{proof}
These are the large interval estimates of \cite[Sections 3, 5-7]{II} and \cite[Section 8]{III}. In detail, the limit $Q^2\partial_Q f\to-3T/8$ there gives the first expansion by integration to infinity and the second by integration in $w$. The last $2$ formulas follow from $c^2=n-\sqrt n/(2\pi)+o(\sqrt n)$ with the differentiated remainder of \cite[Section 6]{I}, since $dc/dQ=d\log c/d\log n$. Strict negativity of $H'$ on $[0,\infty)$ follows directly from the integral equation.
\end{proof}

Define $w_0>0$ by $H(w_0)=1/\sqrt2$ and let $\Psi=T/H$. In the constants that follow, unmarked evaluations are at $w_0$. Set
\[
 \eta=-\frac{T}{8H'},\quad b_0=\frac34\Psi,\quad
 v_1=\frac{3\eta}4\Psi'+\frac{\Psi}{8\pi}+\frac{15I}{32H}
                         -\frac9{32}\Psi^2 .
\]

\begin{samepage}
\begin{thm}\label{weak}
In the weak coupling limit,
\[
 w_*=w_0+\eta/Q+o(Q^{-1}),\qquad
 M_*=1+b_0\sqrt\gamma+\left(\frac{b_0}{4\pi}+\frac{v_1}2\right)\gamma
          +o(\gamma).
\]
In particular $w_*(Q)>0.66$ for every $Q>0$.
\end{thm}
\end{samepage}

\begin{proof}
Differentiate $P(Q+w)=dT_f$ at fixed $w$. In terms of the derivative at fixed $s$ the left hand side has derivative $P_Q+Z$. Thus
\[
 B=f-\frac{d'}dT_f-\partial_Q T_f,\qquad
 (u-c)f=\frac{1+c'}2T_f-c\,\partial_Q T_f ,
\]
where primes denote total derivatives in $Q$. The second identity uses $P_Q=(P-W)/c$. By Lemma \ref{edge} and $d'/d=(1-c')/(2c)$ we obtain
\[
 A=H+\frac{3T}{8Q}+o(Q^{-1}),\qquad
 B=H-\frac{T}{8Q}+o(Q^{-1}).
\]
Consequently
\[
 \frac{A^2+B^2}2=H^2+\frac{HT}{4Q}+o(Q^{-1}).
\]
At points just below and above $w_0$ the expression lies on opposite sides of $1/2$ for all large $Q$. This first gives $w_*\to w_0$. Applying the mean value theorem to $H^2$ gives the stated displacement with coefficient $\eta$.

Next $T_f=T+3I/(8Q)+o(Q^{-1})$. At fixed $w$ the numerator of $u-c$ in the second identity is
\[
 \frac34 T+\frac1Q\left(\frac{T}{8\pi}+\frac{15 I}{32}\right)+o(Q^{-1}).
\]
Dividing by $f$ and evaluating at $w_*$ gives $u_*-c=b_0+v_1/Q+o(Q^{-1})$, with $u_*=cM_*$. Use $1/c=\sqrt\gamma+\gamma/(4\pi)+o(\gamma)$ and $1/Q\sim\sqrt\gamma/2$ to conclude.

For the numerical inequality we give the verification below. It yields $w_0>0.66$. The decrease of $w_*$ proved in the first part of Theorem \ref{mach} gives the assertion.
\end{proof}

A short check at the origin suffices for the bound used in the next section. From \cite[Section 11]{III}, with $\mathsf B_j$ denoting Bernoulli numbers and $h_j=H^{(j)}(0)$,
\[
 h_0=1,\qquad
 jh_j=-\sum_{l=1}^j\frac{(2\pi)^l\mathsf B_{l+1}}{l+1}\,h_{j-l},
 \qquad |h_j|/j!\leq j+1 .
\]
The bound also follows by factoring the $2$ poles of $k$ in Lemma \ref{edge}. After degree $70$ the error at $0\leq w<1$ is at most
\[
 w^{71}\frac{72-71w}{(1-w)^2}.
\]
Computing the rational coefficients $h_j/(2\pi)^j$ and bounding $\pi$ between $3.141592653589$ and $3.141592653590$ gives
\[
 0.70757<H(0.66)<0.70758,\qquad 0.70414<H(0.67)<0.70415 .
\]
The calculation is included in \texttt{certificate.py}. With $b_1=b_0/(4\pi)+v_1/2$, further decimal values, given for orientation, are
\[
 \begin{array}{c|rrrr}
 &w_0&\eta&b_0&b_1\\ \hline
 &0.66134768&0.20268754&0.59151606&0.14513202 .
 \end{array}
\]

\subsection*{Far outside a small interval}

Put $\lambda=1/\pi$ and return to $L=2Q$. At any fixed exterior rapidity the limit at $L=0$ gives $A=1$ and $B>0$. To reach the unit circle we must go far enough that $B^2$ compensates the small decrease of $A^2$ from $1$.

\begin{samepage}
\begin{thm}\label{strong}
With $y_0=\sqrt{2\lambda}$ and $\kappa=5\lambda/4+1/(12\lambda)$, the critical rapidity satisfies
\[
 s_*=Q+w_*=\frac{y_0}{\sqrt L}\left(1+\kappa L+O(L^2)\right).
\]
In particular as $\gamma\to\infty$ the critical Mach number satisfies
\[
 M_*=\frac{\gamma^{3/2}}{\pi^2}
 \left[1+\left(\frac{15}2+\frac{\pi^2}6\right)\frac1\gamma
       +O(\gamma^{-2})\right].
\]
The critical current $J_*=nu_*$ is equivalent to $1/(\pi\sqrt\gamma)$.
\end{thm}
\end{samepage}

\begin{proof}
On the small interval $k(s-t)=\lambda+O(L^2)$. The geometric series gives, uniformly inside,
\[
 Z=1+\lambda L+\lambda^2 L^2+O(L^3),\quad
 n=\frac{\lambda L}{2}(1+\lambda L+O(L^2)),\quad
 c=\frac L2(1-\lambda L+O(L^2)).
\]
Set $s=y/\sqrt L$ with $y$ in an arbitrary compact subinterval of $(0,\infty)$. Substituting once in the exterior equation gives
\[
 Z(s)=1+\frac{\lambda L^2}{y^2}+O(L^3),\qquad
 U(s)=\frac y{\sqrt L}(1+O(L^2)).
\]
For the latter use $W(t)=O(L)$ on the inside. To expand $B$, use the representation
\[
 B(s)=\int_s^\infty (R_+(v)+R_-(v))\,dv .
\]
The sum of resolvent columns is the convolution of $k$ with a symmetric positive measure on $[-Q,Q]$. The measure consists of the $2$ endpoint masses of weight $1$ and the density $R_++R_-$ on the interval. Its mass is $2d$ and its first moment is zero. Taylor expansion of $\int_s^\infty k(v-t)\,dv$ gives
\[
 B=2d\lambda\left(\frac{\sqrt L}{y}-\frac{L^{3/2}}{3y^3}
             +O(L^{5/2})\right).
\]
The quadratic error due to translation is $O(dL^2/s^3)$. Combining the expansions gives
\[
 \begin{split}
 A^2+B^2-1={}&L\left(-2\lambda+\frac{4\lambda^2}{y^2}\right)\\
 &+L^2\left(\lambda^2+\frac{2\lambda}{y^2}
       +\frac{8\lambda^3}{y^2}-\frac{8\lambda^2}{3y^4}\right)+O(L^3).
 \end{split}
\]
The first coefficient changes sign at $y_0$, with derivative $-4\lambda/y_0$. The second there equals $5\lambda^2+1/3$. Bracketing the root first and substituting back gives the expansion of $s_*$. Now
\[
 M_*=2y_0 L^{-3/2}\left(1+(\kappa+\lambda)L+O(L^2)\right),\qquad
 L=\frac{2\pi}{\gamma}\left(1-\frac2\gamma+O(\gamma^{-2})\right).
\]
This proves both remaining assertions.
\end{proof}

Thus taking the impenetrable limit at a fixed Mach number loses the critical point altogether. In this limit the particle edge of the free fermion density response is a step. The growth of $M_*$ tells us how large a velocity is needed to retain the transition at strong but finite coupling.

\begin{center}\begin{minipage}{\linewidth}\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$Q$&$\gamma$&$c$&$w_*$&$M_*$&$J_*$\\
\midrule
0.005&626.319&0.00498&8.0263&1611.304&0.01282\\
0.020&155.080&0.01975&4.0733&207.153&0.02638\\
0.100&29.429&0.09375&1.9176&21.236&0.06765\\
0.250&10.642&0.21408&1.2886&6.807&0.13693\\
0.500&4.5267&0.38245&0.9996&3.452&0.29161\\
1&1.7254&0.67722&0.8370&2.134&0.83761\\
2&0.5862&1.22399&0.7523&1.557&3.25061\\
5&0.1214&2.78940&0.6992&1.225&28.1556\\
10&0.0340&5.34107&0.6807&1.114&174.913\\
20&0.00912&10.39405&0.6712&1.058&1206.20\\
50&0.00153&25.46535&0.6653&1.023&17005.9\\
\bottomrule
\end{tabular}

\smallskip
Table 1. Critical speeds and currents. As $Q$ increases the Mach number $M_*$ falls, but the density and sound speed rise enough for the current $J_*=ncM_*$ to increase.
\end{minipage}\end{center}

\section{Following a stationary current}

An observer moving through a sequence of uniform gases can change the speed independently of the density. A stationary gas in a guide imposes the constraint $nu=J$. For example, on lowering the density at fixed current, both the Mach number and the critical Mach number increase. We must decide which one grows faster at their intersection.

We will prove that the function
\[
 J_*(L)=n(L)c(L)M_*(1/n(L))
\]
has strictly positive derivative. This is equivalent to transversality with the correct sign at every intersection. It does not assert monotonicity of the exponent along the whole flow.

\subsection*{Reduction to an endpoint inequality}

Keep the variables of Section 3 and write
\[
 E_0=P_+-P_->0,\qquad G_0=P_++P_- .
\]
We need to know how fast the point on the critical circle can move back towards the edge.

\begin{samepage}
\begin{lem}\label{suff}
At $w=w_*$ a sufficient condition for $J_*'(L)>0$ is
\[
 (1+M) B G_0>2r(A^2-B^2).
\]
Here $M$ is taken at the critical point.
\end{lem}
\end{samepage}

\begin{proof}
Implicit differentiation of $A^2+B^2=1$ gives
\[
 -w_*'=\frac{(A-B)(r(A+B)-P_-)}{A E_0+B G_0}
       <\frac{r(A^2-B^2)}{A E_0+B G_0}.
\]
On the other hand, with $p_-=2cP_-/A$ as before,
\[
 U_s=1-p_-+\frac{(u-c)E_0}{A},\qquad
 \frac{J_*'}n=\frac{1+M}{2}(1-p_-)+w_*' U_s .
\]
Multiply the desired inequality by $2(AE_0+BG_0)/(1-p_-)$ and use the upper bound for $-w_*'$. The terms independent of $E_0$ are controlled by the hypothesis. For the others it suffices to have
\[
 (1+M)A^2(1-p_-)>2r(A^2-B^2)(u-c) .
\]
This follows from $p_-<p_0<1/4$ and $2r(u-c)=p_0(M-1)$.
\end{proof}

All the integral equations can now be removed from the sufficient condition. For $L,w>0$ define
\[
 \begin{split}
 x&=L+w,\qquad z=x+1/x,\qquad
 g_0(v)=\frac{\arctan v}{\pi},\\
 R_0&=\max\left(2L,\left[k(L)+\frac{g_0(L)}{\pi-2\arctan(L/2)}\right]^{-1}\right),\\
 m_1&=\max(3,R_0/L-1),\qquad
 e=g_0(L)+g_0(w)-g_0(L+w),\\
 b_2&=\max\left(e(2-e),
 \left[2(1+g_0(L))g_0\left(\frac1{w+L/2}\right)\right]^2\right).
 \end{split}
\]

\begin{samepage}
\begin{lem}\label{elem}
At the critical point,
\[
 B^2\geq b_2,\qquad G_0\geq B/z,\qquad
 \frac{1+M}{2r}\geq R_0+m_1w .
\]
Thus it suffices to show $b_2(2+(R_0+m_1w)/z)>1$.
\end{lem}
\end{samepage}

\begin{proof}
The difference $P_+-P_-$ is at least $k(w)-k(w+L)$ by the positive half-interval equation of Lemma \ref{basics}. Integration gives $1-A\geq e$. Since $0<e<1$ we get $B^2=1-A^2\geq e(2-e)$. Use next the measure of mass $2d$ in the proof of Theorem \ref{strong}. The kernel tail $g_0(1/v)$ is convex for $v>0$. Jensen's inequality gives $B\geq 2d g_0(1/s)$, and $d\geq1+g_0(L)$ by the first iterate.

For the comparison with $G_0$ use the same measure without changing its argument. The ratio of the kernel tail to the kernel at $v$ is
\[
 (1+v^2)\arctan(1/v).
\]
It increases on $v\geq0.66$, since $2v\arctan(1/v)-1$ is positive there. Indeed $v\arctan(1/v)$ is increasing and the check at $0.66$ is included in the code. All arguments lie between $w>0.66$ and $x$. The ratio is at most $(1+x^2)/x=z$.

We have $1/r\geq 2L$ by the endpoint bound in Section 3. Bounding $R_L$ by the geometric series with ratio $2g_0(L/2)$ and substituting once at the opposite ends gives
\[
 r\leq k(L)+\frac{g_0(L)}{\pi-2\arctan(L/2)} .
\]
Finally $U_s\geq1-p_0$ on the exterior by the formula in Lemma \ref{suff}. Hence
\[
 \frac{1+M}{2r}\geq\frac1r+(1/p_0-1)w
       \geq R_0+m_1w ,
\]
using $2c<L$ and $p_0<1/4$. The last assertion now follows from $A^2-B^2=1-2B^2$.
\end{proof}

\subsection*{A finite check}

The inequality just obtained has some slack. We include the details of the verification so that the part requiring a computer concerns only elementary functions of $2$ variables. In particular we need no interval inversion of integral operators.

\begin{samepage}
\begin{lem}\label{boxes}
For $L>0$, $w\geq0.66$,
\[
 b_2\left(2+\frac{R_0+m_1 w}{z}\right)>1 .
\]
This inequality holds on the whole indicated region without imposing the critical point equation.
\end{lem}
\end{samepage}

\begin{proof}
First suppose $w\geq4$. Then $z\leq17x/16$ and $R_0+m_1w\geq2x$. If $L\geq1$, we have $e\geq1/4-1/(4\pi)>0.17$, by bounding the omitted tail of $\arctan w$. Thus $b_2>0.31$, which suffices. For $L\leq1$ use
\[
 L(1/4-1/(17\pi))\leq e\leq1/4,\qquad b_2>0.40 L .
\]
Here $\arctan L\geq\pi L/4$ and the derivative of $\arctan$ on $[w,w+L]$ is at most $1/17$. The crude bound $r\leq1/(\pi-L)$ also holds for the expression inside the inverse in $R_0$, since
\[
 k(L)+g_0(L)/(\pi-2\arctan(L/2))\leq1/\pi+(L/\pi)/(\pi-L).
\]
It follows that $R_0+m_1 w\geq(\pi/L-2)x$, giving the claim.

For $L\geq4$ the same bound $z\leq17x/16$ holds and $e\geq e(4,0.66)>0.17$ by monotonicity in both arguments. If $L\leq0.01$ and $w\leq4$, the second term defining $b_2$ exceeds $0.15^2$. Also $z/w<3.32$ and $m_1>300$.

Here are the details for the remaining rectangle. On a box $[l,h]\times[t,v]$ use the lower bounds
\[
 \begin{split}
 R_1&=\max\left(2l,\left[k(l)+\frac{g_0(h)}{\pi-2\arctan(h/2)}\right]^{-1}\right),\\
 m_2&=\max(3,R_1/h-1),\qquad e_1=e(l,t),\\
 b_3&=\max\big(e_1(2-e_1),[2(1+g_0(l))g_0(1/(v+h/2))]^2\big) .
 \end{split}
\]
Bound $z$ above by the larger endpoint value of $y+1/y$ for $y=l+t,h+v$. Stop when the resulting lower bound exceeds $1.01$. Otherwise halve the interval with the greater ratio of endpoints, the first one in case of equality. Starting with $[0.66,4]$ in the second coordinate, we obtain the following counts.
\begin{center}\begin{minipage}{\linewidth}\centering
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$L$ interval&$.01$--$.1$&$.1$--$.3$&$.3$--$.6$&$.6$--$1$&$1$--$1.5$&$1.5$--$2$&$2$--$4$\\
\midrule
Final boxes&12&32&36&24&14&9&7\\
Greatest depth&5&7&8&8&9&7&6\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}
The file \texttt{certificate.py} works with rational numbers. For $\arctan$ it reduces first by reciprocation and then, if necessary, by subtracting $\pi/4$. On arguments of absolute value at most $1/2$ it brackets by the series through degrees $37$ and $39$. The bounds on $\pi$ are checked with Machin's formula. This proves the inequality.
\end{proof}

We can now state the fixed current result in terms of the drop in potential. Normalize the chemical potential by $\mu_{\rm ch}(0)=0$. Since $c^2=n\,d\mu_{\rm ch}/dn$, we have
\[
 \frac{d\mu_{\rm ch}}{dQ}=\frac{c^2}n\frac{dn}{dQ}=c .
\]

\begin{samepage}
\begin{thm}\label{current}
The critical current $J_*(L)$ is an analytic diffeomorphism of $(0,\infty)$ onto itself with positive derivative. At fixed $J>0$ let $q$ solve $n(q)c(q)=J$, using the rapidity $Q$ as argument. Define the potential drop by
\[
 {\cal D}=\mu_{\rm ch}(Q)+\frac{J^2}{2n(Q)^2}
       -\mu_{\rm ch}(q)-\frac{c(q)^2}2 .
\]
On $0<Q<q$ the level $\mu_*=1/2$ is attained at exactly one drop $\mathcal D_*(J)$. It is exceeded for every larger drop. Moreover
\[
 {\cal D}_*(J)\sim\frac1{2\pi^4J^2}\quad(J\downarrow0),\qquad
 {\cal D}_*(J)\longrightarrow\frac23 b_0^2\quad(J\to\infty)
\]
in the units of Section 1.
\end{thm}
\end{samepage}

\begin{proof}
Lemmas \ref{suff}--\ref{boxes} give the strict derivative. The limits follow from Theorems \ref{weak} and \ref{strong}, since $nc$ tends to infinity at the large end. At fixed $J$ the derivative of the drop with respect to $Q$ is $c-u^2/c<0$ on the particle side. The critical density lies below the sonic density since $M_*>1$. At smaller densities $J>J_*$, giving the asserted direction by Proposition \ref{analytic}. In the dilute limit at fixed $J$, $u=J/n\to\infty$ and $s\to\infty$. The equations then give $A\to1$, $B\to0$, so that $\mu_*\to1/2$ from above.

At small critical current, $Ju_*=nu_*^2\to1/\pi^2$ by Theorem \ref{strong}. Both chemical potentials and $c(q)$ tend to zero. At large current $V=J/n-c$ has derivative $-u/c-c'$ and vanishes at $q$. Its value at the critical point tends to $b_0$ by Theorem \ref{weak}. Hence $q-Q$ stays bounded there. On any such bounded interval $V'=-3/2+o(1)$ uniformly, so $q-Q\to2b_0/3$. Integrating $\mathcal D'=-2V-V^2/c$ gives the second limit.
\end{proof}

The limiting drop is about $0.23326$. At a fixed current the transition can occur very close to the sonic point. A local equilibrium model still needs a slowly varying background for observations at individual positions to have this interpretation.

\section{Inverting the normalized charges}

The critical points satisfy $A^2+B^2=1$. Can $2$ different gases give the same point on this arc? The earlier inversion \cite[Theorem C]{III} used $X,Y$. Here we know only $A=X/d$ and $B=dY$, and the scale $d=Z(Q)$ depends on the very gas we are trying to identify.

We will show that the normalized charges range freely over the open triangle $0<B<A<1$, each point occurring once. A bound on the derivative of the resolvent between the endpoints will ensure that the Jacobian keeps its sign at small lengths. For larger lengths the derivative itself is negative.

\begin{samepage}
\begin{lem}\label{rprime}
With the prime denoting differentiation in $L$, one has
\[
 r'/r^2<e^{-L}
\]
for all $L>0$. In fact $r'<0$ for $L\geq0.3$.
\end{lem}
\end{samepage}

\begin{proof}
The formula for $df_0'$ in Lemma \ref{ratio} shows that $r'-r^2\leq k'(L)$. For $0<L\leq0.3$, use $r\leq1/(\pi-L)$ to get
\[
 -k'(L)/r^2\geq\frac{2L(\pi-L)^2}{\pi(1+L^2)^2}>L .
\]
This proves the claim there since $1-L<e^{-L}$. For $0.3\leq L\leq1.5$ use the same one-step bound as in Lemma \ref{elem}. On $v\leq L\leq w$ we have
\[
 r^2\leq\left(k(v)+\frac{g_0(w)}{\pi-2\arctan(w/2)}\right)^2,\quad
 -k'(L)\geq\min(-k'(v),-k'(w)).
\]
Here are outward bounds, checked by the same rational procedure as before.
\begin{center}\begin{minipage}{\linewidth}\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$[v,w]$&$[.3,.6]$&$[.6,1]$&$[1,1.25]$&$[1.25,1.5]$\\
\midrule
Upper bound on $r^2$&.130&.121&.091&.086\\
Lower bound on $-k'$&.160&.159&.121&.090\\
\bottomrule
\end{tabular}
\end{minipage}\end{center}

For clarity we detail how to deduce the remaining sign from the half-line representation in \cite[Section 10]{II}. That proof gives
\[
 r(L)=\sum_{j\geq0}G_L^{2j+1}(0,0),\qquad
 G_L(x,y)=\phi(L+x+y),\quad x,y>0 ,
\]
where the kernel extends continuously to zero and $\phi>0$ on $[1.5,\infty)$. We use the representation and estimates of the same proof,
\[
 \pi\phi(v)=\int_0^5 e^{-vt}w_1(t)\,dt+\eta_1(v),\qquad
 v^2|\eta_1'(v)|\leq3.12(5v+\sqrt2)e^{-5v}.
\]
The weight exceeds $0.29\cdot0.64$ on $(0,2)$, is positive on $(2,\pi)$ and is bounded below by $-0.7$ up to $5$. In particular
\[
 \begin{split}
 -\pi v^2\phi'(v)\ \geq\ &
 0.29\cdot0.64\big(1-(1+2v)e^{-2v}\big)\\
 &-0.7(1+\pi v)e^{-\pi v}-3.12(5v+\sqrt2)e^{-5v}>0 .
 \end{split}
\]
The lower bound increases from a positive value at $1.5$. Thus every term of the series for $r$ decreases. Subtract the first term before taking difference quotients to obtain $r'\leq\phi'<0$, without differentiating an infinite sum.
\end{proof}

There is an interesting loss of a sign if we try to use only the monotonicity of the original charges. We must compare the $2$ endpoints at the same exterior point. To do so we vary $L$ with $x$ fixed.

\begin{samepage}
\begin{lem}\label{jac}
In the variables $x=L+w>L$, $L>0$, set
\[
 G=C+D\frac{P_-}{P_+}-\frac{P_-}{r}.
\]
Then $G>0$ and the derivative of $D$ in $L$ at fixed $C$ is $-rG$.
\end{lem}
\end{samepage}

\begin{proof}
At fixed $L$ we have $C_x=-P_+$, $D_x=P_-$. At fixed $x$, Proposition \ref{charges} and the translated resolvent equation give
\[
 C_L=P_+-rD,\qquad D_L=-rC,\qquad
 (P_-)_L=rP_+,\qquad (P_+)_L=rP_--(P_+)_x .
\]
For the last identity translate by the right endpoint, so that a derivative at fixed $w$ adds only the left endpoint. Substituting $dx/dL=(P_+-rD)/P_+$ at fixed $C$ proves the derivative formula.

We have $(P_+)_x<0$ by differentiating the kernel in the exterior. Also
\[
 P_-\geq e^{-L}P_+ .
\]
Indeed $|(\log k)'|\leq1$ gives $k(y)\geq e^{-L}k(y-L)$ on the whole line. Apply the positive inverse on $[0,L]$ and then extend to $x>L$.

At fixed $x$ differentiate the proposed comparison directly. The result is
\[
 G_L=\frac{P_-}{P_+}\left(-rG-P_-+
            D\frac{(P_+)_x}{P_+}+P_+\frac{r'}{r^2}\right).
\]
The last $3$ terms in parentheses have strictly negative sum by Lemma \ref{rprime}. At $L=x$ we have $C=1,D=0,P_-=r$, so $G=0$. Solving the scalar equation backwards to $L<x$ proves strict positivity.
\end{proof}

We are now ready to determine the image of the entire particle sheet.

\begin{samepage}
\begin{thm}\label{triangle}
On the entire particle sheet the map
\[
 (Q,s)\longmapsto(A,B)=\big(Z(s)/d,dY(s)\big)
\]
is a real analytic diffeomorphism from $0<Q<s$ onto $0<B<A<1$.
\end{thm}
\end{samepage}

\begin{proof}
In $(C,D)$ coordinates the proposed range is
\[
 0<C<1,\qquad 0<D<\min(C,1-C).
\]
At fixed $L$ the coordinate $C$ decreases from $1$ to $1/(2d)$ as $w$ increases from zero to infinity. Fix $0<C<1$. Since $d$ increases from $1$ to infinity, the lengths admitting this $C$ form an interval $(L_0,\infty)$. By Lemma \ref{jac} the other coordinate $D$ decreases strictly along this interval.

If $C<1/2$, the lower endpoint is given by $d(L_0)=1/(2C)$. The distance $w$ tends to infinity there, giving $D\to C$. For $C=1/2$ the same conclusion holds at zero length. For $C>1/2$, the zero length formulas are
\[
 C=1-\arctan(w)/\pi,\qquad D=\arctan(w)/\pi .
\]
They give $D\to1-C$. These assertions follow by bracketing with fixed finite values of $w$ and using $P_\pm$ in the zero length limit. As $w\to\infty$ the estimates on the tail of the kernel hold uniformly on bounded intervals of $L$.

At the other end, $w$ stays bounded. Indeed at fixed $w$ the length derivative of $C$ is $-rD<0$, and $C$ decreases with $w$. Thus $w$ decreases along a level of $C$. Now
\[
 D=\int_0^w R_L(L+t,0)\,dt\leq wr
\]
by Lemma \ref{ratio} and $A\leq1$. This tends to zero since $r\leq1/(2L)$. This proves bijectivity. The Jacobian does not vanish by $C_x<0$ and Lemma \ref{jac}, and the analytic inverse function theorem applies.
\end{proof}

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\fill[sea!9](0,0)--(4.34,0)--(4.34,4.34)--cycle;
\fill[gold!12](4.34,4.34)--(4.34,0) arc (0:45:4.34)--cycle;
\draw[black!60,thin](0,0)--(0,-0.065);
\node[inner sep=1pt,anchor=north] at (0,-0.1){$0$};
\draw[black!60,thin](1.085,0)--(1.085,-0.065);
\node[inner sep=1pt,anchor=north] at (1.085,-0.1){$0.25$};
\draw[black!60,thin](2.17,0)--(2.17,-0.065);
\node[inner sep=1pt,anchor=north] at (2.17,-0.1){$0.5$};
\draw[black!60,thin](3.255,0)--(3.255,-0.065);
\node[inner sep=1pt,anchor=north] at (3.255,-0.1){$0.75$};
\draw[black!60,thin](4.34,0)--(4.34,-0.065);
\node[inner sep=1pt,anchor=north] at (4.34,-0.1){$1$};
\draw[black!60,thin](-0.065,1.085)--(0,1.085);
\node[inner sep=1pt,anchor=east] at (-0.105,1.085){$0.25$};
\draw[black!60,thin](-0.065,2.17)--(0,2.17);
\node[inner sep=1pt,anchor=east] at (-0.105,2.17){$0.5$};
\draw[black!60,thin](-0.065,3.255)--(0,3.255);
\node[inner sep=1pt,anchor=east] at (-0.105,3.255){$0.75$};
\draw[black!60,thin](-0.065,4.34)--(0,4.34);
\node[inner sep=1pt,anchor=east] at (-0.105,4.34){$1$};
\draw[black!60,thin](0,0)--(4.34,0);
\draw[black!60,thin](0,0)--(0,4.34);
\node[inner sep=1pt,anchor=north] at (2.17,-0.55){$A$};
\node[inner sep=1pt,anchor=south] at (0,4.47){$B$};
\draw[black!50,thin](0,0)--(4.34,4.34);
\draw[black!50,thin](4.34,0)--(4.34,4.34);
\draw[black!80,dashed,line width=.68pt](4.34,0) arc (0:45:4.34);
\draw[gold,line width=1.05pt] plot coordinates {
  (4.34,4.34)(4.3027,3.908)(4.245,3.4449)(4.1771,3.0024)(3.9793,1.8333)(3.8997,1.2842)
  (3.8652,0.9851)(3.8357,0.6446)(3.818,0.3063)(3.8127,0.0006)
};
\draw[gold,line width=1.05pt](5.23,3.91)--(5.85,3.91);
\node[inner sep=1pt,anchor=west,gold] at (6.09,3.91){$Q=0.2$};
\draw[night,line width=1.05pt] plot coordinates {
  (4.34,4.34)(4.0835,3.8183)(3.5558,2.7998)(3.3677,2.4273)(3.1841,2.0421)(3.1,1.8538)
  (2.9557,1.5003)(2.897,1.3391)(2.8055,1.0532)(2.7714,0.9287)(2.7218,0.7153)(2.6907,0.5451)
  (2.6658,0.357)(2.6512,0.1712)(2.6468,0.0009)
};
\draw[night,line width=1.05pt](5.23,3.42)--(5.85,3.42);
\node[inner sep=1pt,anchor=west,night] at (6.09,3.42){$Q=1$};
\draw[sea,line width=1.05pt] plot coordinates {
  (4.34,4.34)(3.2867,3.0933)(2.7225,2.4097)(2.3111,1.8836)(2.1904,1.7205)(1.9815,1.4219)
  (1.8937,1.2873)(1.7499,1.0473)(1.6434,0.8438)(1.5676,0.6729)(1.4962,0.4698)(1.4585,0.3203)
  (1.4335,0.1614)(1.4249,0.0017)
};
\draw[sea,line width=1.05pt](5.23,2.93)--(5.85,2.93);
\node[inner sep=1pt,anchor=west,sea] at (6.09,2.93){$Q=5$};
\draw[draw=black!70,fill=white,line width=.65pt](4.34,4.34) circle(2pt);
\draw[black!80,dashed,line width=.68pt](5.23,2.28)--(5.85,2.28);
\node[inner sep=1pt,anchor=west] at (6.09,2.28){$A^2+B^2=1$};
\filldraw[fill=gold!12,draw=black!20,very thin](5.23,1.45) rectangle (5.85,1.69);
\node[inner sep=1pt,anchor=west] at (6.09,1.57){Finite cusp};
\filldraw[fill=sea!9,draw=black!20,very thin](5.23,0.92) rectangle (5.85,1.16);
\node[inner sep=1pt,anchor=west] at (6.09,1.04){Power divergence};
\end{tikzpicture}\par\smallskip
\small Figure 3. Start at the sonic corner $(1,1)$ and increase $M$ at fixed $Q$. Each curve crosses the dashed arc once on its way to $B=0$. The peak is a finite cusp before the crossing, a logarithm on the arc and a power divergence beyond it.
\end{minipage}\end{center}

This proof gives a practical inversion with $2$ scalar searches. At a trial length find the unique $w$ at the specified value of $C$. Vary the length by bisection until $D$ takes the observed value. Near the sonic corner the curves in Figure 3 become close, so the conditioning of the inverse is a separate matter.

\begin{samepage}
\begin{cor}\label{rangeab}
The range of the ordered spectral exponents $(a,b)$ in the particle region is
\[
 0<b<a,\qquad \sqrt a+\sqrt b<1 .
\]
Every pair in this region determines the coupling $\gamma$ and the Mach number $M$ uniquely.
\end{cor}
\end{samepage}

\begin{proof}
The positive square roots recover $C,D$. Apply Theorem \ref{triangle} and use $\gamma=1/n(Q)$, $M=U(s;Q)/c(Q)$.
\end{proof}

The range is smaller than the triangle obtained by requiring just $a+b<1$. In particular $b<1/4$. This bound will keep a trigonometric factor away from zero in the spectral calculation.

\section{The peak and the inverse problem}

A structure factor is a spectral measure of the density. For example, in a box of length $\mathcal L$ one can start with
\[
 S(p,E)=\frac1{\mathcal L}\sum_\nu
 |\langle \nu|\rho_p|0\rangle|^2
 \delta(E-(E_\nu-E_0)),\qquad \rho_p=\sum_j e^{ipq_j}.
\]
We study the thermodynamic limit in a homogeneous gas. Different Fourier normalizations only multiply the expressions below by a common factor. The term at zero momentum is irrelevant. Parity in the rest frame and the Galilean energy shift give $S(p,\varepsilon+up)$ at laboratory momentum $-p$ in a gas moving to the right. This is the unsymmetrized spectrum, so the sign of $\varepsilon$ matters.

In particular $\mathcal R_u$ in the Introduction is the noise spectrum for a momentum window, or one contribution to a probe transition rate. For a spatial profile $V$ the window can be proportional to $|\widehat V|^2$ on the selected momenta. Linear response of the mean density involves the retarded susceptibility. Its absorptive part uses a difference between the spectra at opposite energy and momentum. A driven inhomogeneous gas also requires propagation from the source to the region observed. We keep the single spectral contribution explicit.

\subsection*{A sufficient law at fixed momentum}

Fix $u>c$ and use the particle branch. Let $p_t$ be the solution of $E_{\rm I}'(p_t)=u$. In a neighborhood of $p_t$ use $a(p),b(p),\mu(p)$ from Section 1 with $s=P^{-1}(p)$. Write $z=E-E_{\rm I}(p)$. Although the weight on the high energy side may be small, the Lieb I curve is not an upper bound on the energies of all many-body states of momentum $p$. Dropping that side changes the inverse problem.

\begin{samepage}
\begin{defn}\label{law}
We say that the local particle edge law holds if for each $p$ near $p_t$ the spectral measure is absolutely continuous in energy throughout $|z|<z_0$, including the edge itself, and a density satisfies, for $0<|z|<z_0$,
\[
 \begin{split}
 S(p,E_{\rm I}(p)+z)={}&S_0(p,z)+
    H_1(p)|z|^{-\mu(p)}
 \begin{cases}
  \sin(\pi a(p))& z<0,\\
  \sin(\pi b(p))& z>0
 \end{cases}\\
 &+R_1(p,z).
 \end{split}
\]
Here $S_0,H_1$ are $C^1$, $H_1(p_t)>0$ and for some $\beta>0$ the remainder satisfies
\[
 |R_1|+|z\,\partial_zR_1|\leq C_1|z|^{-\mu(p)+\beta}
\]
uniformly on the indicated neighborhood. We assume measurability and continuous differentiability in $z$ on either open side.
\end{defn}
\end{samepage}

The powers and the sine factors are those of Kitanine et al.\ \cite[Eq.~(4.29)]{KK}. In the notation there the common coefficient contains $\Gamma(1-a-b)$, the squared density form factor and the factors $(U-c)^{-a}(U+c)^{-b}$. For the problem of absolute prefactors see also Shashi et al.\ \cite{Sh}. Definition \ref{law} gives one sufficient test for the peak. For the gas itself we shall obtain the peak from the sum over states in Section \ref{fullsection}, without invoking this test. Knowing pointwise equivalents for each separate $p$ need not give estimates along the curves in the $(p,E)$ plane on which we integrate.

Take $W_0$ smooth, $W_0\geq0$, $W_0(p_t)>0$, supported sufficiently close to $p_t$. Define
\[
 \Delta=\varepsilon+B_{\rm I},\qquad
 I_u(\Delta)=\int W_0(p)S(p,up-B_{\rm I}+\Delta)\,dp .
\]
An additional contribution which is $C^1$ in $\Delta$ is harmless. From now on $a,b,\mu_*$ without momentum arguments are the values at $p_t$. Write
\[
 \theta=\frac12-\mu_*=a+b-\frac12,\qquad
 H_* = W_0(p_t)H_1(p_t)\sqrt{\frac{2}{E_{\rm I}''(p_t)}}.
\]
We have $-1/2<\theta<1/2$. We first give the elementary integration result underlying the calculation.

\begin{samepage}
\begin{lem}\label{modelintegral}
For $0<\mu<1$ and a fixed $l>0$, set
\[
 F(\Delta)=\int_{-l}^l|\Delta-x^2|^{-\mu}
 \big(s_-1_{x^2>\Delta}+s_+1_{x^2<\Delta}\big)\,dx .
\]
Put $\theta=1/2-\mu$. If $\theta\ne0$, then, for $t\downarrow0$,
\[
 F(\pm t)=s_-\frac{l^{2\theta}}\theta+L_\pm t^\theta+O(t),
\]
where the $2$ constants are
\[
 L_-=s_-\frac{\sqrt\pi\,\Gamma(\mu-1/2)}{\Gamma(\mu)},\qquad
 L_+=s_+\frac{\sqrt\pi\,\Gamma(1-\mu)}{\Gamma(3/2-\mu)}
      +s_-\frac{\Gamma(\mu-1/2)\Gamma(1-\mu)}{\sqrt\pi}.
\]
At $\theta=0$ the formulas become
\[
 \begin{aligned}
 F(-t)&=s_-\log(1/t)+2s_-\log(2l)+O(t),\\
 F(t)&=s_-\log(1/t)+2s_-\log(2l)+\pi s_++O(t).
 \end{aligned}
\]
In each case the error constant can depend on the fixed parameters.
\end{lem}
\end{samepage}

\begin{proof}
Substituting $y=x^2/t$ gives $t^\theta$ times integrals with upper limit $l^2/t$. On the negative side the integrand is $s_- y^{-1/2}(1+y)^{-\mu}$. On the positive side use $s_+ y^{-1/2}(1-y)^{-\mu}$ up to $1$, then $s_- y^{-1/2}(y-1)^{-\mu}$. In the last integral the substitution $v=1/y$ gives the beta parameters $\mu-1/2$ and $1-\mu$.

When $\mu>1/2$ the complete integrals converge and are the indicated beta functions. For either tail, subtract $s_- y^{\theta-1}$ above $2$. The remaining integrand is $O(y^{\theta-2})$, locally uniformly also for complex $0<\mathop{\rm Re}\mu<1$ with the real part used in the bound. Adding the elementary primitive back gives the same beta constants by analytic continuation off $\mu=1/2$. The truncated primitive contributes $s_- l^{2\theta}/\theta$ and the remaining tail costs $O(t)$. At $\mu=1/2$ the exterior integrals are $2\mathop{\rm arsinh}(l/\sqrt t)$ and $2\mathop{\rm arcosh}(l/\sqrt t)$, respectively, before multiplication by $s_-$. The interior integral is $\pi s_+$.
\end{proof}

There is an extra issue when the peak is finite. We then need the difference from the value at the turn to leading order. A bound on the entire integral by a constant gives no information about this difference.

\begin{samepage}
\begin{lem}\label{freezing}
Under Definition \ref{law} choose $s_-=\sin(\pi a)$, $s_+=\sin(\pi b)$ and $\mu=\mu_*$ in Lemma \ref{modelintegral}. For sufficiently small fixed $l$, the difference $I_u-H_*F$ satisfies the following estimates at $\Delta=\pm t$.
\begin{itemize}
\item If $\theta<0$ it is $o(t^\theta)$.
\item If $\theta\geq0$ it equals the same finite constant on the $2$ sides up to $o(t^\theta)$.
\end{itemize}
The estimates apply without any symmetry assumption on the momentum window.
\end{lem}
\end{samepage}

\begin{proof}
The change of variable
\[
 x=\mathop{\rm sign}(p-p_t)\sqrt{E_{\rm I}(p)-up+B_{\rm I}}
\]
is an increasing analytic coordinate near $p_t$. Indeed the radicand has a double zero and positive second derivative. Its inverse has derivative $\sqrt{2/E_{\rm I}''(p_t)}$ at zero. Now $z=\Delta-x^2$. Away from $|x|<l$ all integrals are $C^1$ near $\Delta=0$. The smooth part gives a $C^1$ term as well.

Fix $0<\eta<\min(\beta,1/2,\mu_*)/4$ and shorten the interval so $|\mu(p(x))-\mu_*|<\eta$. With $G(x,z)$ the remaining integrand after subtracting the frozen leading term, one has
\[
 |G|+|z G_z|\leq C_2\left(
 |x|(1+|\log|z||)|z|^{-\mu_*-\eta}
       + |z|^{-\mu_*+\beta-\eta}\right).
\]
Here the Jacobian and window multiply the original integrand. This follows by the mean value theorem in the exponent, on each side of zero. We may decrease $\beta$ so $\beta<\mu_*$. Also take $\eta<1-\mu_*$.

On $|x|\leq2\sqrt t$ put $x=\sqrt t\,v$. The integrals of these bounds for $z=\pm t-x^2$ are
\[
 O\left(t^{\theta+1/2-\eta}(1+|\log t|)
                    +t^{\theta+\beta-\eta}\right).
\]
The singularities at $v=\pm1$ are integrable. For $\theta\geq0$ the same estimates apply to $z=-x^2$, even at $\theta=0$ because both gains are positive.

On $2\sqrt t<|x|<l$ we have $|z|\asymp x^2$. If $\theta<0$, integrating the bound on $G$ gives $o(t^\theta)$, allowing a logarithm when an exponent of $x$ is $-1$. If $\theta\geq0$, subtract $G(x,-x^2)$ and use the derivative estimate. This adds a factor bounded by a constant times $t/x^2$. Integration gives $o(t^\theta)$ since both gains are positive and $\theta<1$. This proves the assertions and the common value of the constant.
\end{proof}

We can now compare the strengths on the $2$ sides. Left and right refer to increasing signed energy. On the left, $z=-t-x^2$ stays below the particle edge throughout the integral. On the right, $z=t-x^2$ changes sign at $x=\pm\sqrt t$. This side alone receives contributions from both sides of the particle edge.

\begin{samepage}
\begin{thm}\label{peak}
For the repulsive gas the windowed measure has a density near zero. The same formulas hold for any spectrum satisfying Definition \ref{law}. For $t\downarrow0$ and $\theta\ne0$ we have
\[
 I_u(\pm t)=I_0+C_\pm t^\theta+o(t^\theta),\qquad
 C_- =H_*\,\sin(\pi a)\frac{\sqrt\pi\,\Gamma(-\theta)}{\Gamma(1/2-\theta)},
 \qquad
 \frac{C_+}{C_-}=\frac{\cos(\pi b)}{\sin(\pi a)} .
\]
Here $I_0=I_u(0)$ when $\theta>0$ and can be set to zero when $\theta<0$. Both coefficients are negative for a finite cusp and positive for a divergent peak. At $\theta=0$,
\[
 I_u(\pm t)=L_0\log(1/t)+F_\pm+o(1),\qquad
 L_0=H_*\sin(\pi a),\qquad F_+-F_-=\pi H_*\sin(\pi b).
\]
The $2$ finite parts use the same energy unit. For the gas take $H_*$ from Corollary \ref{fullpeak}.
\end{thm}
\end{samepage}

\begin{proof}
We prove the assertion under Definition \ref{law} here. The independent proof for the gas is completed in Corollary \ref{fullpeak}. The formulas for $C_-$ and for the logarithm follow from Lemmas \ref{modelintegral} and \ref{freezing}. The reflection identity for the gamma function gives
\[
 \frac{L_+}{L_-}
 =\frac{1}{\sin(\pi\mu_*)}
    -\cot(\pi\mu_*)\frac{\sin(\pi b)}{\sin(\pi a)}
 =\frac{\cos(\pi b)}{\sin(\pi a)} .
\]
In the last step use $a+b=1-\mu_*$. Since $0<b<1/4$ and $0<a<1$, the ratio is strictly positive. The sign of $\Gamma(-\theta)$ proves the claim on each side.
\end{proof}

This last sign matters. An arbitrary choice of amplitudes at a weakly divergent particle edge might yield a cancellation after integration. The sine factors force a strict cusp even when $\mu_*<1/2$. A small change in the velocity through $M_*$ changes its height from finite to infinite in the ideal zero-resolution model. A separate change occurs when the $2$ sides exchange their relative sizes.

\subsection*{Recovering the gas from the peak}

Suppose we are given the shape of one peak, with a choice of positive energy direction, but no calibration of intensity. There are $2$ data available. The first is the exponent $\theta$, taken to be zero in the logarithmic case. The second compares the $2$ sides. For a finite cusp one compares the losses from the peak value. For a divergence one compares the heights themselves.

\begin{samepage}
\begin{thm}\label{recovery}
Given the expansions in Theorem \ref{peak}, put
\[
 \rho=\frac{C_+}{C_-}\quad(\theta\ne0),\qquad
 j=\frac{F_+-F_-}{\pi L_0}\quad(\theta=0).
\]
The chiral exponents are given by
\[
 {\cal A}=
 \begin{cases}
  \displaystyle\frac{\cos(\pi\theta)-\rho}{\sin(\pi\theta)}
       &\theta\ne0,\\[6pt]
  j&\theta=0 .
 \end{cases}
 \qquad
 a=\frac1\pi\mathop{\rm arccot}{\cal A},\qquad b=\frac12+\theta-a .
\]
Here the inverse cotangent takes values in $(0,\pi)$. The reconstructed data come from the exponent and amplitude formulas for a unique particle turn if and only if $0<b<a$ and $\sqrt a+\sqrt b<1$.
\end{thm}
\end{samepage}

\begin{proof}
Substituting $b=1/2+\theta-a$ in Theorem \ref{peak} gives
\[
 \rho=\cos(\pi\theta)-\sin(\pi\theta)\cot(\pi a).
\]
At $\theta=0$ the difference of the finite parts gives $j=\sin(\pi b)/\sin(\pi a)=\cot(\pi a)$. Thus the function $\mathcal A$ is analytic in the state variables across the logarithmic curve. Now set $A=\sqrt a+\sqrt b$ and $B=\sqrt a-\sqrt b$ and use Corollary \ref{rangeab}.
\end{proof}

Multiplication of the spectrum by a constant and a linear rescaling of the energy unit leave the data unchanged. At the logarithm a rescaling adds the same constant to both finite parts after the intensity has been normalized. The possible logarithmic data are exactly $0<j<1$, since $1/4<a<1/2$ on the critical arc.

There is an interesting loss of precision here. The determinant of the derivative of $(\theta,\rho)$ with respect to $(\theta,a)$ is
\[
 \pi\sin(\pi\theta)\csc^2(\pi a).
\]
It vanishes along the whole critical arc. The finite parts give precisely the information lost in the equality of the leading logarithmic coefficients. Even off the arc the second exponent $b$ can be very small. Computing it by subtraction can then cost several significant digits.

\begin{samepage}
\begin{prop}\label{symmetry}
For each gas there is exactly one $M_{\rm s}$ strictly between $1$ and $M_*$ where the finite cusp has equal leading coefficients. More precisely,
\[
 \begin{array}{c|ccc}
 M &(1,M_{\rm s})&(M_{\rm s},M_*)&(M_*,\infty)\\ \hline
 \rho &>1&<1&>1
 \end{array}
\]
where the ratio is taken in increasing signed energy.
\end{prop}
\end{samepage}

\begin{proof}
The equation $\cos(\pi b)=\sin(\pi a)$ gives $a+b=1/2$ or $a-b=1/2$. Now
\[
 a-b=AB=XY .
\]
At fixed $Q$ this decreases strictly from $1$ to $0$, by Proposition \ref{charges}. At $M_*$ it is strictly less than $1/2$ since $b>0$. The signs follow from
\[
 \cos(\pi b)-\sin(\pi a)
 =2\sin\left(\frac{\pi}{2}(a+b-1/2)\right)
      \sin\left(\frac{\pi}{2}(a-b-1/2)\right).
\]
\end{proof}

Thus a peak may look symmetric to leading order, with unequal weights in the original density spectrum at fixed momentum. Conversely the equality of the $2$ logarithmic coefficients contains no evidence of symmetry of the finite parts.

\subsection*{Putting back the scale}

The line shape alone recovers $Q,s$ in the units of Section 1. In some circumstances the location of the same peak supplies the remaining scale. Assume that the laboratory zero and the atomic mass $m$ are known. With $P,E,U$ in dimensionless units let
\[
 {\cal B}=U(s)P(s)-E(s)>0 .
\]
If the physical location is $-B_{\rm I}^{\rm phys}$, the physical velocity unit $v_g$ and parameters are given by
\[
 v_g=\sqrt{\frac{B_{\rm I}^{\rm phys}}{m{\cal B}}},\qquad
 g=\hbar v_g,\qquad
 n_{\rm phys}=\frac{m v_g}{\hbar}\,n(Q),\qquad
 u_{\rm phys}=v_g U(s).
\]
Indeed the energy unit is $mv_g^2$ and the length unit is $\hbar/(m v_g)$. This calculation needs a single homogeneous gas and a choice of inertial frame. It cannot determine a whole density profile from one spectrum.

\section{Frequency resolution and time correlations}\label{timepart}

There is another way of recovering the $2$ parameters. One can change the resolution and record only the height and the position of the maximum. We consider a rectangular frequency bin, working in energy units. The width of the bin is $2\sigma$ and its center is $\Delta$. Write
\[
 I^\sigma(\Delta)=\frac{1}{2\sigma}
     \int_{\Delta-\sigma}^{\Delta+\sigma}I_u(v)\,dv .
\]
This is continuous, since the singularity is locally integrable. Let $H_\sigma$ be its maximum in a small fixed closed interval about zero, and let $\Delta_\sigma$ be any position attaining this maximum.

\begin{samepage}
\begin{thm}\label{bin}
Assume the expansions in Theorem \ref{peak}. With the data of Theorem \ref{recovery} we have
\[
 \Delta_\sigma=\xi_*\sigma+o(\sigma),\qquad
 \xi_*=
 \begin{cases}
  \tanh\big(-\log\rho/(2\theta)\big)&\theta\ne0,\\
  \tanh(\pi j/2)&\theta=0 .
 \end{cases}
\]
For $\theta\ne0$ the maximum is
\[
 H_\sigma=I_0+C_-\,\frac{(1-\xi_*)^\theta}{1+\theta}\,
                       \sigma^\theta+o(\sigma^\theta).
\]
For $\theta=0$ it is $L_0\log(1/\sigma)+F_-+
 L_0(1-\log(1-\xi_*))+o(1)$.
\end{thm}
\end{samepage}

\begin{proof}
Rescale the center as $\Delta=\sigma\xi$. For $\theta\ne0$, define
\[
 f(y)=\begin{cases}|y|^\theta &y<0,\\ \rho y^\theta&y>0,\end{cases}
 \qquad {\cal F}(\xi)=\frac12\int_{\xi-1}^{\xi+1}f(y)\,dy .
\]
By Theorem \ref{peak},
\[
 I^\sigma(\sigma\xi)=I_0+C_-\sigma^\theta{\cal F}(\xi)+o(\sigma^\theta)
\]
locally uniformly in $\xi$. Indeed on any bounded set the absolute error divided by $\sigma^\theta$ is bounded by a quantity tending to zero times the integral of $|y|^\theta$ on a common bounded interval. For $\theta=0$ take
\[
 f(y)=-\log|y|+\pi j\,1_{y>0}.
\]
With the same definition of $\mathcal F$ the rescaled expression is then
\[
 L_0\log(1/\sigma)+F_-+L_0{\cal F}(\xi)+o(1)
\]
with the same uniformity.

We first optimize the limiting functions. Include the sign of $C_-$ when $\theta\ne0$. For centers outside $[-1,1]$ one improves the value by moving the bin towards zero. Inside this interval the derivative of $\mathcal F$ is half the difference of the endpoint values. The equations for equality are
\[
 \rho(1+\xi)^\theta=(1-\xi)^\theta,\qquad
 \log\frac{1+\xi}{1-\xi}=\pi j ,
\]
respectively. The signed derivative is positive before the unique root and negative after it. Solving gives the stated centers. Integration at the root, using equality of the endpoint values, gives the height in each case.

We check that the maximum of the original average is captured by this scaling. On a sufficiently small punctured neighborhood the expansions bound the density uniformly on closed subintervals. Thus for a divergent peak the maximizing centers tend to zero. For a finite peak choose the fixed interval small enough that the losses from $I_0$ on both sides are bounded below by a positive constant times $|\Delta|^\theta$, using Theorem \ref{peak}. The same conclusion follows.

If $|\Delta_\sigma|/\sigma$ were unbounded we could take a subsequence on which it tends to infinity and the sign is fixed. For nonzero $\theta$ the average minus $I_0$ would then be equivalent to $C_\pm|\Delta_\sigma|^\theta$. This gives either a larger loss or a smaller divergence than at the trial center $\sigma\xi_*$. At the logarithm the loss relative to this center is $L_0\log(|\Delta_\sigma|/\sigma)+O(1)$. Both conclusions contradict maximality. Local uniformity now shows that every limit of $\Delta_\sigma/\sigma$ maximizes the signed limiting function. Its maximum is unique, which proves all the claims.
\end{proof}

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\draw[black!60,thin](0,0)--(0,-0.065);
\node[inner sep=1pt,anchor=north] at (0,-0.1){$-2$};
\draw[black!10,very thin](0.8875,0)--(0.8875,3.92);
\draw[black!60,thin](0.8875,0)--(0.8875,-0.065);
\node[inner sep=1pt,anchor=north] at (0.8875,-0.1){$-1$};
\draw[black!10,very thin](1.775,0)--(1.775,3.92);
\draw[black!60,thin](1.775,0)--(1.775,-0.065);
\node[inner sep=1pt,anchor=north] at (1.775,-0.1){$0$};
\draw[black!10,very thin](2.6625,0)--(2.6625,3.92);
\draw[black!60,thin](2.6625,0)--(2.6625,-0.065);
\node[inner sep=1pt,anchor=north] at (2.6625,-0.1){$1$};
\draw[black!10,very thin](3.55,0)--(3.55,3.92);
\draw[black!60,thin](3.55,0)--(3.55,-0.065);
\node[inner sep=1pt,anchor=north] at (3.55,-0.1){$2$};
\draw[black!10,very thin](0,0.3564)--(3.55,0.3564);
\draw[black!60,thin](-0.065,0.3564)--(0,0.3564);
\node[inner sep=1pt,anchor=east] at (-0.105,0.3564){$-2$};
\draw[black!10,very thin](0,1.2473)--(3.55,1.2473);
\draw[black!60,thin](-0.065,1.2473)--(0,1.2473);
\node[inner sep=1pt,anchor=east] at (-0.105,1.2473){$-1.5$};
\draw[black!10,very thin](0,2.1382)--(3.55,2.1382);
\draw[black!60,thin](-0.065,2.1382)--(0,2.1382);
\node[inner sep=1pt,anchor=east] at (-0.105,2.1382){$-1$};
\draw[black!10,very thin](0,3.0291)--(3.55,3.0291);
\draw[black!60,thin](-0.065,3.0291)--(0,3.0291);
\node[inner sep=1pt,anchor=east] at (-0.105,3.0291){$-0.5$};
\draw[black!10,very thin](0,3.92)--(3.55,3.92);
\draw[black!60,thin](-0.065,3.92)--(0,3.92);
\node[inner sep=1pt,anchor=east] at (-0.105,3.92){$0$};
\draw[black!60,thin](0,0)--(3.55,0);
\draw[black!60,thin](0,0)--(0,3.92);
\node[inner sep=1pt,anchor=north] at (1.775,-0.55){$\xi$};
\draw[berry!55,densely dashed,thin](1.0403,0)--(1.0403,3.92);
\draw[berry,line width=1.05pt] plot coordinates {
  (0,3.284)(0.284,3.4318)(0.5325,3.5815)(0.639,3.6543)(0.7455,3.735)(0.8165,3.7953)
  (0.9052,3.8817)(0.9585,3.9078)(1.0118,3.9186)(1.065,3.919)(1.1182,3.911)(1.1715,3.8958)
  (1.2248,3.874)(1.2957,3.836)(1.3667,3.7885)(1.4378,3.7322)(1.5797,3.5954)(1.7217,3.4288)
  (1.8638,3.2341)(2.0057,3.0125)(2.1832,2.698)(2.3607,2.3407)(2.5382,1.935)(2.698,1.5218)
  (2.769,1.371)(2.84,1.2368)(2.982,0.998)(3.1595,0.7359)(3.337,0.5013)(3.55,0.2463)
};
\draw[fill=berry,draw=white,line width=.6pt](1.0403,3.92) circle(2.35pt);
\node[inner sep=1pt,berry] at (1.775,4.3){$M=1.2$};
\draw[black!60,thin](4.92,0)--(4.92,-0.065);
\node[inner sep=1pt,anchor=north] at (4.92,-0.1){$-2$};
\draw[black!10,very thin](5.8075,0)--(5.8075,3.92);
\draw[black!60,thin](5.8075,0)--(5.8075,-0.065);
\node[inner sep=1pt,anchor=north] at (5.8075,-0.1){$-1$};
\draw[black!10,very thin](6.695,0)--(6.695,3.92);
\draw[black!60,thin](6.695,0)--(6.695,-0.065);
\node[inner sep=1pt,anchor=north] at (6.695,-0.1){$0$};
\draw[black!10,very thin](7.5825,0)--(7.5825,3.92);
\draw[black!60,thin](7.5825,0)--(7.5825,-0.065);
\node[inner sep=1pt,anchor=north] at (7.5825,-0.1){$1$};
\draw[black!10,very thin](8.47,0)--(8.47,3.92);
\draw[black!60,thin](8.47,0)--(8.47,-0.065);
\node[inner sep=1pt,anchor=north] at (8.47,-0.1){$2$};
\draw[black!10,very thin](4.92,0.3564)--(8.47,0.3564);
\draw[black!60,thin](4.855,0.3564)--(4.92,0.3564);
\node[inner sep=1pt,anchor=east] at (4.815,0.3564){$-0.05$};
\draw[black!10,very thin](4.92,1.0691)--(8.47,1.0691);
\draw[black!60,thin](4.855,1.0691)--(4.92,1.0691);
\node[inner sep=1pt,anchor=east] at (4.815,1.0691){$-0.04$};
\draw[black!10,very thin](4.92,1.7818)--(8.47,1.7818);
\draw[black!60,thin](4.855,1.7818)--(4.92,1.7818);
\node[inner sep=1pt,anchor=east] at (4.815,1.7818){$-0.03$};
\draw[black!10,very thin](4.92,2.4945)--(8.47,2.4945);
\draw[black!60,thin](4.855,2.4945)--(4.92,2.4945);
\node[inner sep=1pt,anchor=east] at (4.815,2.4945){$-0.02$};
\draw[black!10,very thin](4.92,3.2073)--(8.47,3.2073);
\draw[black!60,thin](4.855,3.2073)--(4.92,3.2073);
\node[inner sep=1pt,anchor=east] at (4.815,3.2073){$-0.01$};
\draw[black!10,very thin](4.92,3.92)--(8.47,3.92);
\draw[black!60,thin](4.855,3.92)--(4.92,3.92);
\node[inner sep=1pt,anchor=east] at (4.815,3.92){$0$};
\draw[black!60,thin](4.92,0)--(8.47,0);
\draw[black!60,thin](4.92,0)--(4.92,3.92);
\node[inner sep=1pt,anchor=north] at (6.695,-0.55){$\xi$};
\draw[night!55,densely dashed,thin](6.6608,0)--(6.6608,3.92);
\draw[night,line width=1.05pt] plot coordinates {
  (4.92,0.326)(5.1152,0.624)(5.275,0.9043)(5.3637,1.0789)(5.4348,1.2311)(5.559,1.5327)
  (5.6655,1.8445)(5.7365,2.1004)(5.7897,2.3477)(5.8252,2.5831)(5.843,2.6725)(5.8963,2.8878)
  (5.985,3.16)(6.0382,3.2918)(6.0915,3.406)(6.1625,3.5354)(6.2335,3.6426)(6.3045,3.7301)
  (6.3755,3.7997)(6.4465,3.8528)(6.5175,3.8902)(6.5885,3.9124)(6.6772,3.9196)(6.766,3.9041)
  (6.837,3.8753)(6.9257,3.8183)(6.9967,3.7553)(7.0678,3.6759)(7.1387,3.5791)(7.2097,3.4632)
  (7.2807,3.3258)(7.334,3.2064)(7.3872,3.0706)(7.476,2.7963)(7.547,2.5063)(7.6002,2.1746)
  (7.6535,1.9267)(7.7245,1.6702)(7.831,1.3576)(7.9552,1.0552)(8.0262,0.9027)(8.115,0.7277)
  (8.2748,0.4467)(8.47,0.1479)
};
\draw[fill=night,draw=white,line width=.6pt](6.6608,3.92) circle(2.35pt);
\node[inner sep=1pt,night] at (6.695,4.3){$M=2$};
\draw[black!60,thin](9.84,0)--(9.84,-0.065);
\node[inner sep=1pt,anchor=north] at (9.84,-0.1){$-2$};
\draw[black!10,very thin](10.7275,0)--(10.7275,3.92);
\draw[black!60,thin](10.7275,0)--(10.7275,-0.065);
\node[inner sep=1pt,anchor=north] at (10.7275,-0.1){$-1$};
\draw[black!10,very thin](11.615,0)--(11.615,3.92);
\draw[black!60,thin](11.615,0)--(11.615,-0.065);
\node[inner sep=1pt,anchor=north] at (11.615,-0.1){$0$};
\draw[black!10,very thin](12.5025,0)--(12.5025,3.92);
\draw[black!60,thin](12.5025,0)--(12.5025,-0.065);
\node[inner sep=1pt,anchor=north] at (12.5025,-0.1){$1$};
\draw[black!10,very thin](13.39,0)--(13.39,3.92);
\draw[black!60,thin](13.39,0)--(13.39,-0.065);
\node[inner sep=1pt,anchor=north] at (13.39,-0.1){$2$};
\draw[black!10,very thin](9.84,0.3564)--(13.39,0.3564);
\draw[black!60,thin](9.775,0.3564)--(9.84,0.3564);
\node[inner sep=1pt,anchor=east] at (9.735,0.3564){$-0.6$};
\draw[black!10,very thin](9.84,1.5442)--(13.39,1.5442);
\draw[black!60,thin](9.775,1.5442)--(9.84,1.5442);
\node[inner sep=1pt,anchor=east] at (9.735,1.5442){$-0.4$};
\draw[black!10,very thin](9.84,2.7321)--(13.39,2.7321);
\draw[black!60,thin](9.775,2.7321)--(9.84,2.7321);
\node[inner sep=1pt,anchor=east] at (9.735,2.7321){$-0.2$};
\draw[black!10,very thin](9.84,3.92)--(13.39,3.92);
\draw[black!60,thin](9.775,3.92)--(9.84,3.92);
\node[inner sep=1pt,anchor=east] at (9.735,3.92){$0$};
\draw[black!60,thin](9.84,0)--(13.39,0);
\draw[black!60,thin](9.84,0)--(9.84,3.92);
\node[inner sep=1pt,anchor=north] at (11.615,-0.55){$\xi$};
\draw[sea!55,densely dashed,thin](12.1475,0)--(12.1475,3.92);
\draw[sea,line width=1.05pt] plot coordinates {
  (9.84,0.201)(9.9465,0.275)(10.053,0.3568)(10.1595,0.448)(10.2483,0.5331)(10.337,0.6289)
  (10.408,0.7155)(10.479,0.814)(10.55,0.929)(10.6032,1.0314)(10.6387,1.1115)(10.692,1.2643)
  (10.7097,1.3337)(10.7275,1.4455)(10.7453,1.6098)(10.7807,1.8095)(10.834,2.0373)(10.8872,2.2255)
  (10.9938,2.5369)(11.0648,2.7128)(11.1357,2.8702)(11.2245,3.0458)(11.331,3.2306)(11.4198,3.3659)
  (11.5262,3.508)(11.6327,3.6294)(11.7393,3.7308)(11.8457,3.8122)(11.9522,3.8724)(12.0232,3.8999)
  (12.0942,3.9161)(12.1653,3.9195)(12.2185,3.9123)(12.2718,3.8951)(12.325,3.8653)(12.3782,3.819)
  (12.4138,3.7751)(12.4492,3.7148)(12.4848,3.6223)(12.5025,3.5273)(12.5203,3.3795)(12.538,3.2878)
  (12.5912,3.0858)(12.6623,2.8871)(12.751,2.6925)(12.8042,2.5932)(12.8752,2.4752)(13.0173,2.2747)
  (13.106,2.1669)(13.1947,2.0693)(13.2835,1.9801)(13.39,1.8822)
};
\draw[fill=sea,draw=white,line width=.6pt](12.1475,3.92) circle(2.35pt);
\node[inner sep=1pt,sea] at (11.615,4.3){$M=4$};
\end{tikzpicture}\par\smallskip
\small Figure 4. Moving the bin center $\xi=\Delta/\sigma$ at $Q=1$. We subtract each maximum and divide by $|C_-|\sigma^\theta$. The dots give the optimal centers, from left to right $-0.828$, $-0.038$ and $0.600$. The vertical scales differ.
\end{minipage}\end{center}

The change of sign in Proposition \ref{symmetry} is visible as a passage of the maximizing center through zero. At the logarithmic transition the center has a strictly positive limit from both sides. Indeed the formula for $\rho$ gives $\log\rho=-\pi\theta\cot(\pi a)+O(\theta^2)$ locally along the critical arc.

\begin{samepage}
\begin{cor}\label{resolution}
Let $e_\sigma$ denote the observed position in signed energy, with an arbitrary common choice of origin. Then
\[
 \lim_{\sigma\downarrow0}\frac{H_{4\sigma}-H_{2\sigma}}
                                  {H_{2\sigma}-H_\sigma}=2^\theta,
 \qquad
 \lim_{\sigma\downarrow0}\frac{e_{2\sigma}-e_\sigma}{\sigma}=\xi_* .
\]
The $2$ limits determine the coupling and the Mach number.
\end{cor}
\end{samepage}

\begin{proof}
The power coefficient in Theorem \ref{bin} is nonzero. Taking differences removes the common term. At $\theta=0$ both differences tend to $-L_0\log 2$. The unknown origin cancels in the position difference. Recover $\theta$ by taking a logarithm and then use
\[
 \rho=\left(\frac{1-\xi_*}{1+\xi_*}\right)^\theta\quad(\theta\ne0),
 \qquad
 j=\frac1\pi\log\frac{1+\xi_*}{1-\xi_*}\quad(\theta=0).
\]
Theorem \ref{recovery} applies.
\end{proof}

This is an identification in the limit of high resolution. The proof does not give a common resolution which would work for all gases. In particular, if $|\xi_*|$ is close to $1$, an error in the position becomes expensive in the inversion. Other response functions of the instrument would require their own averaging calculation.

\subsection*{Approaching the logarithm}

Fix $Q$ and vary $M$ near $M_*$. Can a small nonzero power be distinguished from a logarithm with a given resolution? In the formulas for a finite cusp both the value at zero and the coefficient of the power can become large. The cancellation between them determines the relevant scale.

We give $2$ proofs of the crossover. The direct calculation in Corollary \ref{fullpeak} applies to the gas. For the first proof assume Definition \ref{law} uniformly on this family, with a common neighborhood of the limiting turn, bounded $C^1$ norms, common remainder bounds and continuous $H_1$ in the state parameter. Fix a common smooth window positive at the limiting turn. The center of energy is always taken at the actual turn. Write $L_c,j_c$ for $L_0,j$ at criticality and take a fixed energy unit.

\begin{samepage}
\begin{prop}\label{cross}
Let $\sigma\downarrow0$, $M\to M_*$ and $\theta\log(1/\sigma)\to\lambda\in\mathbb R$. Locally uniformly in $\xi$ one has
\[
 \frac{I^\sigma(\sigma\xi)}{\log(1/\sigma)}
       \longrightarrow L_c\,\frac{1-e^{-\lambda}}{\lambda},
\]
with the quotient on the right taken to be $1$ at zero. Moreover
\[
 I^\sigma(\sigma\xi)-I^\sigma(0)
 \longrightarrow L_c e^{-\lambda}
        \big({\cal F}_c(\xi)-{\cal F}_c(0)\big)
\]
where $\mathcal F_c$ is the logarithmic profile of Theorem \ref{bin} with $j=j_c$.
\end{prop}
\end{samepage}

\begin{proof}
Put $L(M)=H_*\sin(\pi a)$. We can use a common small $l$ in Lemma \ref{freezing}. The estimates there give a bounded term $D(M)$ independent of the side, up to a uniform $o(1)$ as $\Delta\to0$. Indeed we may take $|\theta|<\min(\beta,1/2)/4$ after decreasing $\beta$ as in that proof. Both gains in the estimate of $G$ then suffice for integrability at $\Delta=0$, even for negative $\theta$. Subtracting $G(x,-x^2)$ gives a uniform positive power of $|\Delta|$ up to a logarithm.

Write $\rho=1$ at zero exponent by continuity. In the model integral the negative side coefficient divided by $\sin(\pi a)$ has expansion
\[
 \frac{\sqrt\pi\,\Gamma(-\theta)}{\Gamma(1/2-\theta)}
     =-\frac1\theta+2\log 2+O(\theta).
\]
The positive side has the additional factor $\rho=1-\pi\theta\cot(\pi a)+O(\theta^2)$. The tail error in Lemma \ref{modelintegral} is uniform near $\theta=0$ by the subtracted integral there. Consequently at $\Delta=\sigma y$ the pole terms give
\[
 L(M)\frac{l^{2\theta}-\sigma^\theta}{\theta}
       -L(M)\sigma^\theta\frac{|y|^\theta-1}{\theta}.
\]
The first term divided by $\log(1/\sigma)$ gives the asserted limit. The second converges in local $L^1$ to $-L_c e^{-\lambda}\log|y|$. Indeed near zero we have an integrable majorant $C|y|^{-1/4}(1+|\log|y||)$.

The factor $\rho$ adds $\pi j_c L_c e^{-\lambda}1_{y>0}$ in the limit. The logarithmic formula gives the same conclusion at $\theta=0$. Averaging over $[\xi-1,\xi+1]$ proves both assertions, since a local $L^1$ error bounds the error of every such average on compact sets.
\end{proof}

Thus a family with bounded $\theta\log(1/\sigma)$ can display logarithmic growth of the height even when the ideal peak is finite at every member of the family. The local differences in height retain the critical profile on this scale.

\subsection*{Reading the peak in time}

We now give a second way of obtaining the spectral results. A detector first adds contributions from different momenta. We can make this addition in the time variable and ask how accurately one has to know a single oscillation. The answer depends on whether we want the pointwise density or the averages used in the inversion.

Allow $I_u(d\Delta)$ to be a locally finite positive measure, obtained by pushing the joint spectral measure weighted by $W_0(p)$ forward by $\Delta=E-up+B_{\rm I}$. Choose a real smooth cutoff $\chi$ of compact support, equal to one near zero. In the units of Section 1 put
\[
 J(t)=\int e^{-it\Delta}\chi(\Delta) I_u(d\Delta),\qquad
 \phi=\pi(\theta/2-b),\qquad \theta=a+b-1/2 .
\]
Thus $J(-t)=\overline{J(t)}$. Our ray condition (R) is the asymptotic
\[
 J(t)=D_0 e^{i\phi} t^{-1-\theta}+r(t),\qquad
 D_0>0,\quad r(t)=o(t^{-1-\theta})
\]
for $t\geq1$. Knowing the decay of $|J|$ alone would lose the information needed to separate $a$ and $b$.

\subsection*{Fourier inversion}

\begin{samepage}
\begin{thm}\label{fourier}
Suppose that (R) holds. If $\theta\leq0$, assume in addition that $r$ is integrable on $[1,\infty)$. Then near zero the measure has a density with the expansions of Theorem \ref{peak}, with
\[
 H_*=\frac{D_0\Gamma(\mu_*)}{\pi\sqrt\pi}.
\]
In particular the recovery in Theorem \ref{recovery} holds without a hypothesis on the individual spectra at fixed momentum.
\end{thm}
\end{samepage}

\begin{proof}
The part with $|t|<1$ has a smooth inverse. The leading term on $|t|\geq1$ gives
\[
 \frac{D_0}\pi\mathop{\rm Re}\left(e^{i\phi}
          \int_1^\infty e^{it\Delta}t^{-1-\theta}\,dt\right).
\]
Integration by parts gives convergence off zero. By $L^2$ inversion the formula holds across zero in distributions since $\theta>-1/2$. As $v\downarrow0$,
\[
 \int_1^\infty e^{\pm itv}t^{-1-\theta}\,dt
 =
 \begin{cases}
  1/\theta+\Gamma(-\theta)e^{\mp i\pi\theta/2}v^\theta+O(v)
       &\theta\ne0,\\
  \log(1/v)-\gamma_{\rm E}\pm i\pi/2+O(v)&\theta=0,
 \end{cases}
\]
where $\gamma_{\rm E}$ is Euler's constant. For $\theta<0$ damp the integral on $(0,\infty)$ exponentially and subtract the part on $(0,1)$. There, removing $1$ from the exponential leaves a holomorphic remainder for $\mathop{\rm Re}\theta<1$. Continue in $\theta$ and cancel the poles at zero.

The $2$ cosines multiplying the power are
\[
 \cos(\phi+\pi\theta/2)=\sin(\pi a),\qquad
 \cos(\phi-\pi\theta/2)=\cos(\pi b).
\]
At $\theta=0$ the log coefficient is $D_0\cos(\pi b)/\pi$ and the difference of the finite parts is $D_0\sin(\pi b)$. These are exactly the stated coefficients.

For $\theta\leq0$ the inverse of $r$ is continuous by integrability. For $\theta>0$ its increment at distance $v$ is bounded up to a constant by
\[
 \int_1^\infty \min(2,tv)|r(t)|\,dt=o(v^\theta).
\]
Indeed a fixed initial interval costs $O(v)$. On the tail use $r(t)=o(t^{-1-\theta})$ and put $s=tv$.
\end{proof}

A sufficient bound in all cases is $r(t)=O(t^{-3/2})$. In fact all the other powers listed in the ray expansion of Kitanine et al.\ \cite{KK} are strictly greater than $3/2$ at a particle turn. In the proof of Theorem \ref{ray} the only remaining case to check is $j=1$, $l\ne0$. There
\[
 \delta_{1\ell}\geq\frac12+\frac{A^2+(2d-B)^2}2
                   >\frac32+(1-B)^2,
\]
since $d>1$ and $A>B$. This comparison does not bound the sum of the errors in an infinite series.

\subsection*{Averages with no rate in the error}

At the logarithm a real time error $1/(t\log t)$ for $t\geq2$ gives a $\log\log(1/|\Delta|)$ term up to a factor and a bounded error. Indeed split the cosine integral at $1/|\Delta|$ and integrate by parts on the tail. Thus the existence of the individual finite parts needs care. Fortunately the experiment with $3$ widths has its own cancellation.

\begin{samepage}
\begin{thm}\label{weakbins}
Under (R) alone the position limit and the height difference ratio in Corollary \ref{resolution} hold, including at the logarithm. The full height formula of Theorem \ref{bin} holds for $\theta\ne0$. At $\theta=0$ one has
\[
 H_{2\sigma}-H_\sigma\longrightarrow -\frac{D_0}\pi\cos(\pi b)\log 2 ,
\]
even when the constant term of $H_\sigma$ has no limit.
\end{thm}
\end{samepage}

\begin{proof}
For sufficiently small centers and widths we can use the measure with cutoff. It has an $L^2$ density by (R). Averaging multiplies its Fourier transform by $s(\sigma t)$, where $s(v)=\sin(v)/v$, $s(0)=1$. This product is integrable, so its inverse gives the continuous bin average everywhere. The case $\theta>0$ follows from Theorem \ref{fourier}. For $\theta<0$ the error in the average is bounded uniformly in the center by a constant times
\[
 \int_1^\infty |r(t)|\min(1,1/(\sigma t))\,dt=o(\sigma^\theta).
\]
Indeed the scaled majorant $v^{-1-\theta}\min(1,1/v)$ is integrable. The leading term alone has the expansion and maximizing profile in the proof of Theorem \ref{bin}, with a nonzero leading height. Hence the same localization and uniqueness argument applies.

Let $\theta=0$. Subtract the average of width $2\sigma$ at zero from the average of width $2q\sigma$ at $\sigma\xi$, for $q=1,2,4$. For bounded $\xi$ the difference of multipliers satisfies
\[
 |e^{i\xi v}s(qv)-s(v)|\leq C\min(|v|,1/|v|).
\]
The integral against $r$ is therefore $o(1)$, locally uniformly in $\xi$. To exclude escape of the maximum put $d_0=|\Delta|/\sigma\to\infty$ in a fixed small neighborhood. On $t>T$ use $|r(t)|\leq\varepsilon/t$. For equal widths the difference from the centered error is bounded there by
\[
 C\varepsilon\int_0^\infty \min(2,d_0 v)\min(1,1/v)\,\frac{dv}v
      \leq C'\varepsilon(1+\log d_0).
\]
The initial interval costs $O_T(1)$. Thus this difference is $o(\log d_0)$, whereas the leading term loses $D_0\cos(\pi b)\log d_0/\pi+O(1)$. The maximizing centers stay bounded in scaled coordinates. The limiting profile differences now give the same unique center as before. Comparing the maxima for $q=1,2,4$ cancels the common error at zero and proves the assertion.
\end{proof}

\subsection*{From a spatial correlation to a filtered ray}

To use (R) one has to get both the phase and the filter right. Denote the connected correlation in the rest frame by
\[
 G(x,t)=\frac1{2\pi}\int e^{ipx-itE}\,dp\, S(p,dE).
\]
Here momentum runs over the full line. Write $p_v$ for the particle turn at $v>c$ and $B(v)=vp_v-E_{\rm I}(p_v)$, so $B'(v)=p_v$. The notation $p_t$ is still used for $p_u$. In the following statement $\theta(v),\phi(v)$ refer to this varying turn.

\begin{samepage}
\begin{prop}\label{rayfilter}
Suppose $G$ is tempered and, uniformly for $v$ in a neighborhood of $u$,
\[
 G(vt,t)=e^{itB(v)+i\phi(v)}t^{-1-\theta(v)}(A_0(v)+o(1))
\]
as $t\to+\infty$, with $A_0$ continuous and $A_0(u)>0$. Then (R) holds with $D_0=2\pi W_0(p_t)A_0(u)$. If $A_0$ is $C^1$ and the absolute error in $G$ is $O(t^{-3/2})$, then $r(t)=O(t^{-3/2})$ as well.
\end{prop}
\end{samepage}

\begin{proof}
Put $G_1(y,t)=2\pi e^{-itB(u)}G(ut+y,t)$. With
\[
 k_1(y)=\frac1{2\pi}\int e^{ipy}W_0(p)\,dp,\qquad
 k_2(s)=\frac1{2\pi}\int e^{-isv}\chi(v)\,dv ,
\]
Fourier inversion gives $J(t)=\int k_1(y)k_2(s)G_1(-y,t-s)\,dy\,ds$ in distributional notation. A smooth truncation to $|y|+|s|\leq 2t^{1/3}$ costs $O(t^{-N})$ for each $N$, by the Schwartz bounds on the kernels and the finite order tempered distribution estimate. Inside, take $v=u-y/(t-s)$. Then
\[
 (t-s)(B(v)-B(u))=-p_t y+O(y^2/t),\qquad
 \theta(v)=\theta(u)+O(|y|/t).
\]
On integration the leading coefficient acquires the factor $W_0(p_t)\chi(0)$. For the quantitative assertion the extra relative error from the leading term is $O(t^{-1}\log t)$ by integration against the first and second absolute moments of the kernels. Since $1+\theta>1/2$, this proves the claim.
\end{proof}

For the slowest particle oscillation ($j=1$, $\ell=-1$), Kitanine et al.\ \cite[Eqs.~(3.48),(3.51)]{KK} give the phase $\pi(a-b-1/2)/2=\phi$. With $\kappa=E_{\rm I}''(p_t)$, their leading coefficient in our energy units is
\[
 A_0(u)=\frac{\mathcal Z(p_t)}
      {\sqrt{2\pi\kappa}\,[2\pi(u-c)]^a[2\pi(u+c)]^b}.
\]
Here $\mathcal Z$ is the squared local density matrix element multiplied by the power $1+a+b$ of the box length in the limit. The formula uses the identity $\varepsilon''-uP''=\kappa(P')^2$ in rapidity, with $\varepsilon$ the particle energy. The Fourier convention in \cite[Eq.~(4.1)]{KK} includes an extra $2\pi$ relative to $S$ at common energy units. The phase and coefficient agree with the frequency calculation below. The corresponding particle contribution already appears in the space-like formula of Kozlowski and Terras \cite[Eq.~(3.1)]{KT}. They conjecture equality of the original and effective series in the thermodynamic limit in \cite[Eq.~(5.2)]{KT} and assume convergence of their series (D.24) in Section 6. For the reduced density matrix see Kozlowski \cite{Kred}. G\"ohmann, Kozlowski and Minin \cite[Section 1.5.1]{GKM} obtain a hydrodynamic density term of order $1/t$ proportional to the filling fraction times its complement at the stationary rapidity. This product vanishes for the ground state away from its endpoints. Our question concerns the oscillating contribution selected by the particle window.

The unfiltered correlation has other frequencies. In Section \ref{fullsection} we work directly with the filtered transform and prove its asymptotic from the finite matrix elements.

\section{Density matrix elements in a box}

There is a different way to approach the question. At finite volume the spectrum is a sum of atoms with positive weights. We can retain a family of these atoms and obtain a lower bound for the full spectrum in any energy interval. To get a useful bound we will need to sum over a number of states tending to infinity. In particular, even a correct asymptotic formula for each fixed excitation would leave a uniformity problem.

We start from the finite Bethe equations and the finite determinant formula for the local density, as given by Shashi, Panfil, Caux and Imambekov \cite[Eqs.~(48)--(54),(59)]{Sh}. We use the numbering of their preprint \href{https://arxiv.org/abs/1010.2268v5}{1010.2268v5}. The interaction parameter in the Bethe equations is $1$, and the energy of a root is $\lambda^2/2$ in our units. We use $N$ particles in a periodic box of length $\mathcal L=N/n$ and write $h=2\pi/\mathcal L$ for the momentum spacing in this section and the next.

\subsection*{A particle and 2 partitions}

Write $t_j=(j-1/2)/N$, $\vartheta(x)=2\arctan x$, $K_0=\vartheta'=2\pi k$. For any array of roots $z$ put
\[
 \xi_z(v)=\frac12+\frac{\mathcal L v+\sum_j\vartheta(v-z_j)}{2\pi N}.
\]
The ground state $\lambda$ and the excited state $\nu$ satisfy $\xi_\lambda(\lambda_j)=t_j$ and $\xi_\nu(\nu_j)=t_{J_j}$, respectively. The integers $J_j$ are strictly increasing. Moving the top integer $N$ to $H=N+m$, $m>0$, creates our reference particle of momentum $k_0=hm$. We keep $k_0$ in a compact interval in $(0,\infty)$ and write $s=P^{-1}(k_0)$. Here $P$ is the dressed momentum of Section 1.

Starting from $1,\ldots,N-1,H$, move the integer $N-i$ to the right by $\lambda_i^+$ steps and the integer $i$ to the left by $\lambda_i^-$ steps. The $2$ lists $\lambda^\pm$ are partitions, in decreasing order with equality allowed. Their sizes $l_\pm$ are the sums of their parts. Put
\[
 x=h l_+,\qquad y=h l_-,\qquad \delta=h+x+y .
\]
We take $\delta$ sufficiently small, so that the $2$ lists act on disjoint sets and leave a gap before $H$. We call the resulting states descendants of the reference particle. The total momentum is $k_0+x-y$ by summation of the Bethe equations.

Define the ground state coordinate and the limiting shift by
\[
 \xi(v)=\frac12+\frac{v+\int_{-Q}^Q\vartheta(v-w)Z(w)\,dw/(2\pi)}
                                   {2\pi n},\qquad
 f(v)=F(v\mid Q)-F(v\mid s).
\]
Then $\xi'=Z/(2\pi n)$ and $\xi(-Q)=0$, $\xi(Q)=1$. Let $X_0=\xi^{-1}$ and $g(v)=N(\xi_\lambda(v)-\xi_\nu(v))$, $g_j=g(\lambda_j)$.

\begin{samepage}
\begin{lem}\label{boxroots}
Uniformly over these partitions,
\[
 \lambda_j=X_0(t_j)+O(h^2),\qquad g=f+O(\delta),\qquad
 E_{\rm ex}=E_{\rm I}(k_0)+c(x+y)+O(h+(x+y)^2).
\]
The function estimate holds on a fixed complex neighborhood of the filled interval. On this interval $0<f<1$ on the real axis, with $f(Q)=1-C$ and $f(-Q)=D$ for the particle at $k_0$.
\end{lem}
\end{samepage}

\begin{proof}
Divide the Bethe equations by $\mathcal L$. Their derivative matrix is the identity plus a graph Laplacian with positive edge weights $K_0(z_i-z_j)/\mathcal L$. The inverse is positive entrywise and has row and column sums $1$, also for a matrix averaged along a real segment. This follows by the minimum principle. Existence and uniqueness follow by minimizing the coercive strictly convex primitive. Midpoint quadrature in the coordinate $\xi$ gives residual $O(h^2)$ for $X_0(t_j)$, proving the first assertion.

For the reference state use the trial roots $\lambda_j+f(\lambda_j)/(N\xi'(\lambda_j))$ for $j<N$ and $s$ for the last root. The interior residual is $O(h^2)$ since
\[
 (1-{\cal K})f(v)=\frac{\vartheta(v-Q)-\vartheta(v-s)}{2\pi}.
\]
The last residual is $O(h)$ since $\xi(s)=1+m/N$. The errors are first $O(h)$ throughout, then $O(h^2)$ in the interior by the same principle on the principal block, since the last off-diagonal entries are $O(h)$. Further moving the labels costs at most $x+y$ in the sum of absolute root displacements by the column bound. Consequently for smooth test functions $b_0$ on the root interval,
\[
 \sum_j[b_0(\nu_j)-b_0(\lambda_j)]
 =b_0(s)-b_0(Q)+\int_{-Q}^Q f(v)b_0'(v)\,dv+O(\delta\|b_0\|_{C^2}).
\]
Using $\vartheta$ gives the assertion about $g$, also for complex arguments near the interval. Positivity follows from $f(v)=\int_Q^s R(v,t)\,dt$. Integrating to infinity instead gives $1-Y(v)/2<1$ by $F(v\mid Q)-F(v\mid -Q)=1-Z(v)$. The endpoint values follow from Proposition \ref{phase}.

For the energy use the derivative with respect to the bare momenta $h(J_j-(N+1)/2)$. It is the vector obtained by applying the inverse derivative matrix above to the roots. Along the isolated top move, including intermediate real moves, this vector is $U$ evaluated at the roots up to $O(h)$, by quadrature in
\[
 U(v)+\int_{-Q}^Q k(v-w)Z(w)(U(v)-U(w))\,dw=v .
\]
Indeed the trial roots $X_0(t_{J_j})$ have residual $O(h)$ when one label is changed. Integrating the top velocity gives $E_{\rm I}(k_0)+O(h)$. Along the remaining moves the velocity vector changes in maximum norm by $O(x+y)$ by the inverse bound and the Lipschitz kernel. The moved labels start within $O(\delta)$ of the respective edges in bare momentum. Integrating their velocities along the moves gives the stated energy estimate.
\end{proof}

\subsection*{The regular part of the determinant}

Let $\mathfrak f_N$ denote the local density matrix element between normalized states. We detail the reduction because the possibility of a zero in a thermodynamic form factor matters here. Set
\[
 \mathcal P(z)=\prod_j\frac{\nu_j-z}{\lambda_j-z}
       =1+\sum_j\frac{d_j}{\lambda_j-z},\qquad
 b_N(v)=\sum_j K_0(v-\lambda_j)d_j
       =i(\mathcal P(v-i)-\mathcal P(v+i)).
\]
Write $\mathcal C(v,w)=|\det[1/(v_i-w_j)]|$ and let $\Sigma=\sum_j(\delta_{\nu_j}-\delta_{\lambda_j})$, where $\delta_v$ denotes a unit mass. Define
\[
 \begin{split}
 T_N&=\det\left[\delta_{ij}-
       (K_0(\lambda_i-\lambda_j)-1)\frac{d_j}{b_N(\lambda_j)}\right],\\
 G_z&=\det\left[\delta_{ij}-\frac{K_0(z_i-z_j)}{2\pi N\xi_z'(z_j)}\right].
 \end{split}
\]
The finite density formula becomes
\[
 |\mathfrak f_N|=
 \frac{|T_N|\,e^{-\frac14\iint\log(1+(v-w)^2)\,d\Sigma(v)d\Sigma(w)}}
 {\sqrt{G_\lambda G_\nu}}\,
 \mathcal C(\lambda,\nu)
 \prod_{j=1}^N\frac{|\sin(\pi g_j)|}
                   {\pi N\sqrt{\xi_\lambda'(\lambda_j)\xi_\nu'(\nu_j)}} .
\]
Indeed the products $V_j^\pm=\mathcal P(\lambda_j\mp i)$ of Shashi et al.\ \cite{Sh} are conjugate. By the Bethe equations their difference has modulus $2|V_j^+|\,|\sin(\pi g_j)|$. The sines are positive for our descendants by Lemma \ref{boxroots}. Separating the Gaudin diagonals and collecting the smooth products gives the exponential above. Here is the rank one reduction \cite[Eq.~(156)]{Sh} in these variables. Write $b_j=b_N(\lambda_j)$, $K_{ij}=K_0(\lambda_i-\lambda_j)$, $D_1=\operatorname{diag}(d_j/b_j)$ and $M_1=1-KD_1$. Then $M_1 b=0$, so $\operatorname{adj}(M_1)\mathbf 1$ is proportional to $b$ (or zero if the nullity exceeds one). With $e_i$ the reference coordinate vector, the subtracted kernel determinant after exchanging the factors is
\[
 \det(M_1+\mathbf 1 e_i^t K D_1)
 =e_i^t\operatorname{adj}(M_1)\mathbf 1
 =\frac{b_i}{\sum_j d_j}\,T_N .
\]
Indeed $T_N=\det(M_1+\mathbf 1\mathbf 1^t D_1)$ and $\sum d_j$ is the total momentum by expansion at infinity. This cancels precisely the ratio outside the determinant.

\begin{samepage}
\begin{lem}\label{detnonzero}
The factor multiplying $\mathcal C(\lambda,\nu)$ and the sine product in the density formula has a strictly positive real analytic limit depending on $Q,s$, with error $O(\delta)$ locally uniformly as $\delta\to0$.
\end{lem}
\end{samepage}

\begin{proof}
The exponential follows from the test function estimate, applied twice. The signed sums are bounded on $C^1$ by the sum of root displacements. Both Gaudin determinants tend to $\det(1-\mathcal K)>0$, by quadrature. More explicitly the measures with masses $1/(2\pi N\xi_z'(z_j))$ at $z_j$ approach $dv/(2\pi)$ on $[-Q,Q]$ with $O(h)$ error on bounded $C^1$ tests. This uses $\xi_z'=\xi'+O(h)$ and the bounded sum of displacements. In the Fredholm series Hadamard's inequality bounds the terms including one differentiated row or column by $C^j j^{j/2+2}/j!$. This justifies telescoping the quadrature errors. Positivity follows from the row bound in Section 1 and symmetry.

First omit the soft moves in $T_N$. Since $0<g_j<1$, the roots interlace, $d_j>0$ and $\sum d_j=k_0$. Each row of the stochastic matrix $K_{ij}d_j/b_i$ dominates $\eta d_j/k_0$ with $\eta=\min K_{ij}/\max K_{ij}$ bounded away from zero. The similar symmetric matrix $K_{ij}\sqrt{d_i d_j/(b_i b_j)}$ is positive semidefinite by the Fourier transform of $K_0$. Contraction of oscillation bounds all eigenvalues except the simple eigenvalue $1$ by $1-\eta$. Their sum is bounded by the trace, at most $1/\eta$.

In symmetric coordinates the added rank one matrix is the outer product of $(\sqrt{d_j/b_j})$ with itself. Projection onto the unit vector proportional to $(\sqrt{d_j b_j})$ gives
\[
 T_N=\frac{k_0^2}{\sum_j b_jd_j}\prod_{i=2}^N(1-\lambda_i^{\rm eig}) .
\]
It is bounded below by a positive constant, using $\log(1-t)\geq-t/\eta$ for $0\leq t\leq1-\eta$.

For descendants the residues can have either sign. On a thin fixed contour around $[-Q,Q]$ excluding $s$ we have
\[
 \mathcal P(z)=\frac{s-z}{Q-z}
       \exp\left(\int_{-Q}^Q\frac{f(v)}{v-z}\,dv\right)+O(\delta).
\]
This follows by expanding the paired products for the reference state and integrating the logarithmic derivative along the soft moves. It also holds one unit above and below a sufficiently small neighborhood of the filled interval. Thus $b_N$ converges there near the real interval to the same analytic function as for the reference state. Its limit is strictly positive on that interval by the positive residues of the reference state. Make the contour thin enough to exclude zeros throughout its interior. In the Fredholm expansion of $T_N$ replace the discrete weights by
\[
 -\frac{\mathcal P(z)}{2\pi i b_N(z)}\,dz
\]
on this positively oriented contour. The equality is exact by residues. All resulting weights are uniformly bounded, and the same Hadamard bound gives convergence with error $O(\delta)$. The limit is positive by the reference calculation. The limiting integrals are locally analytic by rescaling the real interval, keeping the contour fixed locally and using normally convergent series.
\end{proof}

\subsection*{The singular product}

For a partition $\Lambda$ denote by $s_\Lambda(1^z)$ the polynomial in $z$ obtained by evaluating its Schur function on $z$ ones for integer $z\geq1$. We will use the actual shifts of the excited state,
\[
 z_+=g_N-1,\qquad z_-=-g_1,\qquad
 \omega=z_+^2+z_-^2 .
\]
The shifts $z_+,z_-$ approach $-C,-D$ respectively. For each diagonal box of a partition let $p_i-1,q_i-1$ be its arm and leg lengths and let $d_i'=p_i+q_i-1$ be its hook length. The diagonal hooks partition the boxes. In sums over both partitions write
\[
 \mathcal E=h\log(1/h)+\sum_i h d_i'\log\frac{e}{h d_i'} .
\]
We take $h$ and the soft momenta less than $1$. Constants below may depend on the compact set of hard momenta.

\begin{samepage}
\begin{thm}\label{discrete}
There is a positive real analytic function $B_0(k_0)$ such that
\[
 |\mathfrak f_N|^2
  = h^{1+\omega} B_0(k_0)
       s_{\lambda^+}(1^{z_+})^2 s_{\lambda^-}(1^{z_-})^2
       \exp(O(\mathcal E))
\]
uniformly over the indicated labels. For the reference state this gives
\[
 \mathcal L^{1+a+b}|\mathfrak f_N|^2
   =\mathcal Z(k_0)+O(h\log(1/h)),\qquad
 \mathcal Z(k_0)=(2\pi)^{1+a+b} B_0(k_0),
\]
where $a,b$ are evaluated at $k_0$.
\end{thm}
\end{samepage}

\begin{proof}
We first transfer all differences to the counting coordinate. Put $\eta=\xi_\nu^{-1}$, $u_j=t_j-g_j/N$, $v_j=t_{J_j}$ and
\[
 D_1(x,y)=\log\frac{\eta(x)-\eta(y)}{x-y},\qquad
 \sigma_1=\sum_j(\delta_{v_j}-\delta_{u_j}),
\]
with diagonal values by continuity. The Cauchy product formula shows that the last factors in the formula for $|\mathfrak f_N|$ become
\[
 \exp\left(\frac12\iint D_1\,d\sigma_1d\sigma_1
             +\frac12\sum_j\log\frac{\xi_\nu'(\lambda_j)}
                                         {\xi_\lambda'(\lambda_j)}\right)
 \mathcal C((j-g_j)_j,(J_j)_j)\prod_j\frac{\sin(\pi g_j)}\pi .
\]
The exponential has a positive analytic limit with error $O(\delta)$. Indeed $\eta=X_0+O(h)$ with derivatives, the logarithmic sum tends to $-\int_{-Q}^Q f'(v)\,dv$, and on $C^2$ tests $b_0$ the limit of $\sigma_1$ is
\[
 b_0(1+m/N)-b_0(1)+\int_0^1 f(X_0(t)) b_0'(t)\,dt .
\]
These estimates follow by the same Taylor expansions as in Lemma \ref{boxroots}.

For the remaining grid product first take $J_j=j$ while keeping the given $g_j$. Define
\[
 h_r(v,w)=\log(1+(v-w)/r)-\log(1+v/r)-\log(1-w/r).
\]
The log of the grid product is exactly
\[
 \sum_{j<l}h_{l-j}(g_j,g_l)-\sum_j\sum_{r\geq1}h_r(g_j,g_j)
\]
by Euler's sine product. Subtract half of each diagonal value from every pair. The unmatched diagonal sum is
\[
 -\frac12\sum_j\{T_j(g_j)+T_{N+1-j}(g_j)\},\qquad
 T_j(v)=\sum_{r\geq j}-\log(1-v^2/r^2)=v^2/j+O(j^{-2}).
\]
It equals $-(g_1^2+g_N^2)\log N/2$ plus an analytic limiting constant with error $O(\delta+h\log N)$. Indeed in the harmonic sums subtract the endpoint square before taking Riemann sums. In the $O(j^{-2})$ parts the same bound holds for the first derivative, so replacing $g_j$ by its near endpoint costs $O(h\log N)$.

The centered pair with $r=l-j$ and $v=g_j,w=g_l$ is
\[
 \log(1+(v-w)/r)-(v-w)/r+G_r(w)-G_r(v),\qquad
 G_r(v)=\mathop{\rm arctanh}(v/r)-v/r .
\]
The first terms have a limit given by integrating $-1/2$ times the squared divided difference of $f\circ X_0$ on $0<t<t'<1$. The error is $O(\delta)$ since $|v-w|/r=O(1/N)$ and $g_j$ samples a uniformly smooth function $O(\delta)$ close in $C^2$ to $f\circ X_0$. For fixed $r$ the differences of $G_r$ telescope to the last and first $r$ entries. Replacing these by endpoint values costs $O(1/(Nr))$ since $G_r'=O(r^{-3})$. The resulting series of endpoint differences multiplied by $r$ converges normally with tail $O(1/N)$. All constants are analytic locally, since the shifts stay in a compact subinterval of $(0,1)$.

Replacing the last integer by $H$ now multiplies this product by
\[
 \frac{g_N}{m+g_N}
 \prod_{j<N}\frac{H-j}{H-j+g_j}
 \prod_{r=1}^{N-1}(1+g_{N-r}/r).
\]
The middle product has an analytic positive limit by a Riemann sum. In the last product divide by the product with constant $g_N$, equal to $\Gamma(N+g_N)/(\Gamma(N)\Gamma(1+g_N))$. The log of the quotient differs from $\sum_{r<N}(g_{N-r}-g_N)/r$ by $O(h\log N)$, giving another regular integral. The new power of $N$ in the modulus is consequently
\[
 -1+g_N-(g_1^2+g_N^2)/2=-(1+\omega)/2 .
\]
In converting $N$ to $2\pi n/h$ the smooth constant can use the limiting shifts at cost $O(\delta)$. This proves the reference factor at the actual shifts.

It remains to move the integers near the $2$ ends. Their removed and inserted values $(u,v)$ in Frobenius notation are $(N-q_i,N-1+p_i)$ on the right and $(q_i,1-p_i)$ on the left. Set $V(z)=\prod_{j<N}(z-j)$ and $A_1(z)=\prod_{j\leq N}(z-j+g_j)$. The exact ratio of Cauchy determinants is
\[
 \left|\det\left[\frac1{v_i-u_j}\right]\right|
 \prod_i\left|\frac{V(v_i)A_1(u_i)(H-v_i)}
                   {V'(u_i)A_1(v_i)(H-u_i)}\right|.
\]
The $H$ factors cost $O(x+y)$ in the log. Separating the $2$ ends in the Cauchy determinant costs $O((x+y)^2)$, by the mixed second difference of the log at distances comparable to $N$.

In each $A_1(u)/A_1(v)$ freeze $g_j$ at the near endpoint $g_e$. The error in the log for a hook of length $d'=|u-v|$ is
\[
 O\left(\frac{d'}N\log\frac{eN}{d'}\right).
\]
Here cancellation near the removed integer is important. Interpolate the shifts linearly to the endpoint value. The derivative of the log ratio, up to sign, is a sum of
\[
 (g_j-g_e)\left(\frac1{u-j+\widetilde g_j}-
                        \frac1{v-j+\widetilde g_j}\right).
\]
Beyond $3d'$ sites from the endpoint, subtracting the reciprocals gives the stated absolute bound. Closer in, the term at $v$ costs $O(d'/N)$ since $v$ lies outside or equals $N$.

For the term at $u$ replace the numerator by $g_u-g_e$ at cost $O(d'/N)$. The sum of the reciprocals is bounded by $C(1+\log(d'/q_i))$ by pairing equal distances to the left and right of $u$. Its multiplier is $O(q_i/N)$, proving the estimate.

After freezing, the products of consecutive factors give, at each end,
\[
 \left|\det\left[\frac1{p_i+q_j-1}\right]\right|
 \prod_i\frac{|\sin(\pi z)|\Gamma(p_i+z)\Gamma(q_i-z)}
                 {\pi\Gamma(p_i)\Gamma(q_i)},\qquad z=z_\pm ,
\]
up to a log error $O(x+y)$. For instance on the right the extra factor per hook is
\[
 \frac{\Gamma(N-1+p_i)\Gamma(N-q_i+g_N)}
      {\Gamma(N-1+p_i+g_N)\Gamma(N-q_i)}.
\]
On the left use $1-g_1$ in place of $g_N$ in this factor. Their log bounds follow from the gamma ratio estimate at arguments comparable to $N$. By the hook-content formula and Giambelli's identity in Macdonald \cite{Mac} the displayed determinant product is $|s_\Lambda(1^z)|$ for the corresponding partition $\Lambda$. Indeed the single hook gives the indicated gamma factors divided by $p+q-1$, up to a sign depending on the column and the sign of $\sin(\pi z)$. Squaring proves the theorem.
\end{proof}

\subsection*{Summing the descendants}

There is a difficulty with replacing $z_\pm$ separately in each factor by $-C,-D$. Even a small change of the exponent in $h^\omega$ can be large on taking the thermodynamic limit. Moreover the shifts depend on the very partitions over which we are summing. We give the details of a cancellation which avoids a restriction on $\delta\log N$.

For a partition $\Lambda$ of size $l$ put
\[
 w_d(l)=\frac{(d)_l}{l!},\qquad
 \mathbb P_z^l(\Lambda)=\frac{s_\Lambda(1^z)^2}{w_{z^2}(l)},\qquad
 m_j(\Lambda)=l^{-1}\sum_{(i,k)\in\Lambda}((k-i)/l)^j,\quad j\geq1.
\]
Here $(d)_l=d(d+1)\cdots(d+l-1)$, $(d)_0=1$, and the empty diagram has zero moments. The weights sum to one by the Schur Cauchy identity, first for positive integers $z$ and then by polynomial continuation at each level. These are the $z$-measures with equal parameters studied by Borodin and Olshanski \cite{BO}. The sum is also the coefficient identity in Kitanine et al.\ \cite[Eq.~(3.15)]{KK}. To separate the summation from the Bethe equations we first consider fixed complex parameters. Put
\[
 \mathcal D=\{(m_j^+,m_j^-)_{j\geq1}:|m_j^\pm|\leq4^j\}.
\]
We call a function on $\mathcal D$ analytic if it is a uniform limit of functions of finitely many coordinates, holomorphic on neighborhoods of the corresponding closed polydisks.

\begin{samepage}
\begin{lem}\label{contentaverage}
For $z_+,z_-$ in a small complex neighborhood of a fixed compact subinterval of $(-1,0)$ and $\Phi$ analytic on $\mathcal D$ we have
\[
 \left|\sum_{\lambda^+,\lambda^-}
   \mathbb P_{z_+}^{l_+}(\lambda^+)\mathbb P_{z_-}^{l_-}(\lambda^-)
          \Phi(m^+,m^-)\right|\leq C_1\|\Phi\|_\infty
\]
uniformly in both levels. Replacing real parameters from this interval by analytic functions on $\mathcal D$ within $\eta$ of them in supremum norm changes the sum by $O(\eta\|\Phi\|_\infty)$ for $\eta$ small.
\end{lem}
\end{samepage}

\begin{proof}
Let $\widehat\chi_\Lambda$ be the irreducible character divided by the dimension, and $\#\pi$ the number of cycles including fixed points. The character formula for Schur functions and orthogonality give
\[
 \sum_{\Lambda\vdash l}\mathbb P_z^l(\Lambda)\widehat\chi_\Lambda(\pi)
  =\frac{\sum_{\tau\in S_l}z^{\#\tau+\#(\tau^{-1}\pi)}}{(z^2)_l}.
\]
Indeed this is the convolution square of $\tau\mapsto z^{\#\tau}$ divided by its value at the identity. Deleting a fixed point of $\pi$ divides numerator and denominator by $z^2+l-1$, by either fixing that point in $\tau$ or inserting it after one of the other letters. If $\pi$ moves $q$ letters, Cauchy-Schwarz therefore bounds the modulus by
\[
 (|z|^2)_q/|(z^2)_q|\leq C_1(1+q)^{C_2}.
\]
Indeed the moduli of the successive ratios are $1+O(1/q)$ uniformly, and the neighborhood avoids all zeros of the denominators.

For $l>0$ the content eigenvalues of the Jucys-Murphy elements \cite{Ju,Mur} show that $m_j$ is the scalar of $l^{-1-j}\sum_{i=1}^l(\sum_{k<i}(ki))^j$. A product of moments of total weight $w$ (give $m_j$ weight $j$) is thus a combination of normalized characters on permutations moving at most $2w$ letters, with positive coefficients of sum at most one, since $\sum_{i\leq l}(i-1)^j\leq l^{j+1}$. The bound just proved applies polynomially in $w$, also to products from $2$ independent diagrams. An analytic test in finitely many variables on $\mathcal D$ has coefficients bounded by its supremum times $4^{-w}$. These bounds are summable with any polynomial in $w$, since $\prod_{j\geq1}(1-2^{-j})^{-2}<\infty$. Passing to the uniform limit proves the first assertion.

For parameters $Z_\pm$ depending on the moments, integrate the fixed weights at $\zeta_\pm$ on circles of fixed small radius about $z_\pm$, with test
\[
 \frac{\Phi}{(\zeta_+-Z_+)(\zeta_--Z_-)} .
\]
By Cauchy's formula, with measure $d\zeta_+d\zeta_-/(2\pi i)^2$, this gives the desired sum at $Z_\pm$. Replacing $Z_\pm$ in the test by the centers changes the test by $O(\eta\|\Phi\|_\infty)$ in supremum norm. The first assertion gives the estimate.
\end{proof}

We now return to the shifts of the gas. On actual diagrams they are real and stay in a compact subinterval of $(-1,0)$.

\begin{samepage}
\begin{lem}\label{movingz}
For fixed levels $l_+,l_-$ the shifts $z_\pm$ are functions of the $2$ lists of moments $m_j^\pm$. They extend analytically to $\mathcal D$ with
\[
 |z_++C|+|z_-+D|=O(\delta).
\]
Writing $\mathbb P=\mathbb P_{z_+}^{l_+}(\lambda^+)\mathbb P_{z_-}^{l_-}(\lambda^-)$ with these varying shifts, we have
\[
 \sum_{\lambda^+,\lambda^-}\mathbb P\,\exp(O(\mathcal E))
       =1+O(\delta\log(e/\delta))
\]
for any real errors satisfying the bound of Theorem \ref{discrete}.
\end{lem}
\end{samepage}

\begin{proof}
We first justify the analytic dependence. Given a trial shift $g$, let $\eta_g=(\xi_\lambda-g/N)^{-1}$. The exact equation for $g$ is
\[
 g(v)=\frac1{2\pi}\sum_{j=1}^N
     \{\vartheta(v-\lambda_j)-\vartheta(v-\eta_g(t_{J_j}))\}.
\]
Start with the reference labels. On a small fixed ball about their exact shift in the supremum norm on a thin closed complex neighborhood of $[-Q,s]$ this map is a contraction for large $N$. To spell this out, take functions holomorphic in the interior, and extend the real interval slightly at both ends before thickening it. All inverse evaluations lie in a strictly smaller neighborhood, where Cauchy bounds control derivatives. The inverses exist there by the inverse function theorem with uniform radii since $\xi_\lambda\to\xi$ and $\xi'>0$. Differentiation in direction $b_0$ gives
\[
 \frac1N\sum_j
 \frac{k(v-\eta_g(t_{J_j})) b_0(\eta_g(t_{J_j}))}
 {(\xi_\lambda'-g'/N)(\eta_g(t_{J_j}))}.
\]
The bound on the real interval tends to at most $\sup_v\int_{-Q}^Q k(v-w)\,dw<1$, using absolute values and the midpoint sum. The same strict bound with a margin holds on a sufficiently thin neighborhood by uniform continuity of the kernel and the $O(1/N)$ inverse perturbation.

For a test $B(j)=\vartheta(v-\eta_g(t_j))$ the change in the sum of the $B$'s is exactly
\[
 \sum_{\lambda^+}\{B(N+c_0)-B(N+c_0-1)\}
 +\sum_{\lambda^-}\{B(-c_0)-B(1-c_0)\},
\]
where the sums run over boxes of content $c_0=k-i$, by telescoping along rows. Each difference is analytic in $c_0/N$ on a fixed disk and bounded there by $O(1/N)$, also for its first variation in $g$. Summing its Taylor series over boxes uses only $l$ and $l(l/N)^j m_j$.

Hence on $\mathcal D$ the whole perturbation and its derivative are $O((l_++l_-)/N)$. The contraction persists, maps the ball to itself and gives the asserted uniform analytic approximation by iteration and truncation. The extension is real for real moments by conjugation symmetry. For actual diagrams its solution is the Bethe shift by uniqueness.

Apply Lemma \ref{contentaverage} with $\Phi=1$, centers $-C,-D$ and displacement $O(\delta)$. The sum of the varying weights is $1+O(\delta)$. We will also use this estimate after adding a prescribed diagonal hook of length $d'$ in the moment arguments only. Indeed all other hooks keep their contents. At old size $l-d'$ the new moment is the old one multiplied by $(1-d'/l)^{j+1}$ plus a constant of modulus at most $d'/l$. This substitution maps $\mathcal D$ into itself, even on diagrams which do not admit the insertion. The lemma therefore applies at the smaller level with the same bound. The substituted shifts are real there, so all these weights are positive.

It remains to control $\mathcal E$. We claim that at either nonzero level $l$,
\[
 \sum\mathbb P\sum_i(d_i'/l)^{1/2}=O(1).
\]
Divide the hooks with $q_i\geq p_i$ into dyadic classes of $q_i$, and the others into dyadic classes of $p_i$. Keep the last hook in each class aside, ordering both coordinates decreasingly. These exceptional hooks cost a bounded geometric sum for every diagram. For any other hook $(p,q)$ remove it, keeping a later hook $(p',q')$ in the same class. By the Cauchy determinant formula the factor for interaction with another hook is the square of
\[
 \frac{|p-p'||q-q'|}{(p+q'-1)(p'+q-1)}\leq1 .
\]
For a retained hook in the $q$-class we have $q'\geq q/2$ and the quotient is bounded by $p/q'$. In either class it is therefore at most $2\min(p,q)/\max(p,q)$. The isolated squared hook factor is bounded by $C(p/q)^{2z}/(p+q-1)^2$ by the gamma formula. Since $|z|<1$, the product is at most $C/(d')^2$ where $d'=p+q-1$.

At the same parameter the change of normalization costs at most
\[
 \frac{w_{z^2}(l-d')}{w_{z^2}(l)}
 \leq C\left(\frac{l+1}{l-d'+1}\right)^{1-\varepsilon}
\]
for some $\varepsilon>0$. For fixed $p,q$ the insertion is unique when possible. Sum over the smaller diagrams using positivity and the preceding analytic estimate with the prescribed hook. Since there are $d'$ choices at length $d'$, the remaining bound is a constant times
\[
 \sum_{d'=1}^l\frac{(d'/l)^{1/2}}{d'}
      \left(\frac{l+1}{l-d'+1}\right)^{1-\varepsilon}=O(1),
\]
by splitting at $l/2$. This proves the claim.

Finally write $t_i=d_i'/l$ at each end. Its contribution to $\mathcal E$ is $hl(\log(e/(hl))+\sum t_i\log(1/t_i))$. By convexity,
\[
 e^{\alpha\sum t_i\log(1/t_i)}-1
 \leq\sum_i t_i(t_i^{-\alpha}-1)\leq C\alpha\sum_i\sqrt{t_i},
 \qquad 0\leq\alpha\leq1/4 .
\]
Apply this to both ends, bounding the exponential of a sum by the average of the exponentials of twice each term. The claim proves the error estimate.
\end{proof}

Here is the form of the result we will use. Put $D_d(l)=h^d w_d(l)$, and $a_0=a(k_0), b_0=b(k_0)$.

\begin{samepage}
\begin{cor}\label{block}
At fixed $k_0,l_+,l_-$ the sum over both partitions satisfies
\[
 \sum|\mathfrak f_N|^2
  =h B_0(k_0)D_{a_0}(l_+)D_{b_0}(l_-)\exp(O(\delta L_{xy})),
 \qquad
 L_{xy}=1+|\log(h+x)|+|\log(h+y)|.
\]
The bounds are uniform as $\delta\to0$, with no restriction on the ratio of the levels.
\end{cor}
\end{samepage}

\begin{proof}
In Theorem \ref{discrete} extract the $2$ normalized weights. The logarithmic derivative of $D_d(l)$ in $d$ is $\log h+\sum_{j=0}^{l-1}(j+d)^{-1}=\log(h+hl)+O(1)$ on compact subintervals of $(0,1)$. Now use Lemma \ref{movingz} and $\log(e/\delta)\leq C L_{xy}$.
\end{proof}

\section{The contribution of the particle states}

We apply the sum just obtained in $2$ ways. We first keep the total momentum fixed and approach the Lieb energy. We then let the momentum vary as well. In both calculations the states we count are exact eigenstates of the finite gas. We make no spectral assumption on the omitted states.

\subsection*{At fixed momentum}

For a positive lattice momentum $p$ let $S_N(p,dE)$ denote the full box measure of Section 7. A normalized state of this momentum carries mass $\mathcal L|\mathfrak f_N|^2$, by translation of the local density. Put
\[
 v=E_{\rm I}'(p),\quad \alpha=v-c,\quad \lambda=v+c,\quad
 H_{\rm B}(p)=\frac{\Gamma(\mu)\mathcal Z(p)}
             {\pi(2\pi\alpha)^a(2\pi\lambda)^b}.
\]
Unless indicated otherwise the exponents here are evaluated at $p$. In taking limits the allowed $p$ can vary in a compact subinterval of $(0,\infty)$. Uniformity below refers to such intervals for a fixed gas.

\begin{samepage}
\begin{thm}\label{fixedbox}
Let $\sigma\downarrow0$, $h=o(\sigma)$. Retain all the descendants with $k_0=p-x+y$ and $0\leq x,y\leq\sqrt\sigma$, obtaining a submeasure $S_N^{\rm part}$. Then for every continuous compactly supported test $w$,
\[
 \begin{split}
 \sigma^{\mu-1}\int w\left(\frac{E-E_{\rm I}(p)}\sigma\right)
                    S_N^{\rm part}(p,dE)
  ={}& H_{\rm B}(p)\int_{\mathbb R}
    w(z)|z|^{-\mu}\\
    &\quad\cdot\left(\sin(\pi a)1_{z<0}+\sin(\pi b)1_{z>0}\right)dz+o(1).
 \end{split}
\]
The same result holds for bounded interval indicators. For $w\geq0$ the right side is a lower bound up to $o(1)$ for the full measure.
\end{thm}
\end{samepage}

\begin{proof}
For later use the elementary quadrature behind this limit is
\[
 \sum_{hl\leq t}D_d(l)=
 \frac{h^d\Gamma(m+1+d)}{\Gamma(1+d)\Gamma(m+1)}
 =\frac{t^d}{\Gamma(1+d)}+O(h(t+h)^{d-1}),\qquad m=[t/h],
\]
uniformly for $d$ in compact subintervals of $(0,1)$. This follows by the binomial series and the gamma ratio estimate. Also $D_d(l)\asymp h(h+hl)^{d-1}$.

On $x,y\leq A\sigma$ with $A$ fixed, Lemma \ref{boxroots} gives
\[
 E_{\rm ex}-E_{\rm I}(p)=-\alpha x+\lambda y+O(h+(x+y)^2).
\]
In Corollary \ref{block} replace $a_0,b_0$ by $a,b$ with the same log error, and replace $B_0(k_0)$ by $B_0(p)$. This error tends to zero after summation even when $h$ is arbitrarily small. Indeed for any small $e>0$ the absolute relative error on a square of side $R\geq h$ is bounded by
\[
 C_e R(h+x)^{-e}(h+y)^{-e}
\]
for small $R$, using $|e^t-1|\leq |t|e^{|t|}$. Summing costs $O(R^{a+b+1-2e})$ if $e<\min(a,b)$. The quadrature thus gives, on this square of side $A\sigma$ after rescaling, the integral
\[
 \frac{2\pi B_0(p)}{\Gamma(a)\Gamma(b)}
 \int_0^A\!\!\int_0^A w(-\alpha X+\lambda Y)X^{a-1}Y^{b-1}\,dX\,dY .
\]
Interval boundaries have zero limiting mass.

On dyadic shells $\max(x,y)\asymp R$, $A\sigma\leq R\leq\sqrt\sigma$, the energy condition gives $x,y\asymp R$ for large $A$. At fixed $y$ the allowed interval in $x$ has length $O(\sigma)$ since $R^2\leq\sigma$. Each shell has mass $O(\sigma R^{a+b-1})$, giving a normalized tail $O(A^{-\mu})$.

We may thus let $A$ tend to infinity. On the positive side of $z=-\alpha X+\lambda Y$ the remaining integral after scaling is
\[
 \int_0^\infty t^{a-1}(1+t)^{b-1}\,dt
   =\frac{\Gamma(a)\Gamma(\mu)}{\Gamma(1-b)} .
\]
On the negative side exchange $a,b$. Reflection gives the stated factors. For $w\geq0$ each omitted state can only increase the integral.
\end{proof}

For this family the weight above the particle energy is therefore $\sin(\pi b)/\sin(\pi a)$ times the weight in the reflected interval below it, to leading order. This recovers the asymmetry predicted by Kitanine et al.\ \cite[Eq.~(4.29)]{KK}. The exact energy bound controls the region where the $2$ soft contributions nearly cancel.

\subsection*{A nonlinear integral at the edge}

What estimate would be needed if we worked directly with a continuum integral? Put $k=p-x+y$ and take $x,y\geq0$. Let $\psi(p,x,y)$ be a smooth cutoff equal to one at the corner and supported sufficiently near it. Consider the measure
\[
  \frac{2\pi B_0(k)\psi(p,x,y)}
       {\Gamma(a(k))\Gamma(b(k))}
       x^{a(k)-1}y^{b(k)-1}\,dx\,dy .
\]
This is the continuous weight suggested by Corollary \ref{block}. The next result concerns this integral itself. Identifying the full measure of the gas with such an integral up to a regular error would be an additional step.

\begin{samepage}
\begin{prop}\label{continuous}
For any smooth energy map
\[
 z=E_{\rm I}(k)-E_{\rm I}(p)+c(x+y)+O((x+y)^2)
\]
the pushforward of the displayed weight satisfies Definition \ref{law} with $S_0=0$ and $H_1=H_{\rm B}$, uniformly on compact momentum intervals in $(0,\infty)$.
\end{prop}
\end{samepage}

\begin{proof}
Set $X=-x\int_0^1 z_x(p,tx,ty)\,dt$, $Y=y\int_0^1 z_y(p,tx,ty)\,dt$. This preserves the axes, has derivative $\operatorname{diag}(\alpha,\lambda)$ at zero and gives $z=Y-X$. In these coordinates subtract on the entire quadrant the density
\[
 \frac{2\pi B_0(p)\alpha^{-a}\lambda^{-b}}{\Gamma(a)\Gamma(b)}
        X^{a-1}Y^{b-1}.
\]
Its integral along $Y-X=z$ is exactly the leading term by the beta calculation above. Write $T$ for the difference and $r=X+Y$. Choose $0<4e<\min(a,b,\mu)$ uniformly. Then
\[
 |T|+|(X\partial_X+Y\partial_Y)T|
       \leq C r^{4e}X^{a-1-e}Y^{b-1-e}.
\]
Indeed near zero the smooth factors and exponents differ from their corner values by $O(r)$, also after radial differentiation. Interpolate the exponents and absorb the resulting logarithms by $X^{-e/2}Y^{-e/2}$, taking their variation smaller than $e/2$. Off the support at infinity use $(XY)^e\leq r^{2e}$.

Scale both variables by $|z|$ on the line of integration. The bound is integrable on each resulting line $Y-X=\pm1$ since the exponent at infinity is $-1-\mu+2e$. The derivative $z\partial_z$ acts by the radial derivative plus the contribution of the length factor. Dominated differentiation thus gives both required bounds with $\beta=2e$.
\end{proof}

\subsection*{At the turning momentum}

We next integrate in momentum, with the factor $h$ in the Riemann sum. Return to $a,b$ evaluated at $p_t$, set $d_0=a+b$, $\theta=d_0-1/2$, $\alpha=u-c$, $\lambda=u+c$, $\kappa=E_{\rm I}''(p_t)$, and put
\[
 V=\kappa(k_0-p_t)^2/2,\qquad X=\alpha x,\qquad Y=\lambda y .
\]
For a small energy scale $R$ retain the descendants with
\[
       V+Y\leq R,\qquad X\leq2R .
\]
Use the exact energies and momenta of these states. Write $I_{N,R}$ for the resulting measure of $\Delta=E-up+B_{\rm I}$, with mass $2\pi W_0(p)|\mathfrak f_N|^2$ per state. Write $I_N$ for the same measure without any restriction on states. Since $H$ is the largest integer and the $2$ ends are separated, no state is counted twice.

\begin{samepage}
\begin{lem}\label{boxcomparison}
Take $R=\sigma^{6/7}$, $h\leq\sigma^2$. Uniformly for intervals $J\subset[-A\sigma,A\sigma]$, $A$ fixed, we have
\[
 I_{N,R}(J)=
 \frac{B_1}{\Gamma(a)\Gamma(b)}
 \int_{\substack{V,Y,X\geq0\\ V+Y\leq R,\ X\leq2R}}
 1_J(V+Y-X)\,V^{-1/2}X^{a-1}Y^{b-1}\,dV\,dX\,dY
       +o(\sigma^{1+\theta}),
\]
where $B_1=2\pi W_0(p_t)B_0(p_t)\sqrt{2/\kappa}\,\alpha^{-a}\lambda^{-b}$.
\end{lem}
\end{samepage}

\begin{proof}
Lemma \ref{boxroots} gives $\Delta=V+Y-X+O(h+R^{3/2})$. The $R^{3/2}$ includes the cubic Taylor remainder of the hard energy. For upper and lower bounds enlarge and shrink $J$ at both ends by this error, allowing an empty inner interval. These bounds now depend only on $k_0,l_+,l_-$.

By Corollary \ref{block} we can freeze the weight and both exponents at $p_t$, with a log error $O(\sqrt R\,L_{xy})$. As in Theorem \ref{fixedbox}, summation over the entire region costs $O(R^{d_0+1-2e})$ in absolute error, since the width in $k_0$ is $O(\sqrt R)$. Take $e<\min(a,b,1/8)/2$. The result is $o(\sigma^{d_0+1/2})$.

At fixed $X,Y$, summing the $h$-spaced hard momenta costs $O(h)$ in length since the allowed set consists of at most $2$ intervals. The change in length caused by the energy errors is $O(\sqrt{h+R^{3/2}})$ by the square root at the turn. The exact length in the quadratic model, after imposing $V+Y\leq R$, is a function of $X,Y$ bounded by $C\sqrt R$ with uniform H\"older exponent $1/2$ and constant independent of $R,J$. Indeed it is the difference of the square roots of clipped endpoints, multiplied by $2\sqrt{2/\kappa}$.

For completeness, on $[0,T]$, $T\asymp R$, the discrete quadrature above and $t^{d-1}dt/\Gamma(d)$ have masses differing by $O(hT^{d-1})$. After normalizing to probability their cumulative functions differ in $L^1$ by $O(h)$, by the integrated quadrature bound. Pairing equal quantiles gives mean distance equal to this $L^1$ difference, by integrating the area between the graphs. Thus for the length function the cost is $O(\sqrt h)$ by Cauchy-Schwarz, with another $O(h/\sqrt R)$ from the normalizations. Apply this in both coordinates, including the fixed scale factors. The total additional error is bounded by
\[
 C R^{d_0}\left(\sqrt h+R^{3/4}+h/\sqrt R\right)=o(\sigma^{d_0+1/2}),
\]
since $d_0<1$. Changing the hard variable to $V$ gives the result.
\end{proof}

This estimate is uniform as the box grows at fixed resolution. The moving cutoff $R$ will contribute to the common background. Use the same cutoff for all the bins in one comparison, and write
\[
 P_{N,R}^q(\xi)=\frac{I_{N,R}([\sigma(\xi-q),\sigma(\xi+q)])}{2q\sigma}
\]
for the bin of half width $q\sigma$. Put
\[
 K_1=\frac{B_1\sqrt\pi}{\Gamma(a)\Gamma(b+1/2)},\qquad
 H_*= W_0(p_t) H_{\rm B}(p_t)\sqrt{2/\kappa}.
\]

\begin{samepage}
\begin{thm}\label{micropeak}
With the cutoffs of Lemma \ref{boxcomparison} and $q=1,2,4$, uniformly for bounded centers $\xi$, the selected exact states give
\[
 P_{N,R}^q(\xi)=K_1\frac{R^\theta}{\theta}
             +C_-(q\sigma)^\theta{\cal F}(\xi/q)+o(\sigma^\theta)
 \qquad(\theta\ne0).
\]
Here $C_-$ and the profile $\mathcal F$ are those of Theorems \ref{peak} and \ref{bin} with the above $H_*$. When $\theta=0$ we have
\[
 P_{N,R}^q(\xi)=K_1\log\frac{R}{q\sigma}
          +K_2+K_1{\cal F}(\xi/q)+o(1)
\]
with a common constant $K_2$ and the logarithmic profile. In particular for the selected states the $2$ limits in Corollary \ref{resolution} hold when maximizing over $|\xi|\leq 5$.
\end{thm}
\end{samepage}

\begin{proof}
Integrate first on $Y+V=t$. By the beta integral the density of the comparison measure at $z$ with $|z|\leq A\sigma$ is
\[
 K_1\int_{\max(0,z)}^R (t-z)^{a-1}t^{b-1/2}\,dt .
\]
For $\theta\ne0$ this is $K_1R^\theta/\theta$ plus the following terms on the negative and positive sides, respectively,
\[
 K_1\Gamma(-\theta)|z|^\theta
 \left\{
 \frac{\Gamma(b+1/2)}{\Gamma(1-a)},\
 \frac{\Gamma(a)}{\Gamma(1/2-b)}
 \right\},
\]
up to $O(|z|R^{\theta-1})$. Indeed scale by $|z|$, subtract the common tail $t^{\theta-1}$ above $2$ in the scaled variable and use the beta integral as in Lemma \ref{modelintegral}. The reflection formula gives $C_-,C_+$ since $H_*=B_1\Gamma(\mu_*)/\pi$. The ratio of the second coefficient to the first is $\cos(\pi b)/\sin(\pi a)$.

At $\theta=0$ the integral has leading term $K_1\log(R/|z|)$ with possibly different constants. Keeping $b$ fixed and letting $a\to1/2-b$, the ratio above is $1-\pi\theta\tan(\pi b)+O(\theta^2)$. The first coefficient has residue $-K_1$ at zero, so the positive side gains $\pi K_1\tan(\pi b)$. The subtracted tail is locally uniform in the parameters, justifying passage to zero. Now integrate over the bin and use $\sigma R^{\theta-1}=o(\sigma^\theta)$. The limiting signed profiles have unique maximizing centers $q\xi_*$ strictly inside the indicated interval. The background cancels in differences, since $R$ is common.
\end{proof}

\begin{samepage}
\begin{cor}\label{lower}
For each fixed $\xi$, set $P_N(\xi)=I_N([\sigma(\xi-1),\sigma(\xi+1)])/(2\sigma)$. Without a spectral hypothesis on the gas,
\[
 \begin{aligned}
 \liminf_{\sigma\downarrow0,\ h\leq\sigma^2}
       \sigma^{-\theta}P_N(\xi)&\geq C_-{\cal F}(\xi)>0
                                      &&(\theta<0),\\
 \liminf_{\sigma\downarrow0,\ h\leq\sigma^2}
       \frac{P_N(\xi)}{\log(1/\sigma)}&\geq K_1/7>0
                                      &&(\theta=0).
 \end{aligned}
\]
These bounds apply on both sides of the turn, including bins with $|\xi|>1$.
\end{cor}
\end{samepage}

\begin{proof}
Every omitted weight is positive or zero. For $\theta<0$ we have $R^\theta=o(\sigma^\theta)$, and for $\theta=0$ use $\log(R/\sigma)=\log(1/\sigma)/7$. For any local weak limit of the full measures, the same lower bounds hold on closed bins by the closed set inequality, taking the volume limit at fixed $\sigma$ before shrinking the bin.
\end{proof}

The factor $1/7$ records our choice of cutoff. The lower bound detects divergence, but cannot by itself identify the ratio of the $2$ leading coefficients. To find this ratio we take the thermodynamic limit first and control the remaining states in time.

The distinction between estimating an individual family and justifying a full summation occurs also in Kozlowski's analysis of the XXZ chain \cite[Section 2.3]{Koz}. Here all the lower bounds were obtained before passing to the thermodynamic limit. No exchange of an infinite form factor sum with differentiation in the energy has been used.

\section{Summing the full spectrum}\label{fullsection}

A state can have the correct momentum and energy with several particles far from the filled interval. Positivity, which gave the lower bounds, is of little help in discarding such states. We shall let a single particle or hole vary, keeping the sum over all the other integers inside a determinant. Unless the selected site is at an endpoint or at the turn, this variation gives cancellation in time.

The difficulty is that changing one integer changes every root. Kojima, Korepin and Slavnov \cite{KKS} introduced dual fields, and Kozlowski and Terras \cite{KT} used functional translations to perform a determinant summation. We keep the exact finite determinant, first holding the shift fixed, then restoring its dependence on the state by an absolutely convergent Fourier series in the Chebyshev moments of the changed sites.

We take the volume limit at fixed time. Only then do we let time increase and ask which states still contribute to the leading term.

\begin{samepage}
\begin{thm}\label{fullray}
For the repulsive gas the joint measures $h\sum_p\delta_p\,S_N(p,dE)$ have a local weak limit on $p>0$. For $u>c$ and the windows $W_0,\chi$ supported sufficiently close to $p_t,0$, respectively, its transform defined in Section \ref{timepart} satisfies
\[
 J(t)=\sqrt\pi B_1 e^{i\pi(\theta/2-b)}t^{-1-\theta}+r(t),
 \qquad r^{(j)}(t)=O_{j,\epsilon}(t^{-2-\theta-j+\epsilon})
\]
as $t\to+\infty$ for every integer $j\geq0$ and $\epsilon>0$. The estimates are locally uniform in the gas and~speed.
\end{thm}
\end{samepage}

\subsection*{Arbitrary excited states in a bounded energy interval}

We now sum over all sets of Bethe integers. We use the completeness theorem of Dorlas \cite{Dor} for the repulsive gas on the circle. Write $I=\{1,\ldots,N\}$, let $J$ be any set of $N$ integers, and put
\[
 t_j=(j-1/2)/N,\qquad
 \Lambda=\sum_{l\in J}\delta_{t_l}-\sum_{j\in I}\delta_{t_j}.
\]
In this calculation $k(x)=2\pi n(x-1)$ denotes momentum measured from the right endpoint. Write $e(k)=E(P^{-1}(k))$, so $P^{-1}(k(x))=X_0(x)$. We write $\Lambda(e)$ for $\Lambda(e\circ k)$, and similarly for other functions of momentum. In particular $p=\Lambda(k)$. Put
\[
 D=\Lambda\left(\frac{(k+\pi n)^2-(\pi n)^2}{2}\right).
\]
Every changed site contributes positively to $D$, whether a particle or a hole.

\begin{samepage}
\begin{lem}\label{allroots}
There is a constant $c_0>0$ depending only on $n$ such that $E_{\rm ex}\geq c_0 D$. On any fixed bounded range of $D,|p|$, all sites lie in the interior of a fixed compact interval $K$ in the $x$ coordinate, and $\Lambda$ is uniformly bounded on $C^1(K)$.

Let $T_l$ be the Chebyshev polynomials on $K$, $q_l=T_l/l^2$, $w_l=\Lambda(q_l)$ for $l\geq1$. Then $|w_l|\leq B$ for a fixed $B$. For some $\tau>0$ and all large $N$ the shift $g$, the inverse counting function $\eta=(\xi_\lambda-g/N)^{-1}$ and the root difference $\Sigma$ on analytic tests extend to bounded holomorphic functions of the moments on
\[
 |w_l|\leq 4B e^{\tau l}.
\]
They have uniform limits there with error $O(1/N)$. In particular
\[
 E_{\rm ex}=\Lambda(e)+O(1/N)
\]
uniformly on the indicated range.
\end{lem}
\end{samepage}

\begin{proof}
For sorted real bare momenta $r_i$ let $z_i$ be the corresponding roots, so
\[
 r_i=z_i+\mathcal L^{-1}\sum_j\vartheta(z_i-z_j).
\]
Their order agrees with that of the $r_i$ by subtraction. Write $A$ for the derivative of this map and $V=A^{-1}z$ for the gradient of $\sum_i z_i^2/2$ in $r$. Then $V$ is increasing. Indeed replace $A$ by $1+\beta(A-1)$ with $0\leq\beta\leq1$. As long as $V$ is nondecreasing,
\[
 \sum_j\big(K_0(z_{i+1}-z_j)-K_0(z_i-z_j)\big)(V_i-V_j)\leq0
\]
by monotonicity of $K_0$ in absolute distance. Subtraction gives
\[
 V_{i+1}-V_i\geq (z_{i+1}-z_i)/(1+2n)
 \geq (r_{i+1}-r_i)/(1+2n)^2 ,
\]
precluding a first equality of adjacent velocities.

In a direction $w$ put $v=A^{-1}w$. A second differentiation gives the quadratic form
\[
 \sum_i v_i^2-\mathcal L^{-1}\sum_{i<j}
 K_0'(z_i-z_j)(V_i-V_j)(v_i-v_j)^2
 \ \geq\ \|v\|^2\ \geq\ (1+2n)^{-2}\|w\|^2 .
\]
Here $A$ is the identity plus a graph Laplacian. Replacing all its edge weights by $2/\mathcal L$ gives the upper bound on $A$. At the ground momenta $r_i^0=k(t_i)+\pi n$ the vector $V-c_0 r^0$, $c_0=(1+2n)^{-2}$, is nondecreasing with mean zero. The displacement $h(J_i-i)$ is nondecreasing as well, since the $J_i$ are strictly increasing integers. Thus the scalar product is $\geq0$. Taylor's inequality along this displacement proves the comparison with the free kinetic energy excess $D$.

Each changed site contributes at least a constant times $\min(|x|,|x-1|)$ to $D$, giving the asserted compact interval. Subtract from a test its affine interpolant at $0,1$. The remainder is bounded by the same distance times twice the derivative bound, while the affine part is controlled by $p$. This proves the $C^1$ estimate and hence the moment bound since $\|T_l'\|_\infty=O(l^2)$.

For $b=\sum_{l\geq0}b_l T_l$ put $\Lambda_w(b)=\sum_{l\geq1}l^2 b_l w_l$. For bounded holomorphic functions on a fixed neighborhood of $K$, the coefficients decay exponentially. Thus the functional is bounded uniformly in the moments for small $\tau$.

Indeed, after rescaling $K$ to $[-1,1]$ and substituting $(z+z^{-1})/2$, we obtain a Laurent series on an annulus about the unit circle. Its exponential decay gives uniform convergence for $|w_l|\leq 4B e^{\tau l}$. At the actual moments the sum agrees with $\Lambda(b)$.

For a trial shift $g$ put $\eta_g=(\xi_\lambda-g/N)^{-1}$. The exact equation extended in the moments is
\[
 2\pi g(v)=\sum_{j\in I}
 \big(\vartheta(v-\lambda_j)-\vartheta(v-\eta_g(t_j))\big)
 -\Lambda_w\big(\vartheta(v-\eta_g(\cdot))\big).
\]
Take the supremum norm on a thin closed complex neighborhood of $X_0(K)$, working with functions holomorphic in its interior. On any fixed ball, for large $N$ the inverse is defined on a fixed smaller neighborhood of $K$ with image strictly inside the first domain. This follows from $\xi_\lambda=\xi+O(N^{-2})$ by midpoint quadrature and Lemma \ref{boxroots}, $\xi'>0$ on the real interval and the uniform inverse function theorem. Use this smaller neighborhood to choose $\tau$. By Taylor expansion and Cauchy estimates,
\[
 \eta_g=X_0+\frac{g\circ X_0}{N\,\xi'\circ X_0}+O(N^{-2}).
\]
Thus the right side divided by $2\pi$ is
\[
 {\cal K}g(v)-\frac1{2\pi}\Lambda_w\big(\vartheta(v-X_0(\cdot))\big)+O(N^{-1}).
\]
The error holds also for the first derivative in the trial shift by using a slightly larger ball. The integral operator has norm strictly below one on the thin neighborhood by its absolute row bound. Choose the ball large enough to absorb the uniformly bounded source. The map is a contraction into this ball for all large $N$. Iteration proves holomorphic dependence, and the solution differs by $O(N^{-1})$ from the solution $g_\infty$ of the displayed limiting equation. For the actual moments the real solution gives the Bethe roots by uniqueness.

Finally for a test $b$ holomorphic on a fixed neighborhood of $X_0(K)$ we have
\[
 \begin{split}
 \Sigma_w(b)&=\sum_{j\in I}\big(b(\eta(t_j))-b(\lambda_j)\big)
                   +\Lambda_w(b\circ\eta)\\
 &=\Lambda_w(b\circ X_0)+\int_{-Q}^Q g_\infty(v)b'(v)\,dv+O(N^{-1}).
 \end{split}
\]
The error is uniform for bounded tests, shrinking neighborhoods and $\tau$ if needed. For $b(v)=v^2/2$ use symmetry of $\mathcal K$ and $(1-{\cal K})W=v$. The resulting function of $s=X_0(x)$ inside $\Lambda_w$ is
\[
 s^2/2-\frac1{2\pi}\int_{-Q}^Q W(v)\vartheta(v-s)\,dv .
\]
Its derivative is $W(s)$, so it differs from $E(s)$ by a constant killed by $\Lambda_w$. This proves the energy assertion.
\end{proof}

\subsection*{A matrix with removable singularities}

\begin{samepage}
\begin{lem}\label{frozen}
On the above momentum and energy sets, for $p>0$,
\[
 |\mathfrak f_N|^2=L_N(w)(\det A_{I,J}(w))^2,\qquad
 A_{jl}=\frac{\sin(\pi g_j)}{\pi(l-j+g_j)}
                         +N^{-1}C_N(t_j,t_l).
\]
Here the columns range over all sites of $K$ and $g_j=g_N^*(t_j)$. The scalar $L_N$ and the functions $g_N^*,C_N$ are bounded, analytic in the independent variables above, real for real variables and converge uniformly, with all spatial derivatives on the real intervals. Also $L_N>0$ for real variables and large $N$.
\end{lem}
\end{samepage}

\begin{proof}
Put $g_N^*=g\circ\xi_\lambda^{-1}$ and $M(v)=\exp\left(\tfrac12\Sigma_w(\log(1+(v-\cdot)^2))\right)$. At actual moments $\mathcal P(v+i)=M(v)e^{i\pi g(v)}$ by the arguments of the factors. Take $v=\lambda_j$, $D=\nu_l-v$ and $m_i=\lambda_i-v$. Then
\[
 \sum_i (K_0(m_i)-1)\frac{d_i}{D-m_i}
      =\frac{2M(v)(\cos(\pi g_j)+D\sin(\pi g_j))}{1+D^2}-1 .
\]
Indeed $\sum d_i/(D-m_i)=1$ since $\mathcal P(\nu_l)=0$. Use also
$(1+D^2)/(D-m_i)=(1+m_i^2)/(D-m_i)+D+m_i$.
Multiply $[b_j/(\nu_l-\lambda_j)]$ on the left by the matrix defining $T_N$ and divide each row by $2M(\lambda_j)$. Since $b_j=2M(\lambda_j)\sin(\pi g_j)$, the result, with the normalization included and the column now indexed by its integer $l$, is
\[
 A_{jl}=\frac{\sqrt{\eta'(u_j)\eta'(t_l)}}{\pi N}
 \left(\frac{\sin(\pi g_j)/D-\cos(\pi g_j)}{1+D^2}
                   +\frac1{2M(\lambda_j)}\right),\quad
 u_j=t_j-g_j/N,\quad D=\eta(t_l)-\lambda_j .
\]
For independent moments define the entries by this last expression. As $\eta(u_j)=\lambda_j$, subtracting $1/(t_l-u_j)$ from
$\sqrt{\eta'(u_j)\eta'(t_l)}/D$ leaves a regular analytic kernel. This gives exactly the stated sine quotient, extended by continuity at integer shifts. The finite density formula, squared, now gives
\[
 L_N=\frac{\exp\left(-\tfrac12(\Sigma_w\otimes\Sigma_w)
                 \log(1+(v-y)^2)\right)}{G_\lambda G_\nu}
       \prod_{j\in I}\frac{(\xi_\lambda-g/N)'(\lambda_j)}{\xi_\lambda'(\lambda_j)} .
\]
For coincident roots or zero sines use continuity. At fixed labels and variable $\mathcal L$ the squared matrix element is real analytic by the Bethe equations, the coordinate wave functions after rescaling the box and their positive norms. As $\mathcal L\to\infty$ at fixed $N$, $g_j=p/\pi+O(\mathcal L^{-3})$ by the arctangent expansion. Since $p$ is a positive constant times $\mathcal L^{-1}$, the exceptional lengths are isolated.

Interpret $G_\nu$ by its Fredholm series with kernel $K_0(\eta(x)-\eta(y))\eta'(y)/(2\pi)$ and integration functional $N^{-1}(\sum_I\delta_{t_i}+\Lambda_w)$. It is the finite determinant at the actual moments. The absolute bound for term $r$ is $C^r r^{r/2}/r!$ by the determinant inequality and the functional norm in each variable. Thus both Gaudin determinants converge uniformly to $\det(1-{\cal K})>0$, by quadrature and the change to root variables. The product in $L_N$ converges by expanding its logarithm. This proves all assertions, with spatial derivatives by restriction to smaller neighborhoods.
\end{proof}

\subsection*{A bound for the sum over integer sets}

The following estimate controls a sum with complex shifts without a loss in the box length. The transpose is essential. We write $\|\cdot\|_1,\|\cdot\|_2$ for the trace and Hilbert-Schmidt norms. Put $I=\{1,\ldots,N\}$, $x_k=(k-1/2)/N$ and let $K$ consist of the sites in a fixed bounded interval containing $[0,1]$ in its interior. With $g$ a complex function on $[0,1]$, put
\[
 A_{jk}=\frac{\sin(\pi g(x_j))}{\pi(k-j+g(x_j))}+C_{jk},
 \qquad j\in I,\quad k\in K,
\]
using removable values. Suppose $\|g\|_{C^3}+\|C\|_1\leq L$ for a fixed $L$. In particular $C_{jk}$ can be $1/N$ times a uniformly smooth kernel.

\begin{samepage}
\begin{lem}\label{gramcloud}
Let $F$ be real Lipschitz and $d(x)=\min(|x|,|x-1|)$. For $0<\rho<1/4$ take real $\nu$ supported on $d\leq\rho$ with $|\nu(x)|\leq Ld(x)/\rho$. Put $f=\exp(iF+\nu)$, $T=2+\operatorname{Lip}(F)$. Then
\[
 \left|\sum_{J\subset K,\ \#J=N}
 (\det A_{I,J})^2\frac{\prod_{k\in J}f(x_k)}{\prod_{j\in I}f(x_j)}\right|
 \leq C_L T^{C_L\|\mathop{\rm Im}g\|_{C^3}}
\]
uniformly in $N,\rho$. For real $g$ one can take absolute values inside the sum.
\end{lem}
\end{samepage}

\begin{proof}
All bounds are for large $N$ since bounded sizes follow by compactness. We first complete the unperturbed matrix to a square matrix $B$ of bounded norm satisfying
\[
 \|BB^t-1\|_1+\|B^tB-1\|_1=O(1).
\]
Enlarge $K$ to an odd number $m\asymp N$ of consecutive integers with a fixed positive margin on both sides, and extend $g$ smoothly to be zero near both outer ends. Take
\[
 B_{jk}=\frac{\sin(\pi g(x_j))}
 {m\sin(\pi(k-j+g(x_j))/m)} .
\]
On $I\times K$ the change is $1/N$ times a uniformly $C^2$ kernel, hence bounded in trace norm. Indeed an extension to a larger rectangle with a smooth cutoff has absolutely summable Fourier coefficients by Cauchy-Schwarz, with each Fourier mode giving a matrix of rank one.

Write $D$ for the derivative at $v=0$ of the same matrix with $g=v$ constant. The finite Fourier sum for the sine quotient, conjugated by the diagonal signs $(-1)^j$, gives a one-parameter group with $D^t=-D$, $\|D\|\leq\pi$. With $G=\operatorname{diag}(g(x_j))$ we have
\[
 B=\sum_{r\geq0}G^rD^r/r!,\qquad \|[D,G]\|_1=O(1).
\]
Indeed the off-diagonal entries of the commutator are $\pi(g(x_k)-g(x_j))/(m\sin(\pi(k-j)/m))$. Their smooth continuation gives the preceding kernel bound, up to a diagonal of size $O(1/N)$. In the series for $BB^t$ and $B^t B$ commuting all $G$'s past the $D$'s costs $O(1)$ in trace norm, since at total order $r$ the number of interchanges is at most $r^2$. The reordered series reduce to the identity by the binomial formula.

Use diagonal matrices for multiplication by functions. We may suppose $e^{iF}=1$ at $0,1$. Indeed interpolate the $2$ endpoint phases modulo $2\pi$ by a real affine function $q$ of bounded norm. Replacing $F$ by $F-q$ and $A$ by $e^{-iq_I/2}Ae^{iq_K/2}$ leaves the sum unchanged. The change to the main kernel has bounded trace norm, by the smooth divided difference and
$(k-j)B^0_{jk}=\sin(\pi g(x_j))/\pi-g(x_j)B^0_{jk}$
for the original sine kernel $B^0$.

Write $P$ for projection onto $I$ in $K$, $D_f=f-1$ and $E=AA^t-1$. Then $\|E\|_1=O(1)$, since the omitted columns of $B$ on $I$ have bounded Hilbert-Schmidt norm by separation. By Cauchy-Binet the numerator is $\det(A f A^t)$. Elementary block operations give
\[
 \det\begin{pmatrix}1+E&A\\-D_fA^t&1\end{pmatrix}
 =
 \det\begin{pmatrix}1+E&-EA\\D_f A^t E&1+D_f A^t A-D_f A^t EA\end{pmatrix}.
\]
The left side is that numerator. Divide the bottom rows on the right by $1+D_fP$ to normalize. Up to a matrix of bounded trace norm the result is the identity with
$X=(1+D_f P)^{-1}D_f(A^t A-P)$ added in the bottom block.

Both $|\operatorname{tr}X|$ and $\|X\|_2^2$ are bounded by a constant times
\[
 1+\sum_{k\in K}\frac{|D_f(x_k)|}{1+Nd(x_k)}.
\]
To see this discard the trace class changes and use $B$. For columns indexed by $k\in I$ write $B^t P B-1=(B^tB-1)-B^t(1-P)B$ on the enlarged space. For $k\notin I$ use $B^t P B$ directly. By the sine bound the part of column $k$ on the opposite side of $I$ has squared norm $O((1+Nd(x_k))^{-1})$. This controls the corresponding diagonal entry and the squared column norm of the error, and symmetry gives the row bound. Since
\[
 |D_f(x)|\leq C_L\left(\min(1,Td(x))+1_{d(x)\leq\rho} d(x)/\rho\right),
\]
the sum is $O(1+\log T)$. Applying $|\det(1+Y)|\leq\exp(\mathop{\rm Re}\operatorname{tr}Y+\|Y\|_2^2/2)$ gives a polynomial bound.

For real $g$, taking absolute values inside replaces $A^t$ by the adjoint and $f$ by $e^\nu$. The same proof applies with $T=2$ since $B$ is real. Finally replace $g$ by $\mathop{\rm Re}g+z\mathop{\rm Im}g/\|\mathop{\rm Im}g\|_{C^3}$, keeping $C$ fixed, on the upper half unit disk. The bound is constant on the diameter and polynomial on the semicircle. At $z=i\eta$, $0<\eta<1/2$, the harmonic measure of the semicircle is $4\arctan(\eta)/\pi=O(\eta)$ by the map $(1+z)/(1-z)$. The two constants theorem gives the assertion. For larger imaginary parts the polynomial estimate suffices.
\end{proof}

For $d\leq\rho$ put $\nu=-d/\rho$ on $I$ and $\nu=d/\rho$ off $I$, with $\nu=0$ elsewhere. Sum $d$ over changed sites in this strip to get $S$. At $F=0$ the product ratio is $\exp(S/\rho)$.

For real shifts the absolute sum on $S>\varepsilon$ is therefore $O(e^{-\varepsilon/\rho})$, with no restriction on the number of changed sites.

\subsection*{Passing to the limit in the integer sum}

Write $a=1/N$, $s=\sin(\pi g)/\pi$, $c=\cos(\pi g)$ and $A=B^0+aL$, where $B^0$ is the original sine quotient in Lemma \ref{gramcloud} and $L$ is sampled from a smooth kernel. We allow $g,L$ to converge smoothly. In this paragraph $F,\nu$ are fixed with $\nu$ piecewise continuous. In reducing the endpoint phases to zero as above we can retain this form of $A$. Indeed after taking out the row factors $\exp(-ia q'g(x_j)/2)$ the extra kernel is smooth since $(\exp(iq'z/2)-1)/z$ is regular at $z=0$, here $z=x_k-x_j+ag(x_j)$. The product of the squared row factors converges. Work with the reduced phases and write
\[
 \begin{split}
 H&=A^tA-P,\qquad Q=A^tE,\qquad R=(1+D_f P)^{-1}D_f,\\
 W&=H-A^tEA=2H-HP-PH-H^2,\qquad
 Y=\begin{pmatrix}E&-Q^t\\ RQ&RW\end{pmatrix}.
 \end{split}
\]
The normalized determinant in the proof is $\det(1+Y)$.

\begin{samepage}
\begin{lem}\label{gramlimit}
The integer sum of Lemma \ref{gramcloud} converges. More precisely $Y$ converges in Hilbert-Schmidt norm and its trace has a limit. For $x_k$ in a compact set avoiding $0,1$ the rows of $H,Q,W$ divided by $a$ converge in $L^2$ to the corresponding rows of the limiting kernels at $x_k$, and $W_{kk}/a$ converges to $W_\infty(x_k,x_k)$, all locally uniformly.
\end{lem}
\end{samepage}

\begin{proof}
Identify coordinate vectors with normalized indicators of cells of length $a$ and extend by zero on the orthogonal complement. Thus a matrix gives a step kernel with entries divided by $a$. Use the subscript $\infty$ for limiting operators and use $K,I$ also for the limiting intervals. For a smooth test $b$ we have
\[
 \begin{split}
 \sum_{j\in I} B^0_{jk}b(x_j)&=T[b](x_k)+O\left(a\log(2N)+(1+Nd(x_k))^{-1}\right),\\
 T[b](x)&=1_I(x)c(x)b(x)+\operatorname{pv}\int_I\frac{s(z)b(z)}{x-z}\,dz.
 \end{split}
\]
Here and below leading terms use the current smooth data before taking limits. For $r=k-j$ subtract $s(x_j)b(x_j)/r$ when $r\ne0$. The remainder and its derivatives in the smooth data are $O((1+|r|)^{-2})$. For $k\in I$ freeze it at $x_k$ at cost $O(a\log(2N))$. Its sum over all integers is $c(x_k)b(x_k)$ by the cotangent expansion. The omitted tails, or the whole remainder for $k\notin I$, give the second error above. The subtracted sum gives the principal value with the same error by subtracting the numerator at $x_k$ and comparing the harmonic sum with $\log|x_k/(x_k-1)|$. In particular $T[b]$ is the displayed local term plus $s(x)b(x)\log|x/(x-1)|$ and a smooth function, extending the data smoothly as needed.

The row formula for $B^0$ acting on tests on $K$ follows in the same way, with integral $s(x)\operatorname{pv}\int_K b(z)/(z-x)\,dz$ and error $O(a\log(2N))$ since $I$ stays inside $K$. Thus both $A$ and $A^t$ converge strongly by density and the uniform norm bound. This holds also for $H$ and $W$.

Off the diagonal $E_{jl}/a$ is a smooth kernel evaluated at $(x_j,x_l)$ up to $O(a\log(2N))$. Indeed in the product of the $2$ sine quotients summing over all integers gives, after division by $a$,
\[
 \frac{\sin\pi(g(x_l)-g(x_j))}
 {\pi(x_j-x_l+a(g(x_l)-g(x_j)))}
\]
by partial fractions. Subtract the exterior tails by ordinary quadrature and use the row formula on $L$. Denote the resulting limiting kernel by $E_\infty$. On the diagonal the full sine sum before subtracting the identity is exactly one, so the correction to the smooth continuation on the scaled diagonal is $g'(x_j)/(1-ag'(x_j))=g'(x_j)+O(a)$. This proves convergence of $E$ in Hilbert-Schmidt norm and of its trace. Hence $Q$ converges in Hilbert-Schmidt norm. Its scaled rows converge as asserted to
\[
 Q_\infty(x,y)= T[E_\infty(\cdot,y)](x)+\int_I L(z,x)E_\infty(z,y)\,dz.
\]
Indeed the uniform remainder after applying $A^t$ is $O(a\log^2(2N))$ besides the error of the test formula. The extra diagonal gives a row of $L^2$ norm $O(\sqrt a)$ by the operator bound.

For $V=T[s]$ the kernel for $H$ is
\[
 H_\infty(x,y)=\frac{V(x)-V(y)}{y-x}
 +T[L(\cdot,y)](x)+T[L(\cdot,x)](y)
 +\int_I L(z,x)L(z,y)\,dz .
\]
In fact for $k\ne p$ the first term before scaling is exactly $(V_k-V_p)/(p-k)$ with $V_k=\sum_j s(x_j)B^0_{jk}$. For $x_k$ away from the endpoints the squared errors in this term before scaling sum to $O(a^2\log^2(2N))$ over $p$, by the test estimate and $\sum_p(1+Nd(x_p))^{-2}=O(1)$. The limit has only integrable logarithms in the other variable at the endpoints, with a removable diagonal. On the interior diagonal $H_{kk}=O(a\log(2N))$ locally, by freezing the squared sine quotient and summing the tails. On the exterior diagonal ordinary quadrature gives convergence of $H_{kk}/a$ to the indicated continuation. This proves the row assertion for $H$, including the terms with $L$ by the test estimate. For $W$ it now follows by strong convergence applied to these rows, uniformly on compact sets by continuity of the limiting rows in $L^2$. The diagonal assertion follows from
\[
 W_{kk}=2(1-P_{kk})H_{kk}-\sum_p H_{kp}^2 .
\]

Finally $R$ is bounded and $O(d)$ at the endpoints. The opposite-side column estimate in Lemma \ref{gramcloud} gives, for $0<r<1/4$,
\[
 \sum_{d(x_k)<r}|R_{kk}|\left(|H_{kk}|+\sum_p |H_{kp}|^2\right)=O(r).
\]
The bounded trace norm changes there cost $O(r)$ as well. This controls the omitted rows of $RW$ in squared Hilbert-Schmidt norm and their contribution to the trace. Away from the endpoints the row and diagonal results give convergence by quadrature. This proves both assertions for $Y$. The determinant converges since
$\det(1+Y)=e^{\operatorname{tr}Y}\det((1+Y)e^{-Y})$ and the series after subtracting the identity in the last determinant starts at order $2$, hence converges continuously in trace norm.
\end{proof}

\subsection*{Following one particle or hole}

Use the preceding notation, with $g,L$ smooth. Here $a=1/N$ as above. Write $Z$ for the sum in Lemma \ref{gramcloud}. Fix a site $k$, put $\epsilon=1$ off $I$ and $\epsilon=-1$ on $I$, and restrict the sum to $k\in J\mathbin{\triangle} I$. Denote this restricted sum by $Z_k$. We remove the multiplier of the distinguished site before differentiating.

\begin{samepage}
\begin{lem}\label{markedcloud}
For the fixed multipliers in the convergence argument above, as $x_k\to x$ away from $0,1$ there is a locally uniform limit
\[
 a^{-1} f(x_k)^{-\epsilon} Z_k\longrightarrow M(x).
\]
On each of the $3$ intervals it satisfies, for every $b\geq0$,
\[
 |M^{(b)}(x)|\leq C_b\,d(x)^{-b-1}(1+|\log d(x)|)^2 T^C .
\]
The constants are uniform on bounded smooth families, with $C$ independent of $b$. Holomorphic dependence of $g,L$ on auxiliary parameters is preserved under locally uniform bounds.
\end{lem}
\end{samepage}

\begin{proof}
Use first the endpoint normalization of Lemma \ref{gramlimit}, suppressing the common product of squared row factors. Set
\[
 U=\begin{pmatrix}E&-Q^t\\ Q&W\end{pmatrix},
 \qquad D=\operatorname{diag}(1,R),\qquad Y=DU .
\]
Then $Z=\det(1+Y)$ and $f(x_k)^{-\epsilon} Z_k=\epsilon\,\partial_{R_k} Z$. Indeed the corresponding factor for a changed site is $1+\epsilon R_k$. With $k$ indexing the second block, the scaled derivative is
\[
 a^{-1}\partial_{R_k}Z=
 \det\begin{pmatrix}
 1+Y&a^{-1/2}D U_{\cdot k}\\
 a^{-1/2}U_{k\cdot}&a^{-1}U_{kk}
 \end{pmatrix}.
\]
This follows by principal minors, since repeated indices give zero.

For arbitrary last column and row vectors $v,w$ and corner $z$ this determinant is bounded by
\[
 C T^C\big(|z|+\|v\|\,\|w\|\big).
\]
Indeed for unit vectors and $|z|\leq1$ the same trace and Hilbert-Schmidt estimates apply, and the determinant is linear in $z$ plus a bilinear form in $v,w$. The bordered determinant converges by the same regularized determinant argument as for $Z$. Its extra vectors converge in $L^2$ and the corner converges by the estimates for $Q,W$. The bound for arbitrary borders passes to the limit by approximation. In this limit the matrix in the upper left and the multiplier $D$ are fixed when $x$ varies.

Write $d=d(x)$ and $\ell=1+|\log d|$. The row $H_\infty(x,\cdot)$ has $b$-th derivative of $L^2$ norm at most $C_b d^{-b-1/2}\ell$. Indeed the divided difference in this row is that of a function $V$ consisting of smooth terms, a piecewise smooth term and a smooth multiple of $\log|x/(x-1)|$. On $|y-x|<d/2$ use the integral of $V^{(b+1)}$ to get the pointwise bound $C_b d^{-b-1}\ell$. On $r\leq |y-x|<2r$ with $r\geq d/2$, the $L^2$ norm of $V(y)$ is at most $C\sqrt r(1+|\log r|)$ by integration of the squared logarithm. Differentiating the quotient thus costs at most $C_b d^{-b}r^{-1/2}\ell$ in $L^2$ there. Sum over dyadic $r$. The smooth kernel terms and their single transforms satisfy the same estimate directly.

Now use
\[
 Q=H A^t-(1-P)A^t,\qquad
 W=2H-PH-HP-H^2 .
\]
The right factors are bounded operators also in the limit. The exterior row of $A^t$ is a smooth term plus $s(y)/(x-y)$ for $0<y<1$, with $b$-th derivative of norm $O_b(d^{-b-1/2})$. Thus both border vectors obey the row estimate. On the diagonal of $W$ the linear terms cancel inside $I$. Outside, the diagonal of $H$ is the integral of the square of this exterior row. In either case the corner costs at most $C_b d^{-b-1}\ell^2$ by the product rule and Cauchy-Schwarz. This proves the claim by bilinearity. Restoring the affine endpoint phase contributes the common product of squared row factors and $e^{-i\epsilon q(x)}$, with all $x$ derivatives bounded independently of $F$. Local uniformity also gives the holomorphic assertion.
\end{proof}

\subsection*{Restoring the dependence on the state}

In the last $3$ lemmas the shift was fixed while the occupied set varied. We now restore its dependence on the occupied set. Write $x_l=t_l$ and return to $a,b$ for the $2$ exponents. Since $e$ and the free quadratic energy in Lemma \ref{allroots} have the same $2$ simple zeros, the same signs and quadratic growth at infinity, $\Lambda(e)$ is comparable to $D$ there. Thus for any test of compact support in $p>0,E\in\mathbb R$ we can choose $K,B$ to work for both the exact and the linearized energy.

Take a smooth real periodic function $\omega$ of period $P_0$ equal to the identity on $[-B,B]$ and bounded by $2B$. Apply it coordinatewise. For all $J$ in $K$ set
\[
 d_J(z)=L_N(\omega(z))(\det A_{I,J}(\omega(z)))^2,\quad
 d_J^*=d_J\left((\Lambda(q_l))_{l\geq1}\right).
\]
For real arguments and large $N$ we have $d_J(z),d_J^*\geq0$. The second is exact wherever either test can be nonzero. Put
\[
 Z_N(F,z)=\sum_J d_J(z)\exp\Lambda(iF+\nu).
\]
Here $\nu$ is the optional real multiplier of Lemma \ref{gramcloud}. We have the identity
\[
 \sum_J d_J^*\exp\Lambda(iF+\nu)=
 \sum_{\mathbf m}\widehat{Z_N(F+F_{\mathbf m},\cdot)}(\mathbf m),
 \qquad F_{\mathbf m}=\frac{2\pi}{P_0}\sum_{l\geq1}m_l q_l ,
\]
where the hat takes Fourier coefficients with normalized measure in the periodic variables. The indices are integer sequences of finite support. Indeed expansion of each weight evaluated at the actual moments gives precisely the additional phase $\Lambda(F_{\mathbf m})$.

First set all but finitely many moments to zero. For $A_0=\{l:m_l\ne0\}$ integrate by parts $r$ times in each active variable. Before composition with $\omega$ apply Cauchy's estimate on circles of radii $B e^{\tau l}$ about $\omega(z_l)$. The chain rule uses between one and $r$ derivatives per active variable.

Lemmas \ref{frozen} and \ref{gramcloud} therefore bound the coefficient by
\[
 C(2+\operatorname{Lip}(F)+C\sum_l |m_l|)^C
       \prod_{l\in A_0}C_r e^{-\tau l}|m_l|^{-r}.
\]
In particular there is no factorial of the number of active coordinates. For $r$ large the majorant sums by an Euler product, even with any prescribed additional polynomial in $\sum_l |m_l|(1+l)^j$ by increasing $r$. This follows also by bounding one plus the sum by the product of one plus each term. The truncations converge uniformly in the parameters at fixed $N$ by the Chebyshev tails in Lemma \ref{allroots}. Thus the identity passes to all variables. For each fixed phase the sum has a limit as $N\to\infty$ by Lemma \ref{gramlimit} and dominated convergence on the product of circles.

First, $F=\nu=0$ gives bounded total mass. Testing with a smooth compactly supported function of $p,E_{\rm ex}$, we may therefore replace $E_{\rm ex}$ by $\Lambda(e)$ at cost $O(N^{-1})$. Fourier inversion in the $2$ scalar arguments gives convergence by the polynomial bound above, and approximation gives local weak convergence. The factor for the joint measure is $h\mathcal L=2\pi$. The same argument permits additional smooth functions of finitely many statistics $\Lambda(q)$ with $q$ smooth. Taking the real multiplier of Lemma \ref{gramcloud} supported within distance $\rho$ of the endpoints gives
\[
 \sum_{J:\ \sum_{l\in J\triangle I,\ d(x_l)\leq\rho} d(x_l)>s} d_J^*
               \leq C e^{-s/\rho}
\]
by positivity. The constant is independent of $\rho,N$.

Second, put $\nu=0$. For any one changed site, with $\epsilon$ as in Lemma \ref{markedcloud}, we obtain
\[
 N\sum_{J:\ l\in J\triangle I}d_J^*
       \exp\big(i\Lambda(F)-i\epsilon F(x_l)\big)\ \longrightarrow\ M_F(x)
 \qquad(x_l\to x,\ d(x)>0).
\]
The limit obeys the bounds of Lemma \ref{markedcloud}. In fact the Fourier expansion for the restricted sum has the extra factor $\exp(i\epsilon F_{\mathbf m}(x))$ after the phase is removed. Derivatives of order $j$ of this factor cost only a polynomial in $\sum_l |m_l|(1+l)^{2j}$ by Markov's polynomial inequality on $K$. Thus we may differentiate the limiting series, taking $r$ large for each $j$. Crucially the exponent on $2+\operatorname{Lip}(F)$ need never increase. Convergence on compact sets away from the endpoints uses the finite bordered bound in that lemma and the uniform scaled row estimates in Lemma \ref{gramlimit}, so the same polynomial domination holds before the limit there.

\subsection*{States away from the turn}

We prove the estimate for any fixed derivative of order $j\geq0$. The choice of our statistic $S$ will allow us to compare the $2$ sides of the stationary point at exactly equal energy. Start with $q_1(k)=e(k)(e'(k)-u)^2$. Choose a smooth $0\leq\beta_0\leq1$ equal to one near $p_t$ and supported in a small interval in $k>0$. Put
\[
 q(k)=(1-\beta_0(k))q_1(k)+\beta_0(k)(e(k)-uk+B_{\rm I}),
 \qquad S=\Lambda(q).
\]
The $2$ functions being interpolated vanish quadratically at $p_t$, with a positive ratio there by continuity. Thus $q$ is comparable in absolute value to $q_1$ and has the same signs. Every changed site contributes $|q|$ to $S$.

For $0<\delta<1/3$ take
\[
 R=t^{-1+\delta},\qquad \rho=t^{-1+\delta/2}.
\]
Choose $0\leq\psi\leq1$ smooth, equal to one on $[-1,1]$ and zero outside $(-2,2)$. In the finite sum insert $(-i\Delta)^j$ before splitting by $\psi(S/R)$ and its complement. Take the volume limit first for each $t$. No derivative acts on this partition.

The point of Lemma \ref{markedcloud} is that $m$ integrations by parts will cost a fixed power of $t$ independent of $m$, while gaining at least $(t\rho)^{-m}=t^{-\delta m/2}$. This works however small we take $\delta$.

\begin{samepage}
\begin{lem}\label{otherstates}
For fixed $j,\delta$ the part with $1-\psi(S/R)$ is $O_{j,\delta,m}(t^{-m})$ in the volume limit for every $m$.
\end{lem}
\end{samepage}

\begin{proof}
Replace $E_{\rm ex}$ by $\Lambda(e)$ as above. Write $\Delta=\Lambda(e-uk)+B_{\rm I}$ for this calculation. The smooth tests $W_0$ and $\chi$ restrict $\Lambda(e)$ to a bounded range. All changed sites lie a fixed distance inside $K$, so we may insert a smooth cutoff equal to one there when summing over a distinguished site.

Rescale fixed smooth cutoffs to obtain $0\leq\zeta\leq1$ in the site coordinate, zero for $d\leq\rho$ or $|k-p_t|\leq b_0\sqrt R$ and one when both distances exceed twice these bounds.

Put $S_h=\Lambda(q\zeta)$, with the subscript here denoting the retained sites. We estimate the discarded terms separately near the turn and near the ends. In $|k-p_t|\leq2b_0\sqrt R$ the discarded sum is at most $C b_0^2R\Lambda(e)$, hence at most $R/4$ for a fixed sufficiently small $b_0$. At the ends $|q|\leq Cd$. Thus on $S\geq R$ the weight of $S_h<R/2$ is $O(e^{-c_1 R/\rho})$ for some $c_1>0$, by the preceding exponential bound with radius $2\rho$.

Take $G$ smooth, zero below $1/4$ and equal to $1/z$ for $z\geq1/2$. Up to the preceding error insert the factor
\[
 G(S_h/R)\sum_{l\in J\triangle I}\frac{|q(k(x_l))|\zeta(x_l)}R .
\]
This singles out just one changed site, a particle or a hole. Fourier expand the $4$ scalar factors
\[
 W_0(p),\quad(-i\Delta)^j\chi(\Delta),\quad
 1-\psi(S/R),\quad G(S_h/R).
\]
Their Fourier measures have absolute moments of every order, since $G$ and all its derivatives are in $L^2$. The constant in the third factor gives an atom. For Fourier variables $\beta=(\beta_1,\ldots,\beta_4)$ the full site phase, up to a constant in the sum, is
\[
 F=-t(e-uk)+F_1,\quad
 F_1=\beta_1 k+\beta_2(e-uk)+(\beta_3 q+\beta_4 q\zeta)/R .
\]
Its Lipschitz norm is bounded by $Ct(1+|\beta|)$, since $q$ vanishes at the ends and quadratically at the turn. Use the distinguished-site limit and sum over its positions by quadrature. This is legitimate for each fixed $t$ by the polynomial domination just proved. Apart from fixed factors and a constant phase the integral is
\[
 \int \exp(-it\epsilon(e-uk))\,
          \frac{|q|\zeta}{R}\exp(i\epsilon F_1) M_F(x)\,dx
\]
on each of the $3$ intervals, with the outer cutoff understood.

Away from a fixed small neighborhood of $p_t$, the derivative of $e-uk$ in $x$ is bounded away from zero. Each amplitude derivative costs at most $C_m(1+|\beta|)/\rho$ per order through order $m$, apart from a fixed polynomial in $t(1+|\beta|)$ independent of the order. Indeed $d\geq\rho$ on the support and derivatives of $q\zeta/R$ of order $l\geq1$ cost $O_l(\rho^{1-l}/R+1/R)$. Integration by parts $m$ times gives the gain $(t\rho)^{-m}$ after integration in $\beta$, up to that fixed power of $t$.

Near $p_t$ use smooth dyadic shells $|k-p_t|\asymp r$, $r\gtrsim\sqrt R$. In the rescaled shell variable the phase $(e-uk)/r^2$ has derivative bounded away from zero and all positive order derivatives bounded. Each amplitude derivative through order $m$ now costs at most $C_m(1+|\beta|)(1+r^2/R)$ per order by the quadratic zero of $q$, with the same convention on fixed powers. Hence integration by parts gives $(tR)^{-m}$ up to fixed powers. The number of shells is $O(\log t)$ and both gains suffice, since $m$ is arbitrary.
\end{proof}

It remains to identify the states with $S\leq 2R$. On the test support the exact energy is close to $E_{\rm I}(p_t)>0$. Outside a small fixed neighborhood of $p_t$ the sum of absolute energies $|e|$ of the changed sites is $O(R)$ by Lemma \ref{basics}. Inside it all sites are exterior particles with energies close to $E_{\rm I}(p_t)$. Taking the windows and this neighborhood small, Lemma \ref{allroots} implies that there is exactly one such particle. Its distance from $p_t$ is $O(\sqrt R)$. All remaining changed sites have total distance $O(R)$ from the $2$ ends.

Compare with the reference set $1,\ldots,N-1,H$ for this particle. The difference in the number of occupied sites at the left end contributes an integer multiple of $2\pi n$ to the momentum difference, up to $O(R+h)$. Since $p$ is close to $p_t$ this integer is zero. Consequently each end has the reference count. On the right the ordered sites can only move to the right from their reference positions, and on the left only to the left. Their ordered displacements give exactly the partitions of Lemma \ref{boxroots}, with $x+y=O(R+h)$ by the distance bound. This proves the required localization.

\subsection*{Pairing the 2 sides of the turn}

A quadratic approximation on an interval of length $\sqrt R$ would cost $O(tR^{3/2})$ in the phase. We choose a coordinate in which the energy is exactly quadratic. This lets us pair the $2$ momenta of equal energy before estimating the variation of their weights.

Put $\ell=1+\theta=1/2+a+b$. Fix $j\geq0$ and $0<\epsilon<1$. Choose $0<\eta<\min(a,b,1/4)$ and $0<\delta<1/3$ so small that
\[
 2\eta+\delta(\ell+j+2)<\epsilon .
\]
Use the preceding cutoffs, with $R=t^{-1+\delta}$. Write $J_{N,j}^0(t)$ for the finite transform with the additional factor $(-i\Delta)^j\psi(S/R)$.

\begin{samepage}
\begin{lem}\label{cornerfourier}
Put $D_0=\sqrt\pi B_1$ and $\phi=\pi(\theta/2-b)$. We have
\[
 \limsup_{N\to\infty}
 \left|J_{N,j}^0(t)-D_0 e^{i\phi}\left(\frac d{dt}\right)^j t^{-\ell}\right|
   =O_{j,\epsilon}(t^{-\ell-j-1+\epsilon})
\]
as $t\to+\infty$.
\end{lem}
\end{samepage}

\begin{proof}
Use $\alpha=u-c$, $\lambda=u+c$, $\kappa=E_{\rm I}''(p_t)$, $X=\alpha x$, $Y=\lambda y$. Change the reference particle momentum $k_0$ to
\[
 z=\operatorname{sgn}(k_0-p_t)
       \sqrt{2(E_{\rm I}(k_0)-uk_0+B_{\rm I})/\kappa},
 \qquad k_0=k_*(z),\qquad V=\kappa z^2/2 .
\]
This coordinate is analytic near $p_t$ and $k_*'(0)=1$. By the localization above we can work in a symmetric rectangle $|z|\leq C\sqrt R$, $0\leq x,y\leq CR$ for all sufficiently small $h$. Choose $C$ large enough to contain also the support of the model cutoff below. Uniformly there
\[
 \begin{split}
 \Delta&=Z_0+O(h+R^2),\qquad Z_0=V-X+Y,\\
 S&=S_0+O(h+R^2),\qquad S_0=V+c\alpha X+c\lambda Y .
 \end{split}
\]
The first formula follows from Lemma \ref{boxroots}. For the second, the particle and vacated integer have bare momenta $k_0-h/2$ and $-h/2$. By construction $q(k_0)=V$. The slopes of $q$ at the right and left endpoints are $c\alpha^2,-c\lambda^2$. The remaining moves have total lengths $x,y$ and stay within $O(R+h)$ of their ends, proving the estimate.

The energy cutoff is one throughout the rectangle. Write
\[
 F_j(D,S)=(-iD)^j e^{-itD}\psi(S/R).
\]
For $|D|\leq C'R$ this function and its gradient are bounded by $C_jR^j$ and $C_jR^j(t+R^{-1})$. Replacing $(\Delta,S)$ by $(Z_0,S_0)$ therefore costs at most $C_jR^j(t+R^{-1})(h+R^2)$ per unit mass.

Apply Corollary \ref{block}, keeping $a_0=a(k_0), b_0=b(k_0)$ and $B_0(k_0)$ at the moving particle. For $h\leq R$ the relative error in the block weight is bounded by
\[
 C_\eta R(h+x)^{-\eta/2}(h+y)^{-\eta/2}.
\]
Indeed use $|e^s-1|\leq |s|e^{|s|}$ with $|s|\leq C R L_{xy}$ as in Theorem \ref{fixedbox}. For small $R$ we have $|a_0-a|+|b_0-b|<\eta/2$. Thus $D_{a_0}(l_+)\leq C h(h+x)^{a-1-\eta/2}$ and similarly at the left. Summing over the rectangle, including its momentum width, gives mass $O(R^{\ell-2\eta})$ and total absolute block error $O(R^{\ell+1-2\eta})$. Replacing $W_0(k_0+x-y)$ by $W_0(k_0)$ costs at most the latter order as well.

Now take $h\to0$ at fixed $t$. The elementary quadrature in Theorem \ref{fixedbox} gives the integral of $F_j(Z_0,S_0)A(z,x,y)$ against $dz\,dx\,dy$, where
\[
 A(z,x,y)=2\pi W_0(k_0)B_0(k_0)k_*'(z)
          \frac{x^{a_0-1}y^{b_0-1}}{\Gamma(a_0)\Gamma(b_0)} .
\]
Indeed the quadrature is uniform in the indicated exponent ranges. First remove strips along the axes by the preceding integrable bounds. On the remaining set the gamma ratio estimate gives the indicated continuous weights uniformly, so ordinary Riemann sums apply. In particular we need no symmetry of the momentum lattice.

Both $Z_0$ and $S_0$ are even in $z$. The first $2$ derivatives of $A$ in $z$ are bounded by $C_\eta x^{a-1-\eta}y^{b-1-\eta}$, absorbing the logarithms from the moving powers. Hence
\[
 \left|\frac{A(z,x,y)+A(-z,x,y)}2-A(0,x,y)\right|
    \leq C_\eta z^2 x^{a-1-\eta}y^{b-1-\eta}.
\]
This is where we gain a full power of $R$ in place of $\sqrt R$. The change of variables to $V,X,Y$ gives the following expression for the leading integral
\[
 \frac{B_1}{\Gamma(a)\Gamma(b)}
 \int_{\mathbb R_+^3} F_j(Z_0,S_0)
                 V^{-1/2}X^{a-1}Y^{b-1}\,dV\,dX\,dY .
\]
The limit superior of the absolute error as $N\to\infty$ is bounded by
\[
 C_{j,\eta} R^{\ell+j-2\eta}(R+tR^2)
       =O_{j,\epsilon}(t^{-\ell-j-1+\epsilon})
\]
by our choice of $\eta,\delta$.

To remove the cutoff, insert $e^{-s(V+X+Y)}$, $s>0$. On a smooth dyadic shell $S_0\asymp r$, $r\gtrsim R$, partition according to a coordinate comparable to $r$. Integrating by parts $m$ times in that coordinate has no boundary terms and gives a bound $C_{j,m}r^{\ell+j}(tr)^{-m}$, uniformly in $s$, by scaling. The sum is $O(R^{\ell+j}(tR)^{-m})$, sufficient with $m>\ell+j+1/\delta$. Without the cutoff the damped integral is
\[
 \sqrt\pi B_1\left(\frac d{dt}\right)^j
             (s+it)^{-1/2-b}(s-it)^{-a}.
\]
Letting $s\downarrow0$ gives the indicated phase and coefficient.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem \ref{fullray}]
Local convergence was proved by the Fourier expansion in the moments. Since $\chi$ has compact support, the transform and all its derivatives are limits of the corresponding finite sums. Lemmas \ref{otherstates} and \ref{cornerfourier} give the assertion for each $j$. All choices of neighborhoods, contraction constants and energy comparisons are uniform in a sufficiently small compact neighborhood of any given $n>0,u>c$. In particular the particle stays separated from both ends, and $a,b,\kappa,u-c$ stay bounded away from zero there, so we may choose common $\eta,\delta$ for fixed $j,\epsilon$.
\end{proof}

\begin{samepage}
\begin{cor}\label{fullpeak}
Theorems \ref{peak}, \ref{recovery}, \ref{bin}, Corollary \ref{resolution} and Proposition \ref{cross} apply to the full thermodynamic spectrum of the repulsive gas in the indicated windows, with
\[
             H_*=\frac{B_1\Gamma(\mu_*)}{\pi}.
\]
More precisely, for $\theta\ne0$ and $v\downarrow0$,
\[
 I_u(\pm v)=C_\pm v^\theta+F_0\pm F_1v+O_\epsilon(v^{1+\theta-\epsilon}),
\]
where $F_0$ is common to both sides and one may take $F_1=0$ for $\theta<0$. At $\theta=0$ the error after the logarithm and the finite parts is $O_\epsilon(v^{1-\epsilon})$. These estimates hold for every $\epsilon>0$.
\end{cor}
\end{samepage}

\begin{proof}
By Theorem \ref{fullray} with $j=0$ the error is integrable since $\theta>-1/2$. Apply Theorem \ref{fourier}. The density is continuous off the origin locally, so the proofs of inversion and of localization of the maximizing bins apply unchanged.

For the extra precision, take $\epsilon$ small, also $\epsilon<\theta$ when $\theta>0$. The inverse of the leading term after subtraction of its displayed singularities and possible step is smooth at zero, by the subtracted integral in Theorem \ref{fourier}. From the inverse transform of the error subtract its value at zero and, for $\theta>0$, its linear term as well. The remaining integrand on $t\geq1$ is bounded up to a constant by
\[
 t^{-2-\theta+\epsilon}
 \begin{cases}
  \min(tv,1)&\theta\leq0,\\
  \min((tv)^2,tv)&\theta>0.
 \end{cases}
\]
The substitution $s=tv$ gives the asserted bounds. In particular even for a power divergence the $2$ sides have a common finite part.

For the crossover take $|\theta|<1/8$ and use Theorem \ref{fullray} with $\epsilon=1/4$. The inverse of the error in Theorem \ref{fullray} is uniformly bounded and equicontinuous by domination by $Ct^{-1-1/8}$ above $1$. The low time contribution has the same properties by the uniform mass bound. For $\Delta=\pm v$ the remaining inverse in Theorem \ref{fourier} is
\[
 \frac{D_0}\pi\left(\frac{\cos\phi}{\theta}
    +\Gamma(-\theta)v^\theta\cos(\phi\mp\pi\theta/2)\right)+O(v).
\]
The bound is uniform by the subtracted integral there. The common pole gives the height limit since $D_0\cos\phi/\pi\to L_c$. Subtracting the negative-side expression from the positive-side expression gives the additional limiting step $\pi j_c L_c e^{-\lambda}$ at $v=\sigma|y|$ for fixed $y\ne0$. Indeed the cosine difference is $2\sin\phi\sin(\pi\theta/2)$ and $\sin\phi\to-\sin(\pi b_c)$, with $b_c$ the critical value of $b$. The common variation comes from $(|y|^\theta-1)/\theta$ as in Proposition \ref{cross}. The same integrable majorant used there proves the $2$ averaged limits, including $\theta=0$ by continuity.
\end{proof}

The order of limits matters. We first sum the full spectrum and let the volume tend to infinity at fixed test function. We then let the resolution tend to zero. The earlier finite box bounds give additional information when both limits are taken together. Neither the inversion nor the cancellation argument proves the differentiated remainder at every fixed momentum in Definition \ref{law}.

For $0<u<c$ one can ask the same question at the hole maximum. The zero of $e'-u$ now lies inside the filled interval. Marking a hole in Lemma \ref{markedcloud} gives the required variation away from that point. What is the corresponding sum over partitions with a missing interior integer and an extra integer at the edge?

\section{The rubidium example}

In Steinhauer's experiment \cite{S} a moving potential step separates a subsonic flow from a supersonic one. In a preliminary run the step was made to oscillate. At each driving frequency the spatial pattern of density correlations gave the wave numbers on the $2$ sides. Fitting the Doppler shifted Bogoliubov dispersion on the supersonic side gave
\[
 u_i=1.02\ {\rm mm/s},\qquad c_i=0.25\ {\rm mm/s},\qquad M=u_i/c_i=4.08 .
\]
These speeds already refer to the frame moving with the step. We use them in both panels of Figure 5. On the left we plot the branch of the fit which turns over. On the right we calculate the particle branch of a uniform Lieb-Liniger gas. With $p=\hbar k>0$ and $h=2\pi\hbar$ the ordinates are
\[
 \nu_{\rm B}(k)=\frac{p}{h}\left(u_i-\sqrt{c_i^2+(p/2m)^2}\right),
 \qquad \frac{\varepsilon_{\rm I}(k)}h=\frac{E_{\rm I}(p)-u_i p}{h}.
\]
The opposite signs come from the choice of axes. Near the turn the positive driving frequency $\nu$ corresponds to a negative energy $-h\nu$ in the frame of the step. Thus the signed energy measured from the minimum is
\[
 \Delta=B_{\rm I}^{\rm phys}-h\nu .
\]
In particular a bin just below the minimum in the right panel probes frequencies just above the turning frequency. We will use this reversal when comparing the strengths of the $2$ sides.

\subsection*{Fixing the gas}

Take $m=1.44316\cdot10^{-25}$ kg, $f_\perp=140$ Hz and $a_s=5.3$ nm. The transverse frequency is from Steinhauer \cite{S}. We take the scattering length used by Fang, Johnson, Roscilde and Bouchoule \cite{Fang}. In the leading approximation of Olshanii \cite{O} for frozen transverse motion,
\[
 v_g=4\pi f_\perp a_s=9.32425\cdot10^{-6}\ {\rm m/s},
 \qquad mv_g^2/h=0.0189359\ {\rm Hz}.
\]
Transverse swelling can change this coupling \cite{I}. Keeping its nominal value, we determine $Q$ from the sound speed and then $s$ from the flow speed.
\[
 c(Q)=c_i/v_g,\qquad U(s;Q)=u_i/v_g .
\]
This gives $Q\simeq52.68473$, $\gamma\simeq0.00138283$, $K\simeq84.7333$ and $s\simeq121.29039$. The magnitude of the turning frequency and the wave number are given by
\[
 \frac{B_{\rm I}^{\rm phys}}h=\frac{mv_g^2}h
     \left(\frac{u_i}{v_g}P(s)-E(s)\right),\qquad
 k_t=\frac{mv_g}{\hbar} P(s).
\]
The minimum is at $k_t\simeq1.38735\ \mu{\rm m}^{-1}$ with $B_{\rm I}^{\rm phys}/h\simeq100.2064$ Hz \cite{III}. The Bogoliubov maximum is at $1.38762\ \mu{\rm m}^{-1}$ and $100.4232$ Hz. The extra digits illustrate the numerical comparison. The fitted speeds are much less precise.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]
\draw[black!60,thin](0,0)--(0,-0.065);
\node[inner sep=1pt,anchor=north] at (0,-0.1){$0$};
\draw[black!60,thin](1.0769,0)--(1.0769,-0.065);
\node[inner sep=1pt,anchor=north] at (1.0769,-0.1){$0.5$};
\draw[black!60,thin](2.1538,0)--(2.1538,-0.065);
\node[inner sep=1pt,anchor=north] at (2.1538,-0.1){$1$};
\draw[black!60,thin](3.2308,0)--(3.2308,-0.065);
\node[inner sep=1pt,anchor=north] at (3.2308,-0.1){$1.5$};
\draw[black!60,thin](4.3077,0)--(4.3077,-0.065);
\node[inner sep=1pt,anchor=north] at (4.3077,-0.1){$2$};
\draw[black!60,thin](5.3846,0)--(5.3846,-0.065);
\node[inner sep=1pt,anchor=north] at (5.3846,-0.1){$2.5$};
\draw[black!60,thin](-0.065,0)--(0,0);
\node[inner sep=1pt,anchor=east] at (-0.105,0){$0$};
\draw[black!60,thin](-0.065,0.8833)--(0,0.8833);
\node[inner sep=1pt,anchor=east] at (-0.105,0.8833){$40$};
\draw[black!50,dashed,thin](0,1.7667)--(5.6,1.7667);
\draw[black!60,thin](-0.065,1.7667)--(0,1.7667);
\node[inner sep=1pt,anchor=east] at (-0.105,1.7667){$80$};
\draw[black!60,thin](-0.065,2.4292)--(0,2.4292);
\node[inner sep=1pt,anchor=east] at (-0.105,2.4292){$110$};
\draw[black!60,thin](0,0)--(5.6,0);
\draw[black!60,thin](0,0)--(0,2.65);
\node[inner sep=1pt,anchor=north] at (2.8,-0.55){$k\ (\mu{\rm m}^{-1})$};
\node[inner sep=1pt,anchor=south] at (0,2.78){$\nu_{\rm B}\ ({\rm Hz})$};
\draw[berry!55,densely dotted,thin](2.9887,2.2177)--(2.9887,0);
\draw[berry,line width=1.05pt] plot coordinates {
  (0,0)(0.4667,0.577)(0.6533,0.7959)(0.84,1.0037)(1.0267,1.1984)(1.1822,1.3495)
  (1.3689,1.5163)(1.5244,1.6426)(1.694,1.7667)(1.8667,1.8781)(2.0533,1.9811)(2.2089,2.0529)
  (2.3956,2.1222)(2.5511,2.1656)(2.7067,2.196)(2.8622,2.2133)(3.0489,2.2167)(3.2044,2.205)
  (3.3911,2.1735)(3.5467,2.1326)(3.7333,2.066)(3.8889,1.9959)(4.0756,1.8943)(4.2311,1.7949)
  (4.4178,1.658)(4.5733,1.5292)(4.76,1.3571)(4.9156,1.199)(5.1022,0.9916)(5.2578,0.8041)
  (5.4444,0.5614)(5.6,0.3445)
};
\draw[fill=berry,draw=white,line width=.6pt](2.9887,2.2177) circle(2.35pt);
\draw[berry,fill=white,line width=.85pt](1.694,1.7667) circle(2pt);
\draw[berry,fill=white,line width=.85pt](4.2718,1.7667) circle(2pt);
\draw[black!60,thin](7.43,0)--(7.43,-0.065);
\node[inner sep=1pt,anchor=north] at (7.43,-0.1){$0$};
\draw[black!60,thin](8.5069,0)--(8.5069,-0.065);
\node[inner sep=1pt,anchor=north] at (8.5069,-0.1){$0.5$};
\draw[black!60,thin](9.5838,0)--(9.5838,-0.065);
\node[inner sep=1pt,anchor=north] at (9.5838,-0.1){$1$};
\draw[black!60,thin](10.6608,0)--(10.6608,-0.065);
\node[inner sep=1pt,anchor=north] at (10.6608,-0.1){$1.5$};
\draw[black!60,thin](11.7377,0)--(11.7377,-0.065);
\node[inner sep=1pt,anchor=north] at (11.7377,-0.1){$2$};
\draw[black!60,thin](12.8146,0)--(12.8146,-0.065);
\node[inner sep=1pt,anchor=north] at (12.8146,-0.1){$2.5$};
\draw[black!60,thin](7.365,2.65)--(7.43,2.65);
\node[inner sep=1pt,anchor=east] at (7.325,2.65){$0$};
\draw[black!60,thin](7.365,1.7667)--(7.43,1.7667);
\node[inner sep=1pt,anchor=east] at (7.325,1.7667){$-40$};
\draw[black!50,dashed,thin](7.43,0.8833)--(13.03,0.8833);
\draw[black!60,thin](7.365,0.8833)--(7.43,0.8833);
\node[inner sep=1pt,anchor=east] at (7.325,0.8833){$-80$};
\draw[black!60,thin](7.365,0.2208)--(7.43,0.2208);
\node[inner sep=1pt,anchor=east] at (7.325,0.2208){$-110$};
\draw[black!60,thin](7.43,0)--(13.03,0);
\draw[black!60,thin](7.43,0)--(7.43,2.65);
\node[inner sep=1pt,anchor=north] at (10.23,-0.55){$k\ (\mu{\rm m}^{-1})$};
\node[inner sep=1pt,anchor=south] at (7.43,2.78){$\varepsilon_{\rm I}/h\ ({\rm Hz})$};
\draw[gold,densely dashed,thin](7.43,0.2208)--(13.03,0.2208);
\draw[sea!55,densely dotted,thin](10.4181,0.4371)--(10.4181,2.65);
\draw[sea,line width=1.05pt] plot coordinates {
  (7.43,2.65)(7.8967,2.0744)(8.0833,1.8562)(8.27,1.6489)(8.4567,1.4546)(8.6122,1.3038)
  (8.7989,1.1373)(8.9544,1.0112)(9.1298,0.8833)(9.2967,0.7761)(9.4833,0.6732)(9.6389,0.6015)
  (9.8256,0.5323)(9.9811,0.489)(10.1367,0.4587)(10.2922,0.4414)(10.4789,0.4381)(10.6344,0.4499)
  (10.8211,0.4814)(10.9767,0.5223)(11.1633,0.5889)(11.3189,0.659)(11.5056,0.7608)(11.6611,0.8602)
  (11.8478,0.9971)(12.0033,1.1259)(12.19,1.298)(12.3456,1.4561)(12.5322,1.6635)(12.6878,1.8511)
  (12.8744,2.0938)(13.03,2.3107)
};
\draw[fill=sea,draw=white,line width=.6pt](10.4181,0.4371) circle(2.35pt);
\draw[sea,fill=white,line width=.85pt](9.1298,0.8833) circle(2pt);
\draw[sea,fill=white,line width=.85pt](11.6946,0.8833) circle(2pt);
\end{tikzpicture}\par\smallskip
\small Figure 5. Calculated dispersions for the fitted rubidium speeds. The filled dots mark the Bogoliubov maximum (left) and the Lieb I minimum (right). At $80$ Hz in magnitude each curve gives $2$ wave numbers (open circles). The line at $-110$ Hz misses the particle curve entirely.
\end{minipage}\end{center}

Now vary the flow at fixed density. By Theorem \ref{mach} the critical values are
\[
 M_*\simeq1.02219895,\qquad u_*\simeq0.255550\ {\rm mm/s}.
\]
The symmetric cusp occurs just below this, at $M_{\rm s}\simeq1.02219787$ by Proposition \ref{symmetry}. At $Q=1$ the separation is larger, with $M_{\rm s}\simeq2.05832$ and $M_*\simeq2.13404$.

\begin{center}\begin{minipage}{\linewidth}\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$M$ & $\mu_*$ & $b$ & $\theta$ & $\rho$ & $\xi_*$\\
\midrule
$1.005$ & $0.165370$ & $0.00000057$ & $ 0.334630$ & $2.01423$ & $-0.78036$\\
$1.010$ & $0.293833$ & $0.00000194$ & $ 0.206167$ & $1.25395$ & $-0.49963$\\
$1.020$ & $0.471153$ & $0.00000580$ & $ 0.028847$ & $1.00412$ & $-0.07113$\\
$M_*$   & $0.500000$ & $0.00000675$ & $ 0$ & --- & $0.00003$\\
$1.030$ & $0.582601$ & $0.00001028$ & $-0.082601$ & $1.03465$ & $0.20332$\\
$1.050$ & $0.709886$ & $0.00001978$ & $-0.209886$ & $1.26528$ & $0.50837$\\
$1.100$ & $0.837407$ & $0.00004402$ & $-0.337407$ & $2.04601$ & $0.78600$\\
$1.500$ & $0.963497$ & $0.00023239$ & $-0.463497$ & $8.79500$ & $0.98181$\\
$2.000$ & $0.980482$ & $0.00045019$ & $-0.480482$ & $16.70356$ & $0.99431$\\
$4.080$ & $0.991211$ & $0.00113388$ & $-0.491211$ & $41.58656$ & $0.99899$\\
\bottomrule
\end{tabular}\par\smallskip
Table 2. Changing the flow at fixed density. The last row uses the fitted speeds. The peak shift $\xi_*$ is in bin half widths. At $M_*$ the difference of the finite parts replaces the ratio $\rho$ in the inversion.
\end{minipage}\end{center}

\subsection*{What would distinguish the spectra?}

At $M=4.08$ we find $a\simeq0.00765484$ and $b\simeq0.00113388$. The ratios of high to low energy coefficients are as follows for the particle family at fixed momentum and for the full windowed spectrum, respectively.
\[
 \frac{\sin(\pi b)}{\sin(\pi a)}\simeq0.14814
 \quad\text{at fixed momentum},\qquad
 \frac{C_+}{C_-}\simeq41.59
 \quad\text{after integration}.
\]
Why this reversal? Slide a horizontal line down the right panel of Figure 5. Just above the minimum it cuts the curve twice, so $2$ momenta contribute edge singularities. Just below, both intersections disappear. Reversing the axis puts the stronger side at lower positive frequency.

A sharp line gives the profile $1_{\Delta>0}/\sqrt\Delta$ up to a factor. Its largest bin average occurs at $\Delta=\sigma$. In the bin $-3\sigma\leq\Delta\leq-\sigma$ it gives zero. For the many-body gas the average in this bin diverges at least as a positive multiple of $\sigma^\theta$, with $\theta\simeq-0.491211$, by Corollary \ref{lower}. In the thermodynamic limit Corollary \ref{fullpeak} gives the ratio $41.59$ for the full peak.

Halving the bin width multiplies the asymptotic peak height by $1.40562$ to $5$ decimal places, close to $\sqrt2$ for the sharp line. For half width $\delta\nu=\sigma/h$ we predict
\[
 \nu_{\rm peak}=\frac{B_{\rm I}^{\rm phys}}h-\xi_*\delta\nu+o(\delta\nu),
 \qquad \xi_*\simeq0.99898849 .
\]
The shifts differ by only a thousandth of a bin half width. The weaker side gives a sharper distinction, but it is small. Theorem \ref{bin} gives
\[
 \lim_{\sigma\downarrow0}\frac{I^\sigma(-2\sigma)}{H_\sigma}
   =\frac{3^{1+\theta}-1}{2(1-\xi_*)^\theta}\simeq0.01265 .
\]
Thus one would have to resolve about $1.3\%$ of the peak height above the background. For comparison, $k_{\rm B}T/h$ at $T=1$ nK is $20.84$ Hz, against a turning frequency of about $100$ Hz. This energy scale alone gives no linewidth. The prediction is for zero temperature.

\subsection*{Numerical details and further questions}

The program \texttt{spectrum.py} solves the integral equations by Gauss-Legendre quadrature on $[-Q,Q]$. With nodes $t_i$ and weights $\omega_i$ the symmetric system has entries $\delta_{ij}-\sqrt{\omega_i\omega_j}\,k(t_i-t_j)$. We integrate the kernel before quadrature, giving
\[
 P(s)=s-Q+\frac1\pi\int_{-Q}^Q
       \big(\arctan(s-y)-\arctan(Q-y)\big) Z(y)\,dy .
\]
For $E(s)$ replace $s-Q$ by $(s^2-Q^2)/2$ and $Z$ by $W$. With $500,800,1200$ nodes the turning frequencies are $100.206426$, $100.206416$, $100.206416$ Hz. The proofs use separate rational checks.

The accompanying programs test recovery on $12$ states, compare Fourier inversion with Theorem \ref{micropeak}, evaluate $64$ density matrix elements for $N=40,80,160,320$ and check the first $2$ content moments by exact permutation sums through level $7$.

The program \texttt{gram\_checks.py} tests the summation with $200$ distinguished sites, compares $40$ squared density matrix elements and checks $4$ cases with a common root by interpolation. Independent integration of the coordinate wave functions for $2$ and $3$ particles reproduces the squared density elements for $5$ pairs of states to $10$ significant digits.

\subsection*{A finite box check of the time coefficient}

To test the phase and normalization together, take the terms with one or $2$ particle-hole pairs. The program \texttt{fullsum.py} screens the labels by momentum and approximate dressed energy, then solves the finite Bethe equations and uses the computed energies and determinant weights of the retained states. Denote the resulting sum by $J_{12}$. It is a truncated sum. Neither the screening nor the omission of higher sectors enters our proof.

For comparison, take windows equal to one at the turn. Estimate $\mathcal Z$ from the reference matrix elements by extrapolation, independently of $J_{12}$. Write $\delta_N$ for the interpolated energy displacement of the reference particle at $p_t$. In the leading integral of Lemma \ref{cornerfourier} keep the quadratic integral in $V$, but use the discrete binomial sums for the $2$ end factors. This gives
\[
 J_{\rm ref}(t)=\sqrt\pi B_1 e^{-it\delta_N}(it)^{-1/2}
 \left(\frac{h\lambda}{1-e^{-i\lambda ht}}\right)^b
 \left(\frac{h\alpha}{1-e^{i\alpha ht}}\right)^a .
\]
Indeed $\sum_{l\geq0} D_d(l)z^l=h^d(1-z)^{-d}$ for $|z|<1$, and we take radial limits. This comparison accounts for the level spacing and a common phase drift. It does not estimate all finite volume corrections.

\begin{center}\begin{minipage}{\linewidth}\centering
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$Q$&$M$&$N$&States&$t$&$|J_{12}/J_{\rm ref}|$&$\arg(J_{12}/J_{\rm ref})/\pi$\\
\midrule
$0.50$&$4$&$56$&$1\,722\,401$&$57.10$&$1.0004$&$-0.0018$\\
$0.15$&$20$&$32$&$3\,936\,271$&$68.13$&$1.0003$&$-0.0018$\\
$0.50$&$2.5$&$48$&$486\,745$&$206.68$&$1.0016$&$-0.0012$\\
\bottomrule
\end{tabular}\par\smallskip
Table 3. The 12th time sample on each grid. The first $2$ examples have a power divergence and the third has a finite cusp.
\end{minipage}\end{center}

In the second example the modulus of the $2$-pair contribution is $9.3\%$ of $|J_{12}|$. The agreement depends on the time interval. For instance at $t=275.58$ in the third example the modulus ratio is already $0.37$. Letting time tend to infinity in a fixed box would test a different assertion.

Does the exact spectrum at fixed momentum satisfy the differentiated estimate of Definition \ref{law}? What replaces the peak as $M\downarrow1$ and the resolution tends to zero? Then the turn approaches the filled interval and we lose the lower bound on $U-c$.

At finite temperature the density response can change. Propagation through the step also affects the signal. Our local calculation alone gives no test of spontaneous Hawking emission.

\Needspace*{10\baselineskip}
\phantomsection
\end{document}